\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{array}
\usepackage{needspace}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\hypersetup{
  pdftitle={The Endpoint Local Smoothing Conjecture Holds in Three and Higher Dimensions},
  pdfauthor={Dave Goel}
}

\definecolor{newcolor}{HTML}{15803D}
\definecolor{newfill}{HTML}{86EFAC}
\definecolor{priorcolor}{HTML}{059669}
\definecolor{priorfill}{HTML}{D1FAE5}
\definecolor{falsecolor}{HTML}{DC2626}
\definecolor{falsefill}{HTML}{F87171}
\definecolor{openfill}{HTML}{CBD5E1}
\definecolor{openedge}{HTML}{64748B}
\definecolor{accent}{HTML}{1D4ED8}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\Aff}{\operatorname{aff}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\abs}[1]{|#1|}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\e}[1]{e(#1)}
\newcommand{\Sph}{\mathrm{Sph}}

\title[Endpoint Local Smoothing in Three and Higher Dimensions]{The Endpoint Local Smoothing Conjecture Holds in Three and Higher Dimensions}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25643897}{December 26, 2026, 01:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VNTSF.DSBSG}{mathpreprints.org/VNTSF.DSBSG}
\end{center}
\vspace{0.5\baselineskip}
\begin{abstract}
Sogge's local smoothing conjecture, recently proved by OpenAI, bounds a solution of the wave equation on $\R^d$ over a finite time interval by its initial data, with an arbitrarily small loss of derivatives. Heo, Nazarov and Seeger conjectured that in $L^q$ no loss is needed for $\frac{2d}{d-1}<q<\infty$, and proved this for $d\ge4$ and $q>\frac{2(d-1)}{d-3}$. We prove their conjecture for every $d\ge3$: in this range the half-wave propagator maps the Sobolev space $L^q_s(\R^d)$ of the sharp order $s=\frac{d-1}2-\frac dq$ to $L^q(\R^d\times[1,2])$. The proof rests on a sharp $L^p$ inequality, $1<p<\frac{2d}{d+1}$, for sums of frequency-localized spheres with separated parameters and arbitrary coefficients. It also gives a characterization of the radial Fourier multipliers of $L^p(\R^d)$ in this range, as Seeger conjectured. In three dimensions the new ingredient is an elementary count of spheres that nearly touch in many different directions.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VNTSF.DSBSG}{mathpreprints.org/VNTSF.DSBSG} and \href{https://github.com/david44hello/paper_zero_loss_local_smoothing_d3/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 01:15 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25643897}{doi:10.5281/zenodo.25643897} (latest \href{https://doi.org/10.5281/zenodo.25643896}{25643896}) \textperiodcentered{} \href{https://github.com/david44hello/paper_zero_loss_local_smoothing_d3/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 17:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25662883}{doi:10.5281/zenodo.25662883} \textperiodcentered{} \href{https://github.com/david44hello/paper_zero_loss_local_smoothing_d3/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 19:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25695791}{doi:10.5281/zenodo.25695791} \textperiodcentered{} \href{https://github.com/david44hello/paper_zero_loss_local_smoothing_d3/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available): \url{https://github.com/david44hello/paper_zero_loss_local_smoothing_d3/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A wave that focuses at a point can be much larger there than it was at the start. For the half-wave propagator $e^{it|D|}$ on $\R^d$, $|D|=\sqrt{-\Delta}$, this costs derivatives: at a fixed time $t\ne0$ the $L^q$ norm of $e^{it|D|}f$, $2\le q<\infty$, is controlled only by $(d-1)(\frac12-\frac1q)$ derivatives of $f$ in $L^q$ \cite{Miyachi1980,Peral1980}. But such focusing does not last. If we also average over $t\in[1,2]$, then fewer derivatives should be enough.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=25.6cm,y=2.5cm,font=\small]
\begin{scope}
\node[anchor=west,font=\normalsize\bfseries] at (0.012,1.31) {(a) Previously known, $d=3$};
\fill[priorfill] (0,1) -- (1/3,0) -- (0.5,0) -- (0.5,1.2) -- (0,1.2) -- cycle;
\fill[falsefill] (0,1) -- (1/3,0) -- (0.5,0) -- (0.5,-0.3) -- (0,-0.3) -- cycle;
\draw[openedge,line width=3.6pt,dash pattern=on 7pt off 4pt] (0,1) -- (1/3,0);
\draw[falsecolor,line width=3pt] (1/3,0) -- (0.5,0);
\filldraw[fill=white,draw=falsecolor,line width=1.2pt] (1/3,0) circle[radius=2.8pt];
\filldraw[fill=priorcolor,draw=white,line width=0.6pt] (0.5,0) circle[radius=3.6pt];
\node[anchor=south east,inner sep=1pt] at (0.4985,0.07) {\textbf{True} at $q=2$};
\node[align=center] at (0.345,0.83) {\textbf{True} for every $s>s_+(q)$: OpenAI (2026)};
\node[align=center] at (0.105,0.02) {\textbf{False} for $s<s_+(q)$:\\ a focusing wave};
\node[anchor=west,align=left,fill=white,inner sep=2.5pt,rounded corners=1.5pt] (oa) at (0.226,0.50) {\textbf{Open} on the line $s=s_+(q)=1-\tfrac{3}{q}$};
\draw[->,openedge,line width=0.8pt] (oa.west) -- (0.178,0.475);
\node[anchor=north,align=center] at (0.415,-0.05) {\textbf{False} at $s=0$, $2<q\le3$};
\draw[->] (0,-0.3) -- (0.523,-0.3) node[right] {$\frac1q$};
\draw[->] (0,-0.3) -- (0,1.33) node[left=1pt] {$s$};
\foreach \xx/\lab in {0/{$q=\infty$},0.1/{$10$},0.1666667/{$6$},0.25/{$4$},0.3333333/{$q=3$},0.5/{$q=2$}} \draw (\xx,-0.28) -- (\xx,-0.33) node[below] {\lab};
\foreach \yy in {0,1} \draw (0.002,\yy) -- (-0.003,\yy) node[left] {$\yy$};
\filldraw[fill=white,draw=openedge,line width=1.2pt] (0,1) circle[radius=2.8pt];
\end{scope}
\begin{scope}[yshift=-5.35cm]
\node[anchor=west,font=\normalsize\bfseries] at (0.012,1.31) {(b) This paper (Theorem~\ref{thm:ls}), $d=3$};
\fill[priorfill] (0,1) -- (1/3,0) -- (0.5,0) -- (0.5,1.2) -- (0,1.2) -- cycle;
\fill[falsefill] (0,1) -- (1/3,0) -- (0.5,0) -- (0.5,-0.3) -- (0,-0.3) -- cycle;
\draw[newcolor,line width=4.6pt] (0,1) -- (1/3,0);
\draw[falsecolor,line width=3pt] (1/3,0) -- (0.5,0);
\filldraw[fill=white,draw=falsecolor,line width=1.2pt] (1/3,0) circle[radius=2.8pt];
\filldraw[fill=priorcolor,draw=white,line width=0.6pt] (0.5,0) circle[radius=3.6pt];
\node[anchor=south east,inner sep=1pt] at (0.4985,0.07) {\textbf{True} at $q=2$};
\node[align=center] at (0.345,0.83) {\textbf{True} for every $s>s_+(q)$: OpenAI (2026)};
\node[align=center] at (0.105,0.02) {\textbf{False} for $s<s_+(q)$:\\ a focusing wave};
\node[anchor=west,align=left,fill=newfill,inner sep=3pt,rounded corners=1.5pt] (nb) at (0.206,0.52) {\textbf{True} on the line for every $q>3$};
\draw[->,newcolor,line width=1pt] (nb.west) -- (0.1745,0.482);
\node[anchor=north,align=center] at (0.415,-0.05) {\textbf{False} at $s=0$, $2<q\le3$};
\draw[->] (0,-0.3) -- (0.523,-0.3) node[right] {$\frac1q$};
\draw[->] (0,-0.3) -- (0,1.33) node[left=1pt] {$s$};
\foreach \xx/\lab in {0/{$q=\infty$},0.1/{$10$},0.1666667/{$6$},0.25/{$4$},0.3333333/{$q=3$},0.5/{$q=2$}} \draw (\xx,-0.28) -- (\xx,-0.33) node[below] {\lab};
\foreach \yy in {0,1} \draw (0.002,\yy) -- (-0.003,\yy) node[left] {$\yy$};
\filldraw[fill=white,draw=newcolor,line width=1.2pt] (0,1) circle[radius=2.8pt];
\end{scope}
\end{tikzpicture}
\caption{The estimate \mbox{$\|e^{it|D|}f\|_{L^q(\R^3\times[1,2])}\lesssim\|f\|_{L^q_s(\R^3)}$} and the number $s$ of derivatives. The sharp order is $s_+(q)=1-3/q$ for $q\ge3$ and $0$ for $2\le q\le3$. (a) Previously the line $s=s_+(q)$, $3<q<\infty$, was open. (b) This paper settles it. On the segment $s=0$, $2\le q\le3$, the estimate holds only at $q=2$ (filled dot) \cite[\S8]{OpenAI2026Wave}. The open circles are excluded.}
\label{fig:line}
\end{figure}

Sogge \cite{Sogge1991} asked how many. Put
\[
q_c := \frac{2d}{d-1}, \qquad s_+(q) := \frac{d-1}{2} - \frac{d}{q} \qquad (q \ge q_c).
\]
This is $1/q$ less than the order at a fixed time, and a focusing wave shows that no smaller order is possible. Sogge's local smoothing conjecture says that every larger order is enough: for $q>q_c$ and $\eps>0$,
\begin{equation}\label{eq:intro-eps}
\|e^{it|D|}f\|_{L^q(\R^d\times[1,2])} \le C_{\eps}\,\|f\|_{L^q_{s_+(q)+\eps}(\R^d)}.
\end{equation}
Wolff \cite{Wolff2000} proved the first cases, and the decoupling theorem of Bourgain and Demeter \cite{BourgainDemeter2015} gives the range $q\ge\frac{2(d+1)}{d-1}$. Guth, Wang and Zhang \cite{GuthWangZhang2020} settled the planar case, and OpenAI \cite{OpenAI2026Wave} recently proved the conjecture in all dimensions. It implies the Bochner--Riesz, restriction and Kakeya conjectures; see \cite[Sections~9 and~10]{OpenAI2026Wave}.

\begin{figure}[t]
\centering
\newcommand{\rangefalse}{%
\foreach \dd in {2,...,9} \fill[falsefill] (\dd-0.5,{2*\dd/(\dd+1)}) rectangle (\dd+0.5,2);
\foreach \dd in {4,...,9} \fill[priorfill] (\dd-0.5,1) rectangle (\dd+0.5,{2*(\dd-1)/(\dd+1)});
\fill[priorfill] (1.5,1) rectangle (2.5,{4/3});
}%
\newcommand{\rangeaxes}{%
\foreach \dd in {2,...,8} \draw[white,line width=0.9pt] (\dd+0.5,1) -- (\dd+0.5,2);
\foreach \dd in {4,...,9} \draw[priorcolor,line width=1.2pt] (\dd-0.48,{2*(\dd-1)/(\dd+1)}) -- (\dd+0.48,{2*(\dd-1)/(\dd+1)});
\foreach \dd in {2,...,9} \draw[falsecolor,line width=1.6pt] (\dd-0.48,{2*\dd/(\dd+1)}) -- (\dd+0.48,{2*\dd/(\dd+1)});
\draw[->] (1.5,1) -- (9.85,1) node[right] {$d$};
\draw[->] (1.5,1) -- (1.5,2.1) node[left=1pt] {$p$};
\foreach \dd in {2,...,9} \draw (\dd,1.0) -- (\dd,0.975) node[below] {$\dd$};
\foreach \yy/\lab in {1/{1},1.5/{$\frac32$},2/{2}} \draw (1.5,\yy) -- (1.44,\yy) node[left] {\lab};
\node[align=center,font=\footnotesize] at (2,1.165) {Lai\\(2026)};
\node[align=center,fill=falsefill,inner sep=1.5pt] at (4.1,1.85) {\textbf{False} for $p\ge\frac{2d}{d+1}$};
\node[align=center,fill=priorfill,inner sep=1.5pt] at (7.0,1.17) {\textbf{True} for $p<\frac{2(d-1)}{d+1}$: Heo, Nazarov and Seeger (2011)};
}%
\begin{tikzpicture}[x=1.78cm,y=3.75cm,font=\small]
\begin{scope}
\node[anchor=west,font=\normalsize\bfseries] at (1.62,2.1) {(a) Previously known};
\rangefalse
\fill[openfill] (2.5,1) rectangle (3.5,1.5);
\fill[pattern=north east lines,pattern color=openedge!50] (2.5,1) rectangle (3.5,1.5);
\foreach \dd in {4,...,9} {
  \fill[openfill] (\dd-0.5,{2*(\dd-1)/(\dd+1)}) rectangle (\dd+0.5,{2*\dd/(\dd+1)});
  \fill[pattern=north east lines,pattern color=openedge!50] (\dd-0.5,{2*(\dd-1)/(\dd+1)}) rectangle (\dd+0.5,{2*\dd/(\dd+1)});}
\rangeaxes
\node[fill=white,inner sep=2.5pt,rounded corners=1.5pt] at (3,1.25) {\textbf{Open}};
\node[fill=white,inner sep=2.5pt,rounded corners=1.5pt] at (4.5,1.45) {\textbf{Not stated}};
\node[fill=white,inner sep=2.5pt,rounded corners=1.5pt] at (7.5,1.655) {\textbf{Not stated}};
\end{scope}
\begin{scope}[yshift=-5.6cm]
\node[anchor=west,font=\normalsize\bfseries] at (1.62,2.1) {(b) This paper (Theorem~\ref{thm:sph})};
\rangefalse
\fill[newfill] (2.5,1) rectangle (3.5,1.5);
\foreach \dd in {4,...,9} \fill[newfill] (\dd-0.5,{2*(\dd-1)/(\dd+1)}) rectangle (\dd+0.5,{2*\dd/(\dd+1)});
\rangeaxes
\draw[newcolor,line width=2pt] (2.5,1.49) -- (2.5,1) -- (3.5,1) -- (3.5,1.2) -- (4.5,1.2) -- (4.5,{4/3}) -- (5.5,{4/3}) -- (5.5,{10/7}) -- (6.5,{10/7}) -- (6.5,1.5) -- (7.5,1.5) -- (7.5,{14/9}) -- (8.5,{14/9}) -- (8.5,1.6) -- (9.5,1.6) -- (9.5,1.79);
\node[align=center] at (3,1.25) {\textbf{True}};
\node[align=center] at (5,1.5) {\textbf{True}};
\node[align=center] at (8,1.667) {\textbf{True}};
\end{scope}
\end{tikzpicture}
\caption{The exponents $p$ for which the inequality $\|\sum c_PK_P\|_p^p\lesssim\sum r^{d-1}|c_P|^p$ holds for all sums of smoothed spheres $K_P$ in $\R^d$ with $1$-separated parameters, radii $r\ge1$ and arbitrary coefficients $c_P$ (Theorem~\ref{thm:sph}). This one inequality implies the results on waves, where $q=p/(p-1)$, and on radial multipliers. In dimension three it was not known for any $p>1$. For $d\ge4$ the hatched range is not stated in the literature, but it follows by the method of \cite{Lai2026Annulus}; see Section~\ref{subsec:earlier}.}
\label{fig:range}
\end{figure}

\subsection{Waves}\label{subsec:main-results}

Is the small loss $\eps$ really necessary? Heo, Nazarov and Seeger conjectured that it is not; see \cite[Section~8]{RoosSeeger2026} and \cite{BeltranRoosRutarSeeger2025}. Underlying this question is an inequality for sums of spheres, which is Problem~10 in the collection \cite{GrafakosEtAl2017}.

\begin{conjecture}[Heo, Nazarov and Seeger]\label{conj:endpoint}
Let $d\ge2$ and $\frac{2d}{d-1}<q<\infty$. Then
\[
\|e^{it|D|}f\|_{L^q(\R^d\times[1,2])} \le C_{d,q}\,\|f\|_{L^q_{s_+(q)}(\R^d)} \qquad\text{for all Schwartz functions $f$ on $\R^d$.}
\]
\end{conjecture}

They proved this for $d\ge4$ and $q>\frac{2(d-1)}{d-3}$ \cite{HeoNazarovSeeger2011Acta}. For general $f$ in three dimensions, nothing was known at the exact order $s_+(q)$. We prove the conjecture for every $d\ge3$.

Let $f=\sum_{k\ge0}P_kf$ be a smooth decomposition of $f$ into frequencies $|\xi|\approx2^k$ for $k\ge1$ and $|\xi|\lesssim1$ for $k=0$, and put $\|f\|_{B^s_{q,q}}^q=\sum_{k\ge0}2^{ksq}\|P_kf\|_q^q$ (Section~\ref{subsec:ls-mollifier}). For $q\ge2$ the Besov space $B^s_{q,q}(\R^d)$ contains the Sobolev space $L^q_s(\R^d)$, which is normed by $\|(1+|D|^2)^{s/2}f\|_q$.

\begin{theorem}[Endpoint local smoothing]\label{thm:ls}
Let $d \ge 3$ and $\frac{2d}{d-1} < q < \infty$, and set $s_+(q) := \frac{d-1}{2} - \frac{d}{q}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $f \in \cS(\R^d)$,
\begin{equation}\label{eq:zero-loss-ls}
\Big\|\sum_{k\ge0}\big|P_ke^{it|D|}f\big|\Big\|_{L^q(\R^d\times[1,2])} \lesssim_{d,q} \|f\|_{B^{s_+(q)}_{q,q}(\R^d)} \lesssim_{d,q} \|f\|_{L^q_{s_+(q)}(\R^d)}.
\end{equation}
In particular, $e^{it|D|}$ is bounded from $L^q_{s_+(q)}(\R^d)$ to $L^q(\R^d\times[1,2])$.
\item For every smooth annular cutoff $\chi \in C_c^\infty(\R^d \setminus \{0\})$ with $P_\chi f := \F^{-1}[\chi \widehat{f}\,]$ and every $f \in \cS(\R^d)$,
\begin{equation}\label{eq:global-weighted-ls}
\int_1^\infty \int_{\R^d} |e^{ir|D|} P_\chi f(y)|^q \, dy \, r^{(d-1)(1 - q/2)} \, dr \lesssim_{d,q,\chi} \|f\|_{L^q(\R^d)}^q.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering\small
\caption{What was known at the sharp order or in the exact inequality, and what is new.}
\label{tab:known}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.375\textwidth}>{\raggedright\arraybackslash}p{0.335\textwidth}@{}}
\toprule
Statement & Known before & This paper \\
\midrule
Local smoothing without loss & $d\ge4$, $q>\frac{2(d-1)}{d-3}$ \cite{HeoNazarovSeeger2011Acta} & all $d\ge3$, $q>\frac{2d}{d-1}$; $d=2$ with \cite{Lai2026Plane}, Remark~\ref{rem:plane} \\[4pt]
Sums of spheres, arbitrary coefficients & $d\ge4$, $p<\frac{2(d-1)}{d+1}$ \cite{HeoNazarovSeeger2011Acta}; $d=2$, $p<\frac43$ \cite{Lai2026Plane} & all $d\ge3$, $p<\frac{2d}{d+1}$ ($d\ge4$: method of \cite{Lai2026Annulus}) \\[4pt]
Radial multipliers in one annulus & $d\ge4$, $p<\frac{2(d-1)}{d+1}$ \cite{HeoNazarovSeeger2011Acta}; $d=3,4$, partial \cite{Cladek2018}; $d=2$ \cite{Lai2026Plane}; $d\ge3$, $p<\frac{2d}{d+1}$ \cite{Lai2026Annulus} & a second proof for $d\ge3$ \\[4pt]
All radial multipliers of~$L^p$ & $d\ge4$, $p<\frac{2(d-1)}{d+1}$ \cite{HeoNazarovSeeger2011Acta}; $d=2$, $p<\frac43$ \cite{Lai2026Plane} & all $d\ge3$, $p<\frac{2d}{d+1}$ (also from \cite{Lai2026Annulus}, Remark~\ref{rem:products}) \\[4pt]
The same from $L^p$ to $L^{p,q}$, $q>p$ & $d\ge4$, $p<\frac{2(d-1)}{d+1}$ \cite{HeoNazarovSeeger2011JGA}; $d=2$, $p<\frac43$ \cite{Lai2026Plane} & all $d\ge3$, $p<\frac{2d}{d+1}$ \\
\bottomrule
\end{tabular}
\end{table}

For $d\ge4$ and $q>\frac{2(d-1)}{d-3}$, part (i) is \cite[Theorem~10.1]{HeoNazarovSeeger2011Acta}. In the plane, part (ii) for $q>4$ is due to Lai \cite[p.~3]{Lai2026Plane}. If we start from Lai's theorem on circular means, then our proof of (i) also applies for $d=2$ and $q>4$ (Remark~\ref{rem:plane}). So Conjecture~\ref{conj:endpoint} holds in every dimension $d\ge2$. For $d\ge4$ our proof uses the method of Lai's paper on one annulus \cite{Lai2026Annulus}, and the case $d=3$ needs a new geometric argument (Section~\ref{subsec:earlier}).

The range of $q$ is best possible. At $q=q_c$ a radial focusing wave of frequency $N$ violates \eqref{eq:zero-loss-ls} by a factor of $(\log N)^{1/q_c}$, and for $2<q\le q_c$ no estimate from $L^q(\R^d)$ to $L^q(\R^d\times[1,2])$ holds \cite[Propositions~8.1 and~8.2]{OpenAI2026Wave}. Thus the question is settled for all $2\le q<\infty$: at the sharp Sobolev order there is no loss exactly when $q=2$ or $q>q_c$ (Figure~\ref{fig:line}).

The interval $[1,2]$ plays no special role. As in \cite[\S 10]{HeoNazarovSeeger2011Acta}, we can rescale \eqref{eq:zero-loss-ls} and sum over dyadic times to obtain, uniformly in $L>0$,
\[
\Big(\frac{1}{2L}\int_{-L}^{L}\|e^{it\sqrt{-\Delta}}f\|_{L^q(\R^d)}^q\,dt\Big)^{1/q} \lesssim_{d,q} \big\|(I-L^2\Delta)^{s_+(q)/2}f\big\|_{L^q(\R^d)}.
\]

The Besov space in \eqref{eq:zero-loss-ls} is also sharp in its last index: the space $B^{s_+(q)}_{q,r}$ with $r>q$ is too large. To see this, take $M$ focusing waves at widely separated dyadic frequencies, each normalized in $B^{s_+(q)}_{q,q}$, and translate them far apart. The left side of \eqref{eq:zero-loss-ls} is then $\gtrsim M^{1/q}$, while the $B^{s_+(q)}_{q,r}$ norm of the data is $\asymp M^{1/r}$.

\subsection{Sums of spheres}\label{subsec:spheres}

Theorem~\ref{thm:ls} comes from an inequality about spheres. We normalize the Fourier transform by
\[
\widehat{f}(\xi) = \int_{\R^d} f(x)\, e(-\ip{x}{\xi})\,dx, \qquad e(t) := e^{2\pi i t},
\]
so $e^{\pm it|D|}$ is the Fourier multiplier with symbol $e(\pm t|\xi|)$. Let $\sigma_r$ be surface measure on the sphere of radius $r$ about the origin in $\R^d$, so that $\sigma_r(\R^d)=\omega_{d-1}r^{d-1}$. We describe a sphere by its center and radius,
\[
P=(y,r)\in\R^d\times[1,\infty), \qquad \pi_\omega P := r+\ip{y}{\omega} \quad (\omega\in\Sp^{d-1}).
\]
The tangent plane of the sphere $P$ at its point in direction $\omega$ is $\{x:\ip{x}{\omega}=\pi_\omega P\}$. Fix a cutoff $\chi\in C_c^\infty((0,\infty))$, and also write $\chi$ for the radial function $\chi(|\xi|)$ on $\R^d$. By stationary phase, for large $r\rho$ the transform $\widehat{\sigma_r}(\rho\omega)$ is close to a combination of the two half-waves $(r/\rho)^{(d-1)/2}e(\pm r\rho)$. We smooth the sphere at unit scale, and we also use the part that comes from one half-wave:
\begin{equation}\label{eq:FP-def}
K_P^\chi(x) := (\check\chi * \sigma_r)(x - y), \qquad \widehat{F_P^\chi}(\rho\omega) := (r/\rho)^{(d-1)/2} \chi(\rho)\, e(-\rho\, \pi_\omega P).
\end{equation}
Both functions have size $O(1)$ and live within distance $O(1)$ of the sphere $P$, so $\|K_P^\chi\|_p^p$ and $\|F_P^\chi\|_p^p$ are at most a constant times $r^{d-1}$. A set of parameters is \emph{$1$-separated} if any two distinct points in it are at distance at least $1$ in $\R^{d+1}$.

\begin{theorem}[Spherical measures with arbitrary coefficients]\label{thm:sph}
Let $d \ge 3$ and $1 < p < \frac{2d}{d+1}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\chi \in C_c^\infty((0, \infty))$, every finite $1$-separated set $\cP \subset \R^d \times [1, \infty)$, and all complex coefficients $\{c_P\}_{P \in \cP}$,
\begin{equation}\label{eq:thm-sph-discrete}
\Big\|\sum_{P \in \cP} c_P K_P^\chi\Big\|_{L^p(\R^d)}^p \lesssim_{d,p,\chi} \sum_{P=(y,r) \in \cP} r^{d-1} |c_P|^p,
\end{equation}
with constant independent of $\cP$ and of the maximum radius. The same inequality holds with $K_P^\chi$ replaced by $F_P^\chi$.
\item For every Schwartz function $\psi \in \cS(\R^d)$ satisfying $\partial^\alpha \widehat\psi(0) = 0$ for all $|\alpha| < d+2$ \textup{(}for example, when $\widehat\psi$ vanishes near $0$\textup{)}, and every measurable $h$ on $\R^d \times (0,\infty)$ with finite right-hand side,
\begin{equation}\label{eq:thm-sph-cont}
\Big\|\int_0^\infty (\psi * \sigma_r * h(\cdot, r))\,dr\Big\|_{L^p(\R^d)} \lesssim_{d,p,\psi} \Big(\int_0^\infty \int_{\R^d} |h(y, r)|^p\, dy \, r^{d-1}\,dr\Big)^{1/p}.
\end{equation}
\end{enumerate}
The left side of \textup{(ii)} is defined by bounded extension from compactly supported $h$.
\end{theorem}

Inequality \eqref{eq:thm-sph-discrete} says that spheres hardly interact in $L^p$: up to a constant, the $p$-th power of the norm is no larger than if the spheres were disjoint. The inequality fails for $p\ge\frac{2d}{d+1}$; see \cite[\S 8.1]{GrafakosEtAl2017} and Figure~\ref{fig:range}. Part (ii) includes Problem~10 in the collection \cite{GrafakosEtAl2017}, contributed by Seeger, where only radii $r>1$ occur, and Hypothesis~$\Sph(p,d)$ of \cite{HeoNazarovSeeger2011JGA}. If $h(y,r)=k(r)g(y)$ is a product, then we can also replace $g(y)\,dy$ by a singular measure. This was shown by Lai \cite[Theorem~3.1]{Lai2026Annulus}, and in Appendix~\ref{subsec:graphs} we derive it from part (i).

\subsection{Radial Fourier multipliers}\label{subsec:multipliers-intro}

For which bounded functions $m$ is the operator $T_mf:=\F^{-1}[m\widehat f\,]$ bounded on $L^p(\R^d)$? For general $m$ and $1<p<2$ one does not expect a useful answer. For radial $m$, Seeger conjectured that it is enough to test $T_m$ on the dilates of a single function \cite[Conjecture~IV]{Seeger2018Notes}. Garrig\'os and Seeger \cite{GarrigosSeeger2008} had shown that this test, as well as a one-dimensional one, characterizes boundedness on \emph{radial} functions for $1<p<\frac{2d}{d+1}$. Theorem~\ref{thm:sph} implies the conjecture for $d\ge3$. It can also be deduced from Lai's theorem for one annulus \cite{Lai2026Annulus}; see Remark~\ref{rem:products}.

Fix a smooth radial function $\eta \in C_c^\infty(\{1/2 < |\xi| < 2\})$ with $\sum_{k \in \Z} \eta(2^{-k}\xi) = 1$ for $\xi \neq 0$, a nonzero Schwartz function $g \in \cS(\R^d)$, and a nonzero $\varphi \in C_c^\infty((0, \infty))$. For a bounded measurable radial multiplier $m(\xi) = m_0(|\xi|)$ on $\R^d$ put
\[
\kappa_t(u) := \int_0^\infty \varphi(\rho) m_0(t\rho)\, e(u\rho)\,d\rho, \qquad t > 0,\ u \in \R.
\]

\begin{theorem}[Radial multipliers of $L^p$]\label{thm:seeger}
Let $d \ge 3$ and $1 < p < \frac{2d}{d+1}$. For every bounded measurable radial function $m(\xi) = m_0(|\xi|)$ on $\R^d$, the following four quantities are comparable, with implicit constants depending only on $d, p, \eta, g, \varphi$:
\begin{align}
\|T_m\|_{L^p(\R^d) \to L^p(\R^d)}
&\asymp \sup_{k \in \Z} \big\|\F^{-1}[\eta\, m(2^k \cdot)]\big\|_{L^p(\R^d)} \label{eq:seeger-dyadic}\\
&\asymp \sup_{t > 0} t^{d/p} \big\|T_m[g(t\cdot)]\big\|_{L^p(\R^d)} \label{eq:seeger-single}\\
&\asymp \sup_{t > 0} \Big(\int_{\R} |\kappa_t(u)|^p (1 + |u|)^{d-1 - p(d-1)/2}\,du\Big)^{1/p}. \label{eq:seeger-1d}
\end{align}
In particular, $T_m$ is bounded on $L^p(\R^d)$ if and only if it is bounded on the radial functions in $L^p(\R^d)$. The equivalence between $\|T_m\|_{L^p \to L^p}$ and the norms in \eqref{eq:seeger-dyadic}--\eqref{eq:seeger-1d} fails at the endpoint $p = \frac{2d}{d+1}$.
\end{theorem}

The same tests work for bounds into the Lorentz spaces $L^{p,q}$. Here $q$ is the second Lorentz index and not $p'$, and the quasi-norm is \mbox{$\big\|t\,|\{|f|>t\}|^{1/p}\big\|_{L^q(dt/t)}$}, so that $L^{p,p}=L^p$ and $L^{p,\infty}$ is weak $L^p$. The tests are precise enough to detect logarithmic factors in the critical Bochner--Riesz means.

\begin{theorem}[Lorentz spaces and critical Bochner--Riesz means]\label{thm:lorentz}
Let $d \ge 3$ and $1 < p < \frac{2d}{d+1}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $p \le q \le \infty$ and every bounded measurable radial $m(\xi) = m_0(|\xi|)$ on $\R^d$, with implicit constants depending only on $d, p, q, \eta, g, \varphi$,
\begin{align*}
\|T_m\|_{L^p(\R^d) \to L^{p,q}(\R^d)}
&\asymp \sup_{k \in \Z} \big\|\F^{-1}[\eta\, m(2^k\cdot)]\big\|_{L^{p,q}(\R^d)}
\asymp \sup_{t > 0} t^{d/p} \big\|T_m[g(t\cdot)]\big\|_{L^{p,q}(\R^d)} \\
&\asymp \sup_{t > 0} \big\|(1 + |u|)^{-(d-1)/2} \kappa_t(u)\big\|_{L^{p,q}(\R,\, (1+|u|)^{d-1}\,du)}.
\end{align*}
Conversely, if $0 < q < p$, then the only bounded measurable radial multiplier mapping $L^p(\R^d)$ to $L^{p,q}(\R^d)$ is $m = 0$ almost everywhere.
\item Let $\alpha(p) := \frac{d}{p} - \frac{d+1}{2}$ be the critical Bochner--Riesz index and, for $b \in \R$, consider
\[
m_b(\xi) := (1 - |\xi|^2)^{\alpha(p)} \Big(\log \frac{e}{1 - |\xi|^2}\Big)^{-b} \quad (|\xi| < 1),
\qquad m_b(\xi) := 0 \quad (|\xi| \ge 1).
\]
Then for every $p \le q < \infty$, $T_{m_b}$ is bounded from $L^p(\R^d)$ to $L^{p,q}(\R^d)$ if and only if $b > 1/q$, while for $q = \infty$ \textup{(}weak-type $(p, p)$\textup{)} it is bounded if and only if $b \ge 0$.
\end{enumerate}
\end{theorem}

For $b=0$ and $q=\infty$ the weak-type bound also follows from Tao's reduction \cite{Tao1998} and the Bochner--Riesz theorem of \cite{OpenAI2026Wave}. In the plane, the threshold $b>1/q$ is due to Lai \cite[Corollary~15.3]{Lai2026Plane}. Remark~\ref{rem:log-br-alternative} sketches a second proof.

\subsection{Earlier work}\label{subsec:earlier}

Our approach goes back to Heo, Nazarov and Seeger \cite{HeoNazarovSeeger2011Acta}. They proved \eqref{eq:thm-sph-discrete}, in a slightly different form, for $d\ge4$ and $1<p<\frac{2(d-1)}{d+1}$. From it they deduced a characterization of radial multipliers and the first estimates for waves without loss. In \cite{HeoNazarovSeeger2011JGA} they stated the inequality as Hypothesis~$\Sph(p,d)$ and showed that it implies the tests of Theorem~\ref{thm:lorentz}(i) at every smaller exponent. That it also implies local smoothing without loss is noted in \cite[\S 8.1]{GrafakosEtAl2017}. So these implications were known. The main new result of this paper is Theorem~\ref{thm:sph}(i), and its main case is $d=3$. We nevertheless give complete proofs of these implications, since the range is larger and the details are scattered.

The loss disappears in two steps. The methods for \eqref{eq:intro-eps} work at one dyadic frequency and lose a small power of the frequency, or a logarithm in the case of \cite{OpenAI2026Wave}. In the inequality for spheres the constant does not depend on the largest radius. After rescaling, this gives the sharp bound at each frequency. It remains to add infinitely many frequencies without paying for each of them. Heo, Nazarov and Seeger did this in their range, and in Section~\ref{sec:local-smoothing} we do it in the full range, with a similar decomposition and from the inequality for spheres alone.

We take two recent estimates for the wave equation as given: the critical estimate of OpenAI \cite{OpenAI2026Wave} on one frequency annulus (see also Wang \cite{Wang2026LS}), which loses only a power of a logarithm, and the reverse square function estimate for the cone, which Temur \cite{Temur2026RSF} derived from \cite{OpenAI2026Wave}. Apart from these two estimates and standard tools, all proofs are given in full. Table~\ref{tab:known} summarizes the results.

\subsection{Three dimensions and the plan of the proof}\label{subsec:d3-obstruction}

From here on, $s$ denotes the number $\frac{d-1}{2}$ and no longer a Sobolev order. Two smoothed spheres $P,P'$ of radius about $L$ interact only if they are nearly tangent, and then their scalar product is at most about $L^{2s}|P-P'|^{-s}$. After a reduction there are at most $Uh$ parameters in each ball of radius $h$. The interactions of $P$ at distance at least $Z$ therefore add up to at most about
\[
L^{2s}\sum_{D\ge Z\ \mathrm{dyadic}} D^{-s}\,(UD) .
\]
When $d\ge4$ we have $s>1$, and the sum is small if $Z$ is a large power of $U$. When $d=3$ we have $s=1$: every dyadic distance contributes $U$, and nothing is gained by moving to larger distances. The loss is real if we only use the size of the scalar products. The spheres in Figure~\ref{fig:touch}(a) all touch at one point, and every pair of them interacts (Remark~\ref{rem:null-line}).

But these spheres interact only near one point. We can cut that small cap out of each sphere at little cost in $L^1$, and the remaining pieces are almost orthogonal. For a general family we do the same, as Lai did with arcs of circles in the plane: from each sphere we remove the caps on which it touches too many others. The point is to show that few caps are lost, and this is where the geometry enters. If a sphere touches four others in \emph{different} directions that do not lie on one circle, then these four determine it up to two choices, as in the spatial version of Apollonius' classical problem, which asks for a sphere tangent to four given spheres (Figure~\ref{fig:touch}(b)). We count such configurations in Section~\ref{sec:d3-geometry}. The proof uses Cramer's rule and Archimedes' theorem on the area of spherical zones. For families that satisfy the ball condition, it takes the place of the decoupling and projection estimates in Lai's planar proof.

Section~\ref{sec:prelim} states the two wave estimates and reduces Theorem~\ref{thm:sph}(i) to a bound for level sets. Section~\ref{sec:d3-geometry} contains the counting argument in three dimensions. In Section~\ref{sec:architecture} we explain how the level-set bound follows. Section~\ref{sec:local-smoothing} proves Theorem~\ref{thm:ls}(i), and Section~\ref{sec:multipliers} treats multipliers. Section~\ref{sec:discussion} discusses open problems. The longer technical proofs are in the appendices: Appendix~\ref{app:prelim} for the reduction to level sets, Appendix~\ref{sec:local-iteration} for the analysis on one cube, Appendix~\ref{sec:high-dim} for $d\ge4$, Appendix~\ref{sec:d3-assembly} for $d=3$, Appendix~\ref{sec:continuous} for continuous measures and waves, and Appendix~\ref{app:multipliers} for multipliers.

For multipliers supported in one annulus it is enough to consider coefficients that are bounded by products $g(y)h(r)$. Cladek \cite{Cladek2018} used this structure to prove a restricted strong-type bound (a bound for characteristic functions) in three dimensions for $1<p<\frac{13}{12}$ and a characterization in four dimensions for $1<p<\frac{36}{29}$. Lai \cite{Lai2026Annulus} then settled the case of one annulus, which is Seeger's Conjecture~III, for all $d\ge3$ and $1<p<\frac{2d}{d+1}$. For $d\ge4$ the estimates in \cite{Lai2026Annulus} use only the density of the parameters and not the product structure. If one sorts arbitrary coefficients by size rather than assuming a product structure, then these estimates also give Theorem~\ref{thm:sph}(i), although this is not stated there, and our proof for $d\ge4$ follows them. In three dimensions, however, the argument in \cite[Section~6]{Lai2026Annulus} relies on the product structure, and arbitrary coefficients require a new idea. In the plane, Lai \cite{Lai2026Plane} proved \eqref{eq:thm-sph-discrete} with arbitrary coefficients. For $d=3$ we follow the plan of that proof, with a different geometric argument at its center. The present paper adds to \cite{Lai2026Annulus} the inequality with arbitrary coefficients, by a new argument when $d=3$. The estimates for waves in Theorem~\ref{thm:ls} need this generality, since there the coefficients come from an arbitrary function of $y$ and $r$. For $d\ge3$, these estimates and the bounds into $L^{p,q}$ of Theorem~\ref{thm:lorentz} are not contained in \cite{Lai2026Annulus} or \cite{Lai2026Plane}.

\subsection*{Notation}
We write $A \lesssim B$ when $A \le C B$ for a constant $C$ depending only on the dimension $d$, the exponents $p, q$, and fixed smooth cutoff functions, and $A \asymp B$ when both $A \lesssim B$ and $B \lesssim A$. All dyadic numbers are powers of two. Cubes are half-open with sides parallel to the axes, $\ell(Q)$ is the side length of $Q$, and $cQ$ is the concentric cube of side $c\,\ell(Q)$. We write $l(v) := 1 + \log(2 + v)$ for $v \ge 0$, $\sigma:=\sigma_1$, and throughout
\[
s := \frac{d-1}{2}, \qquad p_c := \frac{2d}{d+1}, \qquad q_c := p_c' = \frac{2d}{d-1}.
\]
\section{From spheres to level sets}\label{sec:prelim}

\subsection{Two estimates for the cone}\label{subsec:cone-inputs}

Define the half-wave propagators $W_\pm(t)g := e^{\pm it|D|}g = \F^{-1}[\e{\pm t|\xi|}\widehat{g}(\xi)]$ and the Fourier projection $P_{\chi_0} g := \F^{-1}[\chi_0\widehat{g}]$ for a smooth radial cutoff $\chi_0 \in C_c^\infty(\R^d \setminus \{0\})$. Our proof uses two recent estimates, both valid in every dimension $d \ge 2$:

\begin{itemize}[leftmargin=2em]
\item \textbf{Critical annular local smoothing \textup{(LS)}.} For every $R \ge 2$ and every smooth annular cutoff $\chi_0 \in C_c^\infty(\R^d \setminus \{0\})$,
\begin{equation}\label{eq:LS}\tag{LS}
\norm{W_\pm(t) P_{\chi_0} g}_{L^{q_c}(\R^d \times [R, 2R])}
\lesssim_{d,\chi_0} R^{1/q_c} l(R)^{2/q_c} \norm{g}_{L^{q_c}(\R^d)}.
\end{equation}
This follows by rescaling the critical annular estimate on $[1,2]$ at frequency $R$ proved in \cite[Theorem~1.2]{OpenAI2026Wave} (see also \cite[Theorem~1.2]{Wang2026LS}): applying that bound to $g_R(X) := g(RX)$ under the change of variables $x = RX$, $t = RT$ produces a spacetime factor $R^{(d+1)/q_c}$ while $\norm{g_R}_{q_c} = R^{-d/q_c}\norm{g}_{q_c}$, leaving $R^{1/q_c} l(R)^{2/q_c}$. The opposite sign follows by complex conjugation with $\overline{\chi_0(-\cdot)}$.

\item \textbf{Reverse square function estimate for the cone \textup{(RS)}.} Let $D \ge 2$ and let $\Theta_D \subset \Sp^{d-1}$ be a maximal $D^{-1}$-separated subset. For fixed constants $0 < c < C$ and Schwartz functions $\{f_\theta\}_{\theta \in \Theta_D}$ on $\R^{d+1}$ with Fourier supports in the cone sectors
\[
\Big\{(\xi, \tau) \in \R^d \times \R : c \le |\xi| \le C,\ \Big|\frac{\xi}{|\xi|} - \theta\Big| \le \frac{C}{D},\ \big|\tau - |\xi|\big| \le \frac{C}{D^2}\Big\},
\]
we have
\begin{equation}\label{eq:RS}\tag{RS}
\Big\|\sum_{\theta \in \Theta_D} f_\theta\Big\|_{L^{q_c}(\R^{d+1})}
\lesssim_{d,c,C} l(D)^{5/q_c}
\Big\|\Big(\sum_{\theta \in \Theta_D} |f_\theta|^2\Big)^{1/2}\Big\|_{L^{q_c}(\R^{d+1})}.
\end{equation}
This is \cite[Theorem~1, (1.2)]{Temur2026RSF} with $R = D^2$ (so $R^{-1/2} = D^{-1}$, $R^{-1} = D^{-2}$, and $\log(2R) \asymp l(D)$), which is deduced in \cite{Temur2026RSF} from the scalar and auxiliary-energy estimates of \cite{OpenAI2026Wave}; reflection $(\xi,\tau) \mapsto (-\xi,-\tau)$ covers the opposite sheet, and any fixed power of $l(D)$ suffices for our argument.
\end{itemize}

\needspace{6\baselineskip}
\subsection{One range of radii}\label{subsec:single-scale}

The functions $F_P^\chi$ and $K_P^\chi$ are close to functions of $|x-y|-r$ alone.

\begin{lemma}\label{lem:FP-asymp}
Let $\chi \in C_c^\infty((0,\infty))$, and let $\phi \in \cS(\R)$ be the function with $\widehat{\phi}(\rho) = \e{-(d-1)/8}\,\chi(\rho)$. For every $P = (y,r) \in \R^d \times [1,\infty)$ and every $N \ge 1$,
\begin{align}
|F_P^\chi(x)| &\lesssim_{d,\chi,N} \big(1 + \big||x - y| - r\big|\big)^{-N} \qquad (x \in \R^d), \label{eq:FP-pointwise} \\
\norm{F_P^\chi - \phi(|\cdot - y| - r)}_{L^1(\R^d)} &\lesssim_{d,\chi} r^{d-2}. \label{eq:FP-L1-approx}
\end{align}
In particular, $\norm{F_P^\chi}_{L^1(\R^d)} \lesssim_{d,\chi} r^{d-1}$.
\end{lemma}

If all radii lie in one dyadic interval, then \eqref{eq:LS} gives the desired inequality even at the critical exponent $p_c$, up to a power of a logarithm.

\begin{lemma}[Half-wave version of {\cite[Lemma~9.1]{Lai2026Annulus}}]\label{lem:single-scale}
Let $\chi \in C_c^\infty((0,\infty))$ and $L \ge 1$. For every finite $1$-separated set $\cP \subset \R^d \times [L, 2L)$ and arbitrary complex coefficients $\{a_P\}_{P \in \cP}$,
\begin{equation}\label{eq:single-scale}
\Big\|\sum_{P \in \cP} a_P F_P^\chi\Big\|_{L^{p_c}(\R^d)}
\lesssim_{d,\chi} l(L)^{2/q_c} L^{(d-1)/p_c} \Big(\sum_{P \in \cP} |a_P|^{p_c}\Big)^{1/p_c}.
\end{equation}
\end{lemma}

To see this, we take the scalar product of the sum with a function $g\in L^{q_c}(\R^d)$. Up to a harmless multiplier, $\ip{g}{F_P^\chi}$ is $r^s$ times the value at $P=(y,r)$ of the half-wave with initial data $g$. The points $P$ are $1$-separated and the wave has bounded frequency, so we can replace the sum over $P$ by an integral and apply \eqref{eq:LS}. Lemmas~\ref{lem:FP-asymp} and~\ref{lem:single-scale} are proved in Appendix~\ref{app:prelim}.

When there are many dyadic intervals of radii, the logarithm in \eqref{eq:single-scale} is too expensive, since the constant in Theorem~\ref{thm:sph} must not depend on the largest radius. This is the difficulty that remains.

\subsection{Reduction to level sets}\label{subsec:reduction}

We sort the parameters by the size of their coefficients, as in \cite[\S 3]{Lai2026Plane}, and by their density in balls, as in \cite{HeoNazarovSeeger2011Acta}. The right measure of density is the number of parameters in a ball of radius $h$, divided by $h$. Indeed, the spheres of radius about $L$ with parameters in such a ball lie in one shell of thickness $O(h)$ and volume about $L^{d-1}h$. If there are $Uh$ of them, then a point of this shell lies on average in about $U$ of the smoothed spheres. This leaves one estimate to prove.

\begin{proposition}[Level-set estimate]\label{prop:dist-est}
Let $d \ge 3$, $\chi \in C_c^\infty((0,\infty))$, and let $U \ge 2$ be dyadic. For each dyadic $L \ge 1$, let $S_L \subset \R^d \times [L, 2L)$ be a finite $1$-separated set, with $S_L = \emptyset$ for all but finitely many dyadic $L \ge 1$, satisfying the one-dimensional Frostman ball condition
\begin{equation}\label{eq:frostman}
\#\big(S_L \cap B(x, h)\big) \le 2 U h \qquad \text{for all } x \in \R^{d+1} \text{ and all } 1 \le h \le L.
\end{equation}
Suppose that $|a_P| \le 1$ for every $P \in \bigcup_L S_L$, and set
\[
G := \sum_{L} \sum_{P \in S_L} a_P F_P^\chi, \qquad M := \sum_{L} L^{d-1} \# S_L.
\]
Then for every $0 < \delta < 1$ and every $\lambda \ge (2U)^{1/p_c}$,
\begin{equation}\label{eq:dist-bound}
\big|\{x \in \R^d : |G(x)| \ge \lambda\}\big| \lesssim_{\delta,d,\chi} \lambda^{-p_c(1-\delta)} M,
\end{equation}
with implicit constant independent of the number of nonempty slices $S_L$ and of the maximum radius.
\end{proposition}

\begin{proposition}\label{prop:reduction-to-dist}
Proposition~\ref{prop:dist-est} implies the inequality of Theorem~\ref{thm:sph}\textup{(i)} for $F_P^\chi$: for every $d \ge 3$, every $1 < p < p_c$, every $\chi \in C_c^\infty((0,\infty))$, every finite $1$-separated set $\cP \subset \R^d \times [1,\infty)$, and arbitrary complex coefficients $\{c_P\}_{P \in \cP}$,
\begin{equation}\label{eq:discrete-sph}
\Big\|\sum_{P \in \cP} c_P F_P^\chi\Big\|_{L^p(\R^d)}^p
\lesssim_{p,d,\chi} \sum_{P \in \cP} r^{d-1} |c_P|^p.
\end{equation}
\end{proposition}

Here is the reason. If the density $U$ of a family is large compared with $\lambda^{p_c}$, then its spheres overlap so much that their union is small, and we bound the level set by the volume of this union. If $U$ is small compared with $\lambda^{p_c}$, we use \eqref{eq:dist-bound}. Both bounds gain a power of $U$, so we can sum over all densities. The small power $\delta$ is harmless because $p<p_c$ is an open condition. The details are in Appendix~\ref{app:prelim}. The inequality for $K_P^\chi$ follows from the one for $F_P^\chi$, since a sum of functions $K_P^\chi$ is a rapidly convergent series of Fourier multipliers applied to sums of functions $F_P^\chi$ and to complex conjugates of such sums (Appendix~\ref{sec:continuous}).
\section{Counting tangent spheres in three dimensions}\label{sec:d3-geometry}

In this section $d=3$, so $P=(y,r)\in\R^3\times\R$ and $\pi_\omega P=r+\ip{y}{\omega}$ for $\omega\in\Sp^2$. For $\theta \in \Sp^2$, we write $P_{\theta^\perp} v := v - \ip{v}{\theta}\theta$ for the orthogonal projection of $v \in \R^3$ onto $\theta^\perp$.

\subsection{Why it is not enough to count pairs}\label{subsec:null-line}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\node[anchor=west,font=\normalsize\bfseries] at (-2.6,2.95) {(a) All contacts at one point};
\foreach \mm in {0,...,5} \draw[accent,line width=0.8pt] ({-2.2+1.15+0.21*\mm},0) circle[radius={1.15+0.21*\mm}];
\foreach \mm in {0,...,5} \fill[accent] ({-2.2+1.15+0.21*\mm},0) circle[radius=1.3pt];
\filldraw[fill=falsecolor,draw=white,line width=0.6pt] (-2.2,0) circle[radius=3.2pt];
\node[anchor=east,align=right] at (-2.35,0) {one\\ contact\\ point};
\draw[<-,black,line width=0.6pt] (-0.03,-0.09) -- (1.55,-1.95);
\node[anchor=north west,align=left] at (1.3,-1.9) {centers on a line,\\ radii $L+m$};
\end{scope}
\begin{scope}[xshift=7.4cm]
\node[anchor=west,font=\normalsize\bfseries] at (-2.6,2.95) {(b) Contacts at four spread points};
\draw[newcolor,line width=1.8pt] (0,0) circle[radius=2.2];
\foreach \ang/\rad in {25/0.8,118/1.0,205/0.7,300/0.92} {
  \draw[accent,line width=0.8pt] ({(2.2-\rad)*cos(\ang)},{(2.2-\rad)*sin(\ang)}) circle[radius=\rad];
  \fill[accent] ({(2.2-\rad)*cos(\ang)},{(2.2-\rad)*sin(\ang)}) circle[radius=1.3pt];
  \filldraw[fill=falsecolor,draw=white,line width=0.6pt] ({2.2*cos(\ang)},{2.2*sin(\ang)}) circle[radius=3.2pt];
}
\node[newcolor!80!black,anchor=west,align=left] at (2.32,0.05) {at most two\\ spheres contain\\ and touch all four};
\end{scope}
\end{tikzpicture}
\caption{Internally tangent spheres in $\R^3$, drawn in cross-section. (a) The spheres of Remark~\ref{rem:null-line} all touch at one point, so every pair interacts, but only near one direction. (b) If four spheres touch a fifth sphere from the inside at points that do not lie near a common plane, then they determine the fifth sphere up to two choices. The picture is only schematic, since the four points cannot lie in a single plane section.}
\label{fig:touch}
\end{figure}

We first show that the loss described in Section~\ref{subsec:d3-obstruction} occurs if one only uses the size of the scalar products.

\begin{remark}[Spheres that touch at one point]\label{rem:null-line}
Consider the $D$ mutually internally tangent spheres
\begin{equation}\label{eq:null-line-counterexample}
P_m := (m e_1,\ L + m) \in \R^3 \times [L, 2L), \qquad m = 1, 2, \dots, D \qquad (4 \le D \le L/2).
\end{equation}
Then $|P_m - P_{m'}| = \sqrt{2}|m - m'|$, so $\{P_m\}_{m=1}^D$ is $1$-separated and satisfies the ball condition \eqref{eq:frostman} with $U = O(1)$. We also have $|y_m - y_{m'}| = |m - m'| = |r_m - r_{m'}|$. The positive kernel that bounds the scalar products of spheres in \cite[(6.3)]{Lai2026Annulus}, where $N=20$, is
\[
K_1(P_m, P_{m'}) := \frac{r_m r_{m'}}{1 + |y_m - y_{m'}|} \sum_{\pm,\pm} \big(1 + |r_m \pm r_{m'} \pm |y_m - y_{m'}||\big)^{-N}.
\]
For every fixed $N>0$ and all $m\ne m'$ it satisfies $K_1(P_m, P_{m'}) \gtrsim L^2 |m - m'|^{-1}$, because one of the four terms equals $1$. Summing over the $\asymp D^2$ pairs with $D/4 \le |P_m - P_{m'}| \le D$ yields
\[
\sum_{\substack{1 \le m, m' \le D \\ D/4 \le |P_m - P_{m'}| \le D}} K_1(P_m, P_{m'}) \gtrsim D^2 \cdot \frac{L^2}{D} = L^2 D \asymp \sum_{m=1}^D r_m^2.
\]
So a bound for this kernel that uses only the ball condition and the total mass $\sum_m r_m^2$ cannot gain a power of $D$. The scalar products of the half-waves themselves also have this size. With $t=r_m-r_{m'}$ we have $\int_{\Sp^2}e(-\rho\,\pi_\omega(P_m-P_{m'}))\,d\sigma(\omega)=\frac{1-e(-2\rho t)}{i\rho t}$, and therefore
\[
\ip{F_{P_m}^\chi}{F_{P_{m'}}^\chi}=\frac{r_mr_{m'}}{i(r_m-r_{m'})}\int_0^\infty\frac{|\chi(\rho)|^2}{\rho}\,d\rho+O_{N,\chi}\big(L^2|m-m'|^{-N}\big).
\]
The factor $1/(r_m-r_{m'})$ changes sign, and for this family Hilbert's inequality even gives $\|\sum_ma_mF_{P_m}^\chi\|_2^2\lesssim\sum_m|a_m|^2r_m^2$. So the loss comes from the absolute values. This does not contradict \cite[Lemma~6.4]{Lai2026Annulus}, which uses a larger weight adapted to product coefficients.
\end{remark}

The spheres $P_m$ all touch at the point $-Le_1$ (Figure~\ref{fig:touch}(a)). We therefore keep track of the direction of contact. Consider spheres whose parameters are at distance about $H$ from one another. Put $A=H^{1/2}$ and divide each sphere into caps of angular radius $1/A$ with centers $\theta$ in a finite set $\Theta_A\subset\Sp^2$. Two of the spheres, $P$ and $Q$, interact on the cap $\theta$ when
\[
\pi_\theta(P-Q)\ \text{ is small, and }\ P_{\theta^\perp}(y_P-y_Q)\ \text{ is at most about } H/A=A .
\]
The first condition says that the two tangent planes in direction $\theta$ nearly coincide, and the second that the direction in which the spheres touch lies in the cap. There are about $A^2=H$ caps on each sphere. If the family has $N$ spheres, then at most about $NH$ caps can be involved. We show that the number of matched caps is much smaller, at most $NH^{9/10}$.

\subsection{Four light cones}\label{subsec:d3-matching}

Fix four spheres $P_i=(y_i,r_i)$ and look for a sphere $Q=(z,\rho)$ that is internally tangent to all of them, so that $|y_i-z|=|r_i-\rho|$. In other words, $Q$ lies on four light cones in $\R^{3+1}$. The difference of the equations of two cones is linear. For four spheres in general position the four equations therefore leave a line, and the line meets a cone in at most two points.

This already gives a count in a model case. Suppose that every sphere $Q$ in a family of $N$ spheres contains $d(Q)$ others that touch it, in $d(Q)$ different directions, and that no circle on $\Sp^2$ contains more than half of these directions. We count the five-tuples $(Q;P_1,\dots,P_4)$ in which $Q$ touches all four $P_i$ and the four directions do not lie on one circle. If $d(Q)$ is larger than a constant, then we can choose $P_1,P_2,P_3$ almost freely, and $P_4$ only has to avoid the circle through the first three directions, so there are at least $c\,d(Q)^4$ five-tuples with this $Q$. On the other hand, four spheres that occur in such a five-tuple admit at most two such spheres $Q$. Hence $\sum_Qd(Q)^4\lesssim N^4$, and by H\"older's inequality
\[
\sum_Qd(Q)\le N^{3/4}\Big(\sum_Qd(Q)^4\Big)^{1/4}\lesssim N^{7/4}.
\]
For $N\approx H$ this is $NH^{3/4}$, much less than the trivial bound $NH$.

In the proof below the contacts are not exact and two directions may be close to each other. This costs part of the gain, and we obtain $NH^{9/10}$. The next lemma replaces the statement that four spheres admit at most two choices of $Q$. Counting tangencies through the intersections of several annuli is also the idea of Cladek's work in dimensions three and four \cite[Lemma~6.1 and Corollary~6.2]{Cladek2018}.

Equip $\R^{3+1} = \R^3 \times \R$ with the Lorentzian quadratic form and bilinear form
\[
\mathfrak{q}(\Delta) := \abs{\Delta_z}^2 - \Delta_\rho^2,
\qquad
B(u, v) := \ip{u_z}{v_z} - u_\rho v_\rho,
\]
for $\Delta = (\Delta_z, \Delta_\rho)$, $u = (u_z, u_\rho)$, $v = (v_z, v_\rho) \in \R^3 \times \R$. Clearly $\abs{B(u, v)} \le \norm{u}\norm{v}$ and $\abs{\mathfrak{q}(u)} \le \norm{u}^2$ with respect to the Euclidean norm $\norm{\cdot}$ on $\R^4$.

\begin{lemma}[Four light cones]\label{lem:four-light-cone}
Fix $C_0, C_1 \ge 1$, $c_0 > 0$, and exponents $\gamma, \delta, \alpha > 0$ satisfying $\delta + 16\gamma + 5\alpha/2 < 1/2$. Suppose $H \ge 2$ is sufficiently large in terms of $C_0, C_1, c_0, \gamma, \delta, \alpha$. Let $P_i = (y_i, r_i) \in B(0, C_0 H) \subset \R^4$ ($i = 1, 2, 3, 4$), let $\epsilon \in \{+1, -1\}$, and suppose $Q = (z, \rho) \in B(0, C_0 H)$ satisfies:
\begin{enumerate}[label=(\alph*)]
\item $L_i := \abs{y_i - z} \in [\tfrac{1}{2} H^{1-4\gamma}, 4C_0 H]$ and $\abs{(r_i - \rho) + \epsilon L_i} \le C_1 H^\delta$ for $i = 1, 2, 3, 4$;
\item setting $\tilde\theta_i := (y_i - z)/L_i \in \Sp^2$, the $4 \times 4$ matrix with rows $(\tilde\theta_i, 1)$ obeys
\begin{equation}\label{eq:det-lower}
\abs{\det(\tilde\theta_1, 1;\, \tilde\theta_2, 1;\, \tilde\theta_3, 1;\, \tilde\theta_4, 1)} \ge c_0 H^{-5\alpha/2}.
\end{equation}
\end{enumerate}
Then there exists a constant $C = C(C_0, C_1, c_0)$ and a vector $u_0 \in \R^4$ (depending only on $P_1, \dots, P_4, Q$) such that every $Q' = (z', \rho') \in B(0, C_0 H)$ satisfying
\begin{equation}\label{eq:Qprime-cones}
\abs{(r_i - \rho') + \epsilon \abs{y_i - z'}} \le C_1 H^\delta \qquad (i = 1, 2, 3, 4)
\end{equation}
lies in the union of at most two Euclidean balls of radius $R_{\mathrm{ball}} := C H^{\delta + 32\gamma + 5\alpha}$: specifically, either $\norm{Q' - Q} \le R_{\mathrm{ball}}$, or $\mathfrak{q}(u_0) \ne 0$ and $\norm{Q' - (Q + (2/\mathfrak{q}(u_0)) u_0)} \le R_{\mathrm{ball}}$, where $\mathfrak{q}(z, \rho) := \abs{z}^2 - \rho^2$.
\end{lemma}

\begin{proof}
For each $i \in \{1, 2, 3, 4\}$, hypothesis~(a) gives $\abs{L_i - \epsilon(\rho - r_i)} \le C_1 H^\delta$, and since $P_i, Q \in B(0, C_0 H)$ we have $L_i + \abs{\rho - r_i} \le 4C_0 H$, hence
\[
\abs{\abs{z - y_i}^2 - (\rho - r_i)^2} = \abs{L_i - \epsilon(\rho - r_i)}\,\abs{L_i + \epsilon(\rho - r_i)} \le 4 C_0 C_1 H^{1+\delta}.
\]
By the same calculation from~\eqref{eq:Qprime-cones}, $\abs{\abs{z' - y_i}^2 - (\rho' - r_i)^2} \le 4 C_0 C_1 H^{1+\delta}$. Put $\Delta = (\Delta_z, \Delta_\rho) := Q' - Q$ and $w_i := (y_i - z, \rho - r_i) \in \R^4$. Expanding around $Q$ gives the exact identity
\[
\bigl(\abs{z' - y_i}^2 - (\rho' - r_i)^2\bigr) - \bigl(\abs{z - y_i}^2 - (\rho - r_i)^2\bigr) = \mathfrak{q}(\Delta) - 2\ip{w_i}{\Delta}.
\]
Let $W$ be the $4 \times 4$ matrix with rows $w_1^\top, \dots, w_4^\top$, and let $\mathbf{1} = (1, 1, 1, 1)^\top$. Then
\begin{equation}\label{eq:W-system}
2 W \Delta = \mathfrak{q}(\Delta)\mathbf{1} + e, \qquad \norm{e} \le 16 C_0 C_1 H^{1+\delta}.
\end{equation}

We next bound $\norm{W^{-1}}$ from above. By~(a),
\[
w_i = L_i(\tilde\theta_i, \epsilon) + (0, \rho - r_i - \epsilon L_i), \qquad \abs{\rho - r_i - \epsilon L_i} \le C_1 H^\delta.
\]
Expanding $\det W$ by multilinearity in the rows and using $\norm{w_i} \le 4C_0 H$, $\abs{\epsilon} = 1$, and~\eqref{eq:det-lower}, we obtain
\[
\abs{\det W} \ge L_1 L_2 L_3 L_4 \abs{\det(\tilde\theta_1, 1;\, \dots;\, \tilde\theta_4, 1)} - C' H^{3+\delta} \ge \tfrac{1}{32} c_0 H^{4 - 16\gamma - 5\alpha/2}
\]
for $H$ sufficiently large, since $\delta < 1 - 16\gamma - 5\alpha/2$. Every cofactor of $W$ is $O_{C_0}(H^3)$, so Cramer's rule gives
\begin{equation}\label{eq:Winv-bound}
\norm{W^{-1}} \lesssim_{C_0, c_0} H^{-1 + 16\gamma + 5\alpha/2}.
\end{equation}

Set $u_0 := W^{-1}\mathbf{1}$, $\eta := \frac{1}{2} W^{-1} e$, and $t := \frac{1}{2} \mathfrak{q}(\Delta) \in \R$. Multiplying~\eqref{eq:W-system} by $\frac{1}{2} W^{-1}$ gives
\[
\Delta = t u_0 + \eta,
\]
with $\norm{u_0} \lesssim H^{-1 + 16\gamma + 5\alpha/2}$ and $\norm{\eta} \lesssim H^{\delta + 16\gamma + 5\alpha/2}$ by~\eqref{eq:Winv-bound}. Since $\norm{\Delta} \le 2C_0 H$ and $\norm{\eta} \le H$ for large $H$, we have
\[
\abs{t}\norm{u_0} = \norm{\Delta - \eta} \le \norm{\Delta} + \norm{\eta} \lesssim H.
\]
Substituting $\Delta = t u_0 + \eta$ into $2t = \mathfrak{q}(\Delta)$ yields
\[
2t = \mathfrak{q}(t u_0 + \eta) = \mathfrak{q}(u_0) t^2 + 2 t B(u_0, \eta) + \mathfrak{q}(\eta),
\]
and therefore
\begin{equation}\label{eq:quad-factor}
\abs{t\bigl(\mathfrak{q}(u_0) t - 2\bigr)} = \abs{2t B(u_0, \eta) + \mathfrak{q}(\eta)} \le 2(\abs{t}\norm{u_0})\norm{\eta} + \norm{\eta}^2 \lesssim H\norm{\eta}.
\end{equation}
There are two cases.
\begin{itemize}
\item \emph{Case 1: $\abs{\mathfrak{q}(u_0) t} \le 1$.} Then $\abs{\mathfrak{q}(u_0) t - 2} \ge 1$, so~\eqref{eq:quad-factor} gives $\abs{t} \lesssim H\norm{\eta}$. Consequently,
\[
\norm{\Delta} \le \abs{t}\norm{u_0} + \norm{\eta} \lesssim (H\norm{u_0} + 1)\norm{\eta} \lesssim H^{\delta + 32\gamma + 5\alpha}.
\]
\item \emph{Case 2: $\abs{\mathfrak{q}(u_0) t} > 1$.} Then necessarily $\mathfrak{q}(u_0) \ne 0$, and dividing~\eqref{eq:quad-factor} by $\abs{\mathfrak{q}(u_0) t} > 1$ yields
\[
\Bigl\lvert t - \frac{2}{\mathfrak{q}(u_0)}\Bigr\rvert = \frac{\abs{t(\mathfrak{q}(u_0)t - 2)}}{\abs{\mathfrak{q}(u_0)t}} \le \abs{t(\mathfrak{q}(u_0)t - 2)} \lesssim H\norm{\eta}.
\]
Consequently,
\[
\Bigl\lVert \Delta - \frac{2}{\mathfrak{q}(u_0)} u_0 \Bigr\rVert \le \Bigl\lvert t - \frac{2}{\mathfrak{q}(u_0)} \Bigr\rvert \norm{u_0} + \norm{\eta} \lesssim (H\norm{u_0} + 1)\norm{\eta} \lesssim H^{\delta + 32\gamma + 5\alpha}.
\]
\end{itemize}
This proves the lemma.
\end{proof}

The lemma applies when the four directions of contact do not lie near a common plane in $\R^3$. We find such directions with the following count, which rests on Archimedes' theorem that a zone of height $h$ on the unit sphere has area $2\pi h$.

\begin{lemma}[Archimedes spherical-zone cap count]\label{lem:archimedes-zone}
Let $A \ge 2$ and let $\Theta_A \subset \Sp^2$ be a $c_{\mathrm{sep}}/A$-separated set ($c_{\mathrm{sep}} > 0$). For every affine plane $\Pi = \{x \in \R^3 : \ip{x}{n} = c_0\}$ ($\abs{n} = 1$, $c_0 \in \R$) and every $w \ge A^{-1}$, the spherical zone $Z(\Pi, w) := \{\omega \in \Sp^2 : \dist(\omega, \Pi) \le w\}$ satisfies
\[
\#\bigl(\Theta_A \cap Z(\Pi, w)\bigr) \lesssim_{c_{\mathrm{sep}}} w A^2.
\]
Similarly, for every $\omega_0 \in \Sp^2$ and every $r \ge A^{-1}$, $\#(\Theta_A \cap B(\omega_0, r)) \lesssim_{c_{\mathrm{sep}}} r^2 A^2$.
\end{lemma}

\begin{proof}
Set $r_0 := \frac{\min(c_{\mathrm{sep}}, 1)}{4A} \le \frac{1}{8}$. The spherical caps $B_{\Sp^2}(\theta, r_0)$ for $\theta \in \Theta_A \cap Z(\Pi, w)$ are pairwise disjoint, each has surface area $\gtrsim_{c_{\mathrm{sep}}} A^{-2}$, and for any $\omega \in B_{\Sp^2}(\theta, r_0)$ Cauchy--Schwarz gives
\[
\abs{\ip{\omega}{n} - c_0} \le \abs{\ip{\theta}{n} - c_0} + \abs{\omega - \theta} \le w + r_0 \le \tfrac{5}{4} w.
\]
By Archimedes' hat-box theorem (cylindrical projection onto the unit cylinder coaxial with $n$ preserves surface area), the spherical zone $\{\omega \in \Sp^2 : \abs{\ip{\omega}{n} - c_0} \le \tilde w\}$ has area
\[
2\pi\,\bigl\lvert [c_0 - \tilde w, c_0 + \tilde w] \cap [-1, 1] \bigr\rvert \le 4\pi \tilde w,
\]
uniformly in $c_0 \in \R$. Dividing by the cap area $\gtrsim_{c_{\mathrm{sep}}} A^{-2}$ proves the first claim. The second claim follows in the same way from the surface area bound $\Area(B_{\Sp^2}(\omega_0, r + r_0)) \lesssim r^2$.
\end{proof}

We now state the count in the form in which we use it. In Section~\ref{subsec:distant-overview} we compare spheres with parameters in two distant parts $X$ and $Y$ of a cube of side $H$. If the caps of $P\in X$ and of $Q\in Y$ in the same direction $\theta$ interfere with each other, then we delete one of them and charge this to the pair. Each cap is used at most once, so the pairs form a matching between the caps of the two families. A sphere has about $A^2\approx H$ caps, and the trivial bound for the number of pairs is a constant times $NH$. The numbers $\eta_0,\tau,\gamma,\kappa$ in the statement are tiny, and on a first reading they can be set to zero. Then the proof needs an $\alpha$ with $\frac34+\frac{5\alpha}4<1-\alpha$, that is, $\alpha<\frac19$, and we take $\alpha=\frac{11}{100}$.

\begin{proposition}[Matched caps]\label{prop:d3-matching}
Fix $C_0, C_1 \ge 1$ and $c_{\mathrm{sep}} > 0$, and put $\eta_0 := 10^{-5}$ and $c_\star := 1/10$. Let $H \ge 2$, and let $X, Y \subset B(0, C_0 H) \subset \R^4$ be finite sets with $N := \max(\#X, \#Y) \le H^{1+\eta_0}$ such that $Y$ obeys the one-dimensional Frostman ball bound
\begin{equation}\label{eq:Y-frostman}
\#(Y \cap B(x, h)) \le H^{\eta_0} h \qquad \text{for all } x \in \R^4,\; 1 \le h \le H.
\end{equation}
Let $A \in [H^{(1-\tau)/2}, H^{1/2}]$ with $0 < \tau \le \eta_0$, and let $\Theta_A \subset \Sp^2$ be a $c_{\mathrm{sep}}/A$-separated set. Suppose $\cM$ is a matching between vertex sets $X \times \Theta_A$ and $Y \times \Theta_A$ (so every vertex $(P, \theta)$ and $(Q, \theta)$ is incident to at most one edge) whose edges $((P, \theta), (Q, \theta))$ satisfy, with $0 < \gamma, \kappa \le \eta_0$,
\begin{equation}\label{eq:d3-match-cond}
\abs{P - Q} \ge H^{1 - 4\gamma},
\qquad
\abs{\pi_\theta(P - Q)} \le C_1 H^{2\kappa},
\qquad
\abs{P_{\theta^\perp}(y_P - y_Q)} \le C_1 A H^{2\kappa}.
\end{equation}
Then
\begin{equation}\label{eq:d3-match-bound}
\#\cM \lesssim_{C_0, C_1, c_{\mathrm{sep}}} N H^{1 - c_\star} = N H^{9/10}.
\end{equation}
\end{proposition}

\begin{proof}
We may assume $N \ge 1$ (otherwise $\cM = \emptyset$) and that $H$ is larger than a constant depending on $C_0, C_1, c_{\mathrm{sep}}$, since for bounded $H$ we have $\#\cM \le N \#\Theta_A \lesssim_{c_{\mathrm{sep}}} N H$. Write $v = y_P - y_Q$ and $t = r_P - r_Q$ for an edge $((P, \theta), (Q, \theta)) \in \cM$. Since $\abs{t + \ip{v}{\theta}} \le C_1 H^{2\kappa}$ and $\abs{P - Q} \ge H^{1 - 4\gamma}$, we have $\abs{v} \ge \frac{1}{2} H^{1 - 4\gamma}$. Let $\epsilon := \sgn(\ip{v}{\theta}) \in \{+1, -1\}$ (taking $+1$ if $0$). Then $\abs{P_{\theta^\perp} v} \le C_1 H^{1/2 + 2\kappa}$ implies
\[
\ip{v}{\theta} = \epsilon \sqrt{\abs{v}^2 - \abs{P_{\theta^\perp} v}^2} = \epsilon\abs{v} + O\Bigl(\frac{H^{1 + 4\kappa}}{H^{1 - 4\gamma}}\Bigr) = \epsilon\abs{v} + O(H^{\delta}),
\]
where $\delta := 4\kappa + 4\gamma$. Combining this with $\abs{t + \ip{v}{\theta}} \le C_1 H^{2\kappa}$ gives
\begin{equation}\label{eq:match-cone-dir}
\abs{(r_P - r_Q) + \epsilon\abs{y_P - y_Q}} \lesssim H^\delta,
\qquad
\Bigl\lvert \theta - \epsilon \frac{y_P - y_Q}{\abs{y_P - y_Q}} \Bigr\rvert \lesssim H^{-1/2 + 2\kappa + 4\gamma}.
\end{equation}

Split $\cM = \cM_+ \cup \cM_-$ according to $\epsilon = \pm 1$ and fix one sign $\epsilon$. For a fixed pair $(P, Q) \in X \times Y$, applying Lemma~\ref{lem:archimedes-zone} to a cap of radius $\max(C H^{-1/2 + 2\kappa + 4\gamma}, A^{-1})$ around $\epsilon (y_P - y_Q)/\abs{y_P - y_Q}$ shows that at most $O(A^2 \max(H^{-1 + 4\kappa + 8\gamma}, A^{-2})) = O(H^{4\kappa + 8\gamma})$ directions $\theta \in \Theta_A$ can match $P$ to $Q$. Retaining one edge of $\cM_\epsilon$ per pair $(P, Q)$ yields a simple bipartite graph $\cM'_\epsilon \subset X \times Y$ such that
\[
M' := \#\cM'_\epsilon \gtrsim H^{-4\kappa - 8\gamma} \#\cM_\epsilon,
\]
and for each $Q \in Y$, its neighbors $P \in N'(Q)$ carry pairwise distinct grid directions $\theta(P, Q) \in \Theta_A$ satisfying~\eqref{eq:match-cone-dir}.

Set $\alpha := 11/100$, so $1 - \alpha = 0.89$. We claim that $M' < N H^{1 - \alpha}$ for sufficiently large $H$, which directly gives $\#\cM_\epsilon \lesssim H^{4\kappa + 8\gamma} M' \lesssim N H^{0.89 + 4\kappa + 8\gamma} \le N H^{9/10}$ (since $4\kappa + 8\gamma \le 1.2 \cdot 10^{-4} < 0.01$). Suppose for contradiction that $M' \ge N H^{1 - \alpha}$. Let $d(Q) := \# N'(Q)$ and define $Y_{\mathrm{rich}} := \{Q \in Y : d(Q) \ge \frac{1}{2} H^{1 - \alpha}\}$. Then
\[
\sum_{Q \in Y_{\mathrm{rich}}} d(Q) \ge M' - \tfrac{1}{2} N H^{1 - \alpha} \ge \tfrac{1}{2} M'.
\]

For each $Q \in Y_{\mathrm{rich}}$, we count ordered $4$-tuples $(P_1, P_2, P_3, P_4) \in N'(Q)^4$ whose unit vectors $\tilde\theta_i := (y_{P_i} - y_Q)/\abs{y_{P_i} - y_Q} \in \Sp^2$ satisfy~\eqref{eq:det-lower}:
\begin{itemize}
\item Choose $P_1 \in N'(Q)$ arbitrarily ($d(Q)$ choices).
\item Choose $P_2 \in N'(Q)$ with $\abs{\tilde\theta_2 - \tilde\theta_1} \ge c_1 H^{-\alpha/2}$. If this fails, then by~\eqref{eq:match-cone-dir} the grid vector $\epsilon\theta(P_2, Q)$ lies in $B(\tilde\theta_1, 2c_1 H^{-\alpha/2})$ (since $H^{-1/2 + 2\kappa + 4\gamma} \ll H^{-\alpha/2}$). By Lemma~\ref{lem:archimedes-zone}, at most $C c_1^2 H^{-\alpha} A^2 \le C c_1^2 H^{1 - \alpha} \le \frac{1}{4} d(Q)$ neighbors are excluded for small $c_1$, leaving at least $\frac{3}{4} d(Q)$ choices.
\item Choose $P_3 \in N'(Q)$ with $\dist(\tilde\theta_3, \Pi_{12}) \ge c_2 H^{-\alpha}$, where $\Pi_{12} \subset \R^3$ is a $2$-plane through the origin containing $\tilde\theta_1$ and $\tilde\theta_2$ (unique unless $\tilde\theta_2 = -\tilde\theta_1$, in which case pick any $2$-plane through the origin containing $\tilde\theta_1$). By~\eqref{eq:match-cone-dir} and Lemma~\ref{lem:archimedes-zone} applied to $\Pi_{12}$, at most $C c_2 H^{-\alpha} A^2 \le \frac{1}{4} d(Q)$ neighbors are excluded for small $c_2$, leaving at least $\frac{3}{4} d(Q)$ choices.
\item Choose $P_4 \in N'(Q)$ with $\dist(\tilde\theta_4, \Aff(\tilde\theta_1, \tilde\theta_2, \tilde\theta_3)) \ge c_2 H^{-\alpha}$. Again by~\eqref{eq:match-cone-dir} and Lemma~\ref{lem:archimedes-zone} applied to the affine plane $\Aff(\tilde\theta_1, \tilde\theta_2, \tilde\theta_3)$, at most $C c_2 H^{-\alpha} A^2 \le \frac{1}{4} d(Q)$ neighbors are excluded, leaving at least $\frac{3}{4} d(Q)$ choices.
\end{itemize}
For every resulting $4$-tuple, the simplex $\operatorname{conv}(\tilde\theta_1, \tilde\theta_2, \tilde\theta_3, \tilde\theta_4) \subset \R^3$ has base edge $\ge c_1 H^{-\alpha/2}$, triangular face area $\ge \frac{1}{2} c_1 c_2 H^{-3\alpha/2}$, and altitude $\ge c_2 H^{-\alpha}$, so
\[
\abs{\det(\tilde\theta_1, 1;\, \tilde\theta_2, 1;\, \tilde\theta_3, 1;\, \tilde\theta_4, 1)} = 6\Vol(\operatorname{conv}(\tilde\theta_1, \dots, \tilde\theta_4)) \ge c_1 c_2^2 H^{-5\alpha/2}.
\]
Call such a $5$-tuple $(Q; P_1, P_2, P_3, P_4)$ \emph{good}. By H\"older's inequality over $Y_{\mathrm{rich}}$, the total number $\mathcal{T}$ of good $5$-tuples satisfies
\begin{equation}\label{eq:5tuple-lower}
\mathcal{T} \gtrsim \sum_{Q \in Y_{\mathrm{rich}}} d(Q)^4 \gtrsim \frac{(M')^4}{N^3}.
\end{equation}

On the other hand, fix any $4$-tuple $(P_1, P_2, P_3, P_4) \in X^4$ that appears in at least one good $5$-tuple, and fix one such witness $Q$. By Lemma~\ref{lem:four-light-cone} (valid since $\delta + 16\gamma + 5\alpha/2 < 0.28 < 1/2$), every other $Q' \in Y$ forming a good $5$-tuple with $(P_1, P_2, P_3, P_4)$ lies in the union of at most two balls of radius $R_{\mathrm{ball}} = C H^{\delta + 32\gamma + 5\alpha}$. By~\eqref{eq:Y-frostman}, there are at most $O(H^{\eta_0} R_{\mathrm{ball}})$ such points $Q' \in Y$. Summing over all $N^4$ tuples in $X^4$ yields
\begin{equation}\label{eq:5tuple-upper}
\mathcal{T} \lesssim N^4 H^{\eta_0 + \delta + 32\gamma + 5\alpha}.
\end{equation}
Comparing~\eqref{eq:5tuple-lower} and~\eqref{eq:5tuple-upper}, and using $N \le H^{1 + \eta_0}$, we obtain
\[
M' \lesssim N^{7/4} H^{(\eta_0 + \delta + 32\gamma + 5\alpha)/4} \le N H^{3/4 + \eta_0 + (\delta + 32\gamma + 5\alpha)/4}.
\]
Since $\eta_0, \gamma, \kappa \le 10^{-5}$, $\delta = 4\kappa + 4\gamma \le 8 \cdot 10^{-5}$, and $\alpha = 11/100$, the exponent on the right is at most
\[
\frac{3}{4} + \frac{55}{400} + 10^{-3} = 0.8885 < 0.89 = 1 - \alpha,
\]
contradicting $M' \ge N H^{1 - \alpha}$ for large $H$. Summing over $\epsilon = \pm 1$ proves~\eqref{eq:d3-match-bound}.
\end{proof}

\subsection{Spheres of very different sizes}\label{subsec:d3-wide}

A sphere of radius $R\ge T^8$ looks like a plane inside a ball of radius $T$. The spheres $Q$ of radius at most $T$ that touch it there form, up to a small error, a hyperplane $\{Q:\pi_{\omega_j}Q=s_j\}$ in $\R^4$. We need to know how often such hyperplanes pass near the points of a given set, again counted with directions.

\begin{proposition}[Three-point spherical-cap incidence in $\R^{3+1}$]\label{prop:d3-wide-contact}
Fix $C \ge 1$, $C' \ge C$, $C_0 \ge 1$, and $c_{\mathrm{sep}} > 0$. Let $T \ge 2$, and let $X \subset B(0, CT) \subset \R^4$ be a finite set of $N$ points satisfying
\begin{equation}\label{eq:X-T-density}
\#(X \cap B(x, h)) \le C D h \qquad \text{for all } x \in \R^4,\; 1 \le h \le C' T,
\end{equation}
with $D = T^{1/100}$. Let $T^{0.49} \le A \le T^{1/2}$ and let $\Theta \subset \Sp^2$ be a $c_{\mathrm{sep}}/A$-separated set. Given $B$ pairs $(\omega_j, s_j) \in \Sp^2 \times \R$, count $(Q, \theta) \in X \times \Theta$ once if there exists $j$ such that
\begin{equation}\label{eq:wide-contact-cond}
\abs{\omega_j - \theta} \le C_0/A, \qquad \abs{\pi_{\omega_j} Q - s_j} \le m := T^{1/16}.
\end{equation}
Then the total number of counted pairs is at most $C_* A^2 T^{-1/25}(N + B)$, where $C_*$ depends only on $C, C', C_0, c_{\mathrm{sep}}$.
\end{proposition}

This is the analogue of \cite[Proposition~8.2]{Lai2026Plane}. The trivial bound is a constant times $A^2N$, since $\Theta$ has at most $O(A^2)$ points, and the fractions $\frac1{100}$, $\frac1{16}$, $\frac1{25}$ have no special meaning. The term with $B$ is harmless for the following reason. A sphere of radius $R$ meets $O(R^2/T^2)$ cubes of side $T$, and in each of them it gives one pair $(\omega_j,s_j)$. A deleted cap costs about $T^2/A^2$ in $L^1$. So the total cost of the term with $B$ is at most about $T^{-1/25}\sum R^2$, a small fraction of the total mass.

The proof is in Appendix~\ref{subsec:d3-wide-proof}. Its idea is again that contact in several directions determines the position. Here three directions are enough, because we only control the one number $\pi_{\omega_J}(Q-Q')$ for two points $Q,Q'$, while in Section~\ref{subsec:d3-matching} we had to locate the point $Q$ itself. On a small cap of $\Sp^2$ with center $\omega_J$, the function $\omega\mapsto\pi_\omega(Q-Q')$ is almost affine. If it is small at three directions that form a triangle of substantial area, then it is small at $\omega_J$. By Archimedes' theorem on zones this happens, on average over $\omega_J$, for only a few points $Q'$.
\section{How the level-set estimate is proved}\label{sec:architecture}

To prove Proposition~\ref{prop:dist-est}, we split the sum $G$ into two parts. The first part is small in $L^1$, because it is concentrated on a small set. The second part is controlled in $L^2$, because its terms are almost orthogonal. With the right balance, Chebyshev's inequality gives the same power of $\lambda$ for both. This plan is due to Lai, in \cite[\S\S 5, 8, 9]{Lai2026Annulus} for $d\ge4$ and in \cite[\S\S 5, 9--11]{Lai2026Plane} for the plane, which we follow when $d=3$. New in dimension three are the two counts of Section~\ref{sec:d3-geometry}. They show that we can make distant spheres almost orthogonal at a small cost. The complete arguments are in Appendix~\ref{sec:local-iteration} (one cube), Appendix~\ref{sec:high-dim} ($d\ge4$), and Appendix~\ref{sec:d3-assembly} ($d=3$).

\subsection{A decomposition on cubes}\label{subsec:local-overview}

Fix the level $\lambda$ and let $V$ be a power of two comparable to $\lambda^{p_c}$. Radii below a fixed power of $V$ cause no trouble: there are only $O(\log V)$ dyadic intervals, and Lemma~\ref{lem:single-scale} loses only powers of $\log V$, which we can afford because of the factor $\lambda^{p_c\delta}$ in \eqref{eq:dist-bound}.

For larger radii we first look at the parameters in one cube $C\subset\R^{d+1}$ whose side is a power of $V$. Let $P_*=(y_*,r_*)$ be its center, and write the points near this sphere as $x=y_*+(r_*+t)\omega$, so that $t$ is the signed distance to the sphere. If $r_*$ is much larger than the square of the side of $C$, then $|x-y|-r$ is close to $t-\pi_\omega(P-P_*)$ for all $P=(y,r)\in C$. By Lemma~\ref{lem:FP-asymp}, $F_P^\chi(x)$ is then close to $\phi(t-\pi_\omega(P-P_*))$. After a translation in $t$ we have to study
\[
H_C(\phi,b)(\omega,t) = \sum_{P\in\cP_0\cap C} a_P\,b(P,\omega)\,\phi(t-\pi_\omega P), \qquad (\omega,t)\in\Sp^{d-1}\times\R,
\]
where $|a_P|\le1$, $\cP_0$ is a $1$-separated set of $N$ points, and $b$ is a smooth cutoff in the direction. Proposition~\ref{prop:local-iter} constructs cutoffs $1=b_0,b_1,\dots,b_k$, where $b_i$ varies at an angular scale $1/D_i$, and side lengths $X_i,Z_i$ such that, for a given $E\ge1$ and up to factors $V^{\eps}$,
\begin{equation}\label{eq:overview-iter}
\sum_{\ell(Q)=Z_k}\|H_Q(\phi,b_k)\|_{L^1} \lesssim E^{-s(1-(2/q_c)^k)}N,
\qquad
\sum_{\ell(Q)=X_i}\|H_Q(\phi,b_{i-1}-b_i)\|_{L^2}^2 \lesssim EN .
\end{equation}
For $d=3$ we take $X_i=D_i^2$, and for $d\ge4$ a large power of $VD_i$. The side $Z_i$ is larger than $X_i$.

The cutoffs come from a stopping rule. Suppose that before a step the $L^1$ norms on the cubes add up to at most $mN$. We regard them as a mass on the parameter space, and call a ball of radius $h$ heavy if its mass is larger than $\frac Emh$. The radii of disjoint heavy balls add up to at most $mN/\frac Em=m^2N/E$. On a ball of radius $h$ the number $\pi_\omega P$ varies by only $O(h)$, so the functions belonging to this ball are concentrated in a strip $|t-t(\omega)|\lesssim h$. Hence the functions belonging to the heavy balls are concentrated on a set $\mathcal U\subset\Sp^{d-1}\times\R$ of measure at most about $m^2N/E$. A version of Lemma~\ref{lem:single-scale} for sums with cutoffs (Lemma~\ref{lem:iterated-RS}) bounds their $L^{p_c}$ norm by $N^{1/p_c}$, up to logarithms, and by H\"older's inequality the new $L^1$ bound is
\[
\abs{\mathcal U}^{1/q_c}N^{1/p_c}\lesssim\Big(\frac{m^2N}{E}\Big)^{1/q_c}N^{1/p_c}=\Big(\frac{m^2}{E}\Big)^{1/q_c}N .
\]
This is the only place where we use \eqref{eq:RS}. The other functions do not concentrate. They are almost orthogonal, and the squares of their $L^2$ norms add up to at most about $\frac Em\cdot mN=EN$. So each step replaces $m$ by $(m^2/E)^{1/q_c}$. The fixed point of this recursion is $m=E^{-s}$, and this is where the exponent $p_c$ comes from.

Now choose $E=\lambda^{2-p_c}$. Since $s(2-p_c)=p_c-1$, Chebyshev's inequality gives the same bound for both parts:
\[
\lambda^{-1}\cdot E^{-s} = \lambda^{-p_c}, \qquad \lambda^{-2}\cdot E = \lambda^{-p_c}.
\]
This is \eqref{eq:dist-bound}, provided that we can add up the contributions of different cubes. For the $L^1$ part we use the triangle inequality. For the $L^2$ part we need orthogonality between distant cubes.

\subsection{Distant cubes}\label{subsec:distant-overview}

When $d\ge4$, the scalar products decay fast enough. By Lemma~\ref{lem:angular-inner-prod}, spheres with parameters at distance $W\lesssim L$ have scalar product at most about $L^{2s}W^{-s}$, and the ball condition \eqref{eq:frostman} gives at most about $UW$ such parameters. At larger distances the scalar products decay rapidly. The sum over dyadic $W\ge X$ is at most a constant times $UX^{1-s}L^{2s}$, and this is small because $s>1$ and $X$ is a large power of $VD_i$ with $V\ge2U$. This power also absorbs the derivatives of the cutoffs. Appendix~\ref{sec:high-dim} also treats different ranges of radii in this way.

When $d=3$ we remove caps. Consider a cube of side $H$ in parameter space, divided into subcubes which we may assume are separated by $H^{1-4\gamma}$ for a tiny $\gamma>0$. Let $\Theta_A\subset\Sp^2$ be a grid of directions with spacing $1/A$ and $A\approx H^{1/2}$. Let $P_*=(y_*,r_*)$ now be the center of the cube of side $H$. In the cap around $\theta$ we write $\omega=\theta+v/A+O(A^{-2})$ with $v\perp\theta$ and $|v|\lesssim1$. Since $|y-y_*|\lesssim H$, we have
\[
\pi_\omega(P-P_*)=\pi_\theta(P-P_*)+\Big\langle v,\ \tfrac1AP_{\theta^\perp}(y-y_*)\Big\rangle+O(H/A^2).
\]
We remove the common phase $\rho\,\pi_\omega P_*$. Then the phase of the part of $F_P^\chi$ that belongs to the cap $\theta$ is linear in the frequency variables $\rho$ and $w=\rho v$, up to a smooth error of size $O(H/A^2)$, which is bounded for $A\approx H^{1/2}$. After the inverse Fourier transform in $(\rho,w)$ this part is a wave packet near one point of $\R^3$ (see \eqref{eq:d3-beta}), namely
\[
\beta_{P,\theta} = \Big(\pi_\theta(P-P_*),\ \tfrac1A P_{\theta^\perp}(y-y_*)\Big).
\]
If two of these points are far apart, then the two wave packets are almost orthogonal. Fix $\theta$ and divide $\R^3$ into cells of side $H^{2\kappa}$ with a tiny $\kappa>0$. Points $\beta_{P,\theta}$ from several subcubes may lie in or near the same cell. For this cell and this $\theta$ we keep only the subcube with the most points, and we delete the cap $\theta$ from the spheres of the other subcubes that have points there. After we have done this for all cells and all $\theta$, different subcubes are orthogonal up to a negligible error.

We now count the deleted caps. Suppose that a cell contains $n$ points, and $n_*$ of them come from the subcube that we keep. Then we delete $n-n_*$ caps. A maximal matching between points of different subcubes leaves unmatched points in only one subcube, so it has at least $\frac12(n-n_*)$ pairs. The two caps of a pair have the same direction and lie in or near the same cell. Such a pair satisfies the conditions \eqref{eq:d3-match-cond}. By Proposition~\ref{prop:d3-matching}, the number of deleted caps is at most a constant times $NH^{9/10}$. A cap of angular radius $1/A$ carries at most about $r^2/A^2\approx r^2/H$ of the $L^1$ norm. Together the deleted caps therefore cost
\[
\frac{r^2}{H}\cdot NH^{9/10} = H^{-1/10}\, r^2N
\]
in $L^1$, which is a power gain over the trivial bound $r^2N$. The smooth cutoffs add a similar term, $H^{-\kappa/2}r^2N$. We repeat this along a sequence of cubes from side length $X_i$ up to the scale of the radii. At the last step we take $A$ slightly smaller than $H^{1/2}$. Then $H/A^2$ is a tiny power of $H$, and the exponents change only slightly. Finally we use Proposition~\ref{prop:d3-wide-contact} in the same way to delete the caps on which a sphere is nearly tangent to much larger ones. The result is Proposition~\ref{prop:d3-assembly}: after a change that is small in $L^1$, the $L^2$ norm of the whole sum is controlled by the $L^2$ norms on cubes of side $X_i$. With \eqref{eq:overview-iter} this proves Proposition~\ref{prop:dist-est} for $d=3$.
\section{Local smoothing without loss}\label{sec:local-smoothing}

We now deduce Theorem~\ref{thm:ls}(i) from Theorem~\ref{thm:sph}. Part (ii) follows by duality (Appendix~\ref{subsec:global-weighted-ls}). For part (i), the case of one dyadic frequency is only a change of variables. It remains to see why infinitely many frequencies together cost only a constant. We divide spacetime into cubes. The waves of frequency $2^k$ that start from a cube of side $2^{-m}$, $m\le k$, stay near a shell of thickness $2^{-m}$, and this gives a gain that grows geometrically with $k-m$. So each cube has to pay for essentially one frequency only.

For $d\ge4$ and $q>\frac{2(d-1)}{d-3}$ the theorem is \cite[Theorem~10.1]{HeoNazarovSeeger2011Acta}, and it was known that the inequality for spheres implies local smoothing without loss \cite[\S 8.1]{GrafakosEtAl2017}. Our proof covers the full range. It begins as in \cite[\S 10]{HeoNazarovSeeger2011Acta}: by duality the sum over the frequencies becomes a supremum $\sup_k|g_k|$, and we decompose using the level sets of an associated maximal function. There this is done at each fixed time, with an inequality for spheres that already contains a gain on large cubes. Here we use Whitney cubes in spacetime, and only the inequality of Theorem~\ref{thm:sph}(i) at exponents near the given one. The details are in Appendix~\ref{sec:continuous}.

We need Theorem~\ref{thm:sph}(i) in its continuous form. The next statement follows by averaging over translates of the integer lattice, as in \cite[Corollary~12.1]{Lai2026Plane} (Appendix~\ref{subsec:hns-problem10}).

\begin{corollary}\label{cor:cont-annular}
Let $d \ge 3$, $1 < p < \frac{2d}{d+1}$, and $\chi \in C_c^\infty((0, \infty))$. Then for every measurable $h$ on $\R^d \times (0, \infty)$ with finite right-hand side,
\begin{equation}\label{eq:cont-annular}
\Big\|\int_0^\infty (\check\chi * \sigma_r * h(\cdot, r))\,dr\Big\|_{L^p(\R^d)} \lesssim_{d,p,\chi} \Big(\int_0^\infty \int_{\R^d} |h(y, r)|^p\, dy \, r^{d-1}\,dr\Big)^{1/p}.
\end{equation}
Likewise, for every measurable $h$ on $\R^d \times [1, \infty)$ with finite right-hand side, the same bound holds with $K_{(y,r)}^\chi = (\check\chi * \sigma_r)(\cdot - y)$ replaced by the half-wave atom $F_{(y,r)}^\chi$:
\begin{equation}\label{eq:cont-annular-FP}
\Big\|\int_1^\infty \int_{\R^d} h(y, r) F_{(y,r)}^\chi\,dy\,dr\Big\|_{L^p(\R^d)} \lesssim_{d,p,\chi} \Big(\int_1^\infty \int_{\R^d} |h(y, r)|^p\, dy \, r^{d-1}\,dr\Big)^{1/p}.
\end{equation}
\end{corollary}

As in Theorem~\ref{thm:sph}\textup{(ii)}, the left sides are defined by bounded extension from compactly supported $h$. This is the place where we need coefficients that are not products: below, $h(y,r)$ comes from an arbitrary function of space and time.

\subsection{Duality}\label{subsec:ls-mollifier}

Let $\chi_0 \in C_c^\infty(B(0, 2))$ and $\eta \in C_c^\infty(\{\frac{1}{2} < \abs{\xi} < 2\})$ be real, radial, and smooth functions with
\[
\chi_0(\xi) + \sum_{k = 1}^\infty \eta(2^{-k}\xi) = 1 \qquad (\xi \in \R^d),
\]
and write $P_0 f := \F^{-1}[\chi_0 \widehat{f}\,]$, $P_k f := \F^{-1}[\eta(2^{-k}\cdot)\widehat{f}\,]$ for $k \ge 1$. For $q_c < q < \infty$ the Besov norm in \eqref{eq:zero-loss-ls} is
\[
\norm{f}_{B^{s_+(q)}_{q,q}(\R^d)} = \Bigl(\norm{P_0 f}_q^q + \sum_{k=1}^\infty 2^{kqs_+(q)}\norm{P_k f}_q^q\Bigr)^{1/q}.
\]
Littlewood--Paley theory and the inequality $\sum_k \abs{a_k}^q \le (\sum_k \abs{a_k}^2)^{q/2}$ give the embedding $L^q_{s_+(q)}(\R^d) \subset B^{s_+(q)}_{q,q}(\R^d)$.

The kernel of $e^{it|D|}$ on low frequencies is integrable, uniformly in $t\in[1,2]$, so the term $k=0$ in \eqref{eq:zero-loss-ls} is harmless. For $k\ge1$ put
\[
T_k g(x) := \int_{\R} e^{-it\abs{D}} P_k g(\cdot, t)(x)\,dt .
\]
By duality (Appendix~\ref{subsec:ls-duality}), \eqref{eq:zero-loss-ls} follows from
\begin{equation}\label{eq:ls-dual-goal}
\Bigl(\sum_{k=1}^\infty 2^{-k p s_+(q)} \norm{T_k g_k}_{L^p(\R^d)}^p\Bigr)^{1/p} \lesssim_{p, d} \Bigl\|\sup_{k\ge1}\abs{g_k}\Bigr\|_{L^p(\R^d \times [1, 2])}, \qquad p=q',
\end{equation}
for all sequences $(g_k)_{k\ge1}$ of bounded functions with compact support in $\R^d\times[1,2]$, only finitely many of which are nonzero. The constant must not depend on their number. The supremum on the right is dual to the sum over $k$ on the left side of \eqref{eq:zero-loss-ls}.

\subsection{One dyadic frequency}\label{subsec:ls-single-scale}

If we rescale frequency $2^k$ to frequency $1$, then the times $t\in[1,2]$ become radii of size about $2^k$. The continuous estimate \eqref{eq:cont-annular-FP} then gives the sharp bound at each single frequency. We state it for a slightly larger time interval and a slightly larger annulus. Let $\widetilde{P}_k^\circ$ have a smooth radial symbol $\eta^\circ(2^{-k}\cdot)$ with $0 \le \eta^\circ \le 1$, $\eta^\circ=1$ on $\supp\eta$, and $\supp\eta^\circ\subset\{1/4 < \abs{\xi} < 4\}$.

\begin{lemma}[One dyadic frequency]\label{lem:ls-single}
Let $d \ge 3$ and $1 < p_1 < p_c = \frac{2d}{d+1}$, with $q_1 = p_1'$. For every $k \ge 1$ and every $h \in L^{p_1}(\R^d \times [0.99, 2.01])$ (extended by $0$ outside $\R^d \times [0.99, 2.01]$, understood by density from Schwartz functions supported in $\R^d \times [0.99, 2.01]$),
\begin{equation}\label{eq:ls-single}
\Bigl\lVert \int_{\R} e^{-it\abs{D}} \widetilde{P}_k^\circ h(\cdot, t)\,dt \Bigr\rVert_{L^{p_1}(\R^d)}
\lesssim_{p_1, d} 2^{k s_+(q_1)} \norm{h}_{L^{p_1}(\R^d \times [0.99, 2.01])}.
\end{equation}
\end{lemma}

The proof consists of this change of variables and a count of exponents (Appendix~\ref{subsec:ls-appendix}).

\subsection{All frequencies together}\label{subsec:ls-whitney}

We cannot simply add these bounds over $k$, since each of them is sharp. The next statement deals with all frequencies at once. It is \eqref{eq:ls-dual-goal} with the Lorentz space $L^{p,1}$ in place of $L^p$.

\begin{proposition}\label{prop:ls-lorentz}
Let $d \ge 3$, $1 < p < p_c$ and $q = p'$. For all $(g_k)_{k\ge1}$ as in \eqref{eq:ls-dual-goal},
\begin{equation}\label{eq:ls-lorentz}
\Bigl(\sum_{k=1}^\infty 2^{-k p s_+(q)} \norm{T_k g_k}_{L^p(\R^d)}^p\Bigr)^{1/p}
\lesssim_{p, d} \Bigl\|\sup_{k\ge1}\abs{g_k}\Bigr\|_{L^{p, 1}(\R^d \times [1, 2])}.
\end{equation}
\end{proposition}

The idea of the proof is as follows. Let $G=\sup_k\abs{g_k}$, and let $MG$ be its Hardy--Littlewood maximal function on $\R^{d+1}$. A wave of frequency $2^k$ does not notice changes of $g_k$ at scales below $2^{-k}$. So we may first average $g_k$ in space and time at this scale. For simplicity we again write $g_k$ and $T_k$ for the averaged functions and the slightly modified operators. Then $\abs{g_k}\lesssim\inf_QMG$ on every cube $Q\subset\R^{d+1}$ of side $2^{-k}$, and one function $MG$ controls all the $g_k$.

Fix $j\in\Z$ and consider the cubes $Q$ of side $2^{-k}$, $k\ge1$, with $2^j<\inf_QMG\le2^{j+1}$. They lie in the set $O_j=\{MG>2^j\}$. We collect them into Whitney cubes $W$ of a slightly larger set, with $\sum_W\abs{W}\lesssim\abs{O_j}$. Let $a_{k,W}$ be the part of $g_k$ on the cubes $Q\subset W$, so that $\abs{a_{k,W}}\lesssim2^j$. If $W$ has side $2^{-m}<1$, then only frequencies with $n:=k-m\ge0$ occur on $W$. The wave that starts from $W$ is concentrated near a shell of thickness $2^{-m}$, and the Cauchy--Schwarz inequality and Plancherel's theorem give
\begin{equation}\label{eq:ls-gain}
\norm{T_ka_{k,W}}_{L^1(\R^d)}\lesssim2^{-n\frac{d-1}2}\cdot2^{k\frac{d-1}2}\,2^j\abs{W}.
\end{equation}
For a general function with the same $L^1$ norm we would not have the factor $2^{-n(d-1)/2}$. We interpolate with Lemma~\ref{lem:ls-single} at an exponent $p_1$ between $p$ and $p_c$, and retain part of this gain, namely the factor $2^{-n\theta(d-1)/2}$, where $0<\theta<1$. Now fix $n$. A cube $W$ has side $2^{n-k}$ for only one $k$. So the sum over all frequencies costs nothing, as in \cite[\S 10]{HeoNazarovSeeger2011Acta}:
\[
\sum_{k>n}2^{-kps_+(q)}\Bigl\|T_k\sum_{\ell(W)=2^{n-k}}a_{k,W}\Bigr\|_{L^p(\R^d)}^p
\lesssim2^{-np\theta\frac{d-1}2}\,2^{jp}\sum_W\abs{W}
\lesssim2^{-np\theta\frac{d-1}2}\,2^{jp}\abs{O_j}.
\]
The sum over $n$ converges. Large cubes $W$ are easier. The sum over $j$ leads to $\sum_j2^j\abs{O_j}^{1/p}$, which is comparable to the norm of $MG$ in $L^{p,1}$. The complete proof is in Appendix~\ref{subsec:ls-whitney-proof}.

Finally, real interpolation between two exponents $p$ replaces $L^{p,1}$ by $L^p$ (Appendix~\ref{subsec:ls-interpolation}). This gives \eqref{eq:ls-dual-goal}, and with it Theorem~\ref{thm:ls}(i).

\begin{remark}\label{rem:plane}
The argument of this section works in every dimension $d\ge2$ in which \eqref{eq:cont-annular-FP} holds for all $1<p<p_c$. In the plane, \eqref{eq:cont-annular-FP} follows in the same way from Lai's theorem \cite[Theorem~C]{Lai2026Plane}, which is the main step in that case. Hence \eqref{eq:zero-loss-ls} also holds for $d=2$ and all $4<q<\infty$, and Conjecture~\ref{conj:endpoint} is true in every dimension $d\ge2$.
\end{remark}
\section{Radial multipliers}\label{sec:multipliers}

Theorems~\ref{thm:seeger} and~\ref{thm:lorentz}(i) follow from Theorem~\ref{thm:sph} by arguments of Heo, Nazarov and Seeger \cite[\S\S 6--8]{HeoNazarovSeeger2011Acta}, \cite[Corollary~1.4]{HeoNazarovSeeger2011JGA}. The proofs in Appendix~\ref{app:multipliers} follow the version that Lai gave in the plane \cite[\S\S 13--15]{Lai2026Plane}. We describe the main point.

It is easy to see that the norms of the pieces $H_k=\F^{-1}[\eta\,m(2^k\cdot)]$ are bounded by the norm of $T_m$. For the converse, we decompose $f$ with Whitney cubes $W$ as in Section~\ref{sec:local-smoothing}, but now with the level sets of a square function. On a cube of side $2^{n}$ relative to the wavelength $2^{-k}$, we split the radial kernel $H_k$ at the radius $2^n$. The inner part stays near the cube, and we use only the bound on $L^2$. The outer part is a superposition of spheres of radius $r>2^n$ with centers in $W$. Here Theorem~\ref{thm:sph} gives a bound at an exponent $p_1$ between $p$ and $p_c$, and on $L^1$ we gain the factor $2^{-ns}$. Interpolation leaves a gain $2^{-n\delta}$ with $\delta>0$ (Lemma~\ref{lem:off-cube}), so the sum over $n$ converges.

For Theorem~\ref{thm:lorentz}(ii) we apply the one-dimensional test to $m_b$, with a function $\varphi$ that equals $1$ near $\rho=1$. A direct calculation gives
\[
|\kappa_1(u)| \asymp |u|^{-1-\alpha(p)}(\log|u|)^{-b} \qquad (|u|\to\infty),
\]
and the same upper bound for all $\kappa_t$. Since $\frac{d-1}{2}+1+\alpha(p)=\frac dp$, the weighted function in the test is comparable to $|u|^{-d/p}(\log|u|)^{-b}$. It belongs to $L^{p,q}$ with respect to the measure $(1+|u|)^{d-1}du$ exactly when $\sum_m m^{-bq}<\infty$, that is, when $b>1/q$. For $q=\infty$ the condition is $\sup_mm^{-b}<\infty$, that is, $b\ge0$.

\begin{remark}\label{rem:log-br-alternative}
For $p\le q<\infty$ there is another way to obtain the threshold $b>1/q$. Start from the weak-type $(p,p)$ bound for the critical Bochner--Riesz means, which follows from \cite{Tao1998} and \cite[Theorem~10.1]{OpenAI2026Wave}, and from the theorem for one annulus \cite[Theorem~3.1]{Lai2026Annulus}. Split the kernel smoothly at radius $2^M$. The inner part has strong $L^p$ norm $O((1 + \sum_{j \le M} j^{-bp})^{1/p})$, and by summation by parts the outer part has weak-type norm $O(M^{-b})$. Interpolation over $M$ gives $L^p \to L^{p,q}$ for $b > 1/q$, since for $b<1/p$ the $K$-functional of the pair $L^p$, $L^{p,\infty}$ is $O(M^{1/p-b})$ at the point $M^{1/p}$. In the plane the threshold is \cite[Corollary~15.3]{Lai2026Plane}.
\end{remark}
\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:ls} and Remark~\ref{rem:plane} determine for which $q$ one can reach the sharp Sobolev order in $\R^d$. Several closely related questions remain.

\subsection*{The critical exponent}
At $q=q_c$ a loss is necessary. For data of frequency about $N$, OpenAI proves a bound with the factor $(\log N)^{2/q_c}$ and shows that at least $(\log N)^{1/q_c}$ is needed \cite[Theorem~1.2 and Section~8]{OpenAI2026Wave}. We expect that the lower bound is sharp.

\begin{conjecture}\label{conj:critical}
Let $d\ge2$. For all $N\ge2$ and all $f$ with $\supp\widehat f\subset\{N\le|\xi|\le2N\}$,
\[
\|e^{it|D|}f\|_{L^{q_c}(\R^d\times[1,2])}\lesssim_d(\log N)^{1/q_c}\,\|f\|_{L^{q_c}(\R^d)} .
\]
\end{conjecture}

There are two reasons. The bound is known for data with some angular regularity \cite[Appendix~B]{OpenAI2026Wave}. Moreover, interpolation with the energy identity would then give exactly the powers of $\log N$ that are known to be necessary for $2<q<q_c$ \cite[Section~8]{OpenAI2026Wave}. By duality the conjecture is a statement about the constant in \eqref{eq:discrete-sph} at $p=p_c$ for radii between $R$ and $2R$, and it would sharpen our starting point, Lemma~\ref{lem:single-scale}.

\subsection*{From $L^p$ to $L^q$}
Conjecture~V of Seeger \cite{Seeger2018Notes} says that the test \eqref{eq:seeger-single} on one function, with the $L^q$ norm, characterizes the radial multipliers from $L^p(\R^d)$ to $L^q(\R^d)$ for $1<p<\frac{2d}{d+1}$, $p\le q\le2$ and $q\le\frac{d-1}{d+1}p'$. For $q=p$ this is Theorem~\ref{thm:seeger}. For $p<q<\frac{d-1}{d+1}p'$, and also for $p=\frac{2(d+1)}{d+3}$ and $q=2$, it can be deduced from the theorem for one annulus and the Stein--Tomas theorem. This leaves a segment.

\begin{question}\label{q:lplq}
Let $d\ge3$, $\frac{2(d+1)}{d+3}<p<\frac{2d}{d+1}$ and $q=\frac{d-1}{d+1}p'$. Is Conjecture~V true for this pair $(p,q)$?
\end{question}

\subsection*{Curved space}
On compact manifolds of dimension $d\ge4$, Lee and Seeger \cite{LeeSeeger2013} proved the estimate without loss for $q>\frac{2(d-1)}{d-3}$. On three-dimensional manifolds, Gan, He, Li and Wu \cite{GanHeLiWu2026} proved the estimate with an arbitrarily small loss for $q\ge\frac{10}3$, and for some metrics it fails below $\frac{10}3$ \cite{MinicozziSogge1997}. We know of no estimate without loss in this setting.

\begin{question}\label{q:manifold}
On a compact three-dimensional Riemannian manifold, does local smoothing hold without loss for every $q>\frac{10}3$?
\end{question}

The counting argument of Section~\ref{sec:d3-geometry} rests on the fact that the differences of the four cone equations are linear. This is special to flat space.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{One range of radii and the reduction to level sets}\label{app:prelim}

This appendix contains the proofs for Section~\ref{sec:prelim}. They follow Lai: Lemma~\ref{lem:sigma-expansion} is a version of \cite[Lemma~2.1]{Lai2026Annulus}, Lemma~\ref{lem:single-scale} is \cite[Lemma~9.1]{Lai2026Annulus} for the half-waves $F_P^\chi$ in place of $K_P^\chi$, with the same proof, and the reduction to level sets is that of \cite[\S 3]{Lai2026Plane}. We give the details for completeness.

\subsection{The Fourier transform of a sphere}\label{subsec:stat-phase}

\begin{lemma}\label{lem:sigma-expansion}
There exist smooth functions $b_\pm$ on $(0,\infty)$ such that, for every $r > 0$ and $\xi \in \R^d \setminus \{0\}$ with $\rho = |\xi|$,
\begin{equation}\label{eq:sigma-hat}
\widehat{\sigma_r}(\xi) = r^s \rho^{-s} \sum_{\pm} \e{\pm r\rho}\, b_\pm(r\rho).
\end{equation}
For every integer $j \ge 0$, $|b_\pm^{(j)}(v)| \le C_{d,j} v^{-j}$ for all $v > 0$, and there exist explicit nonzero constants $b_{\pm,0} = \e{\mp(d-1)/8}$ such that
\begin{equation}\label{eq:sigma-rem-deriv}
\big|\partial_v^j\big(b_\pm(v) - b_{\pm,0}\big)\big| \le C_{d,j} v^{-1-j} \qquad \text{for all } v \ge 1 \text{ and } j \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
By scaling it suffices to treat $r = 1$. Rotational invariance gives
\[
B_0(v) := \widehat{\sigma_1}(v e_1) = |\Sp^{d-2}| \int_{-1}^{1} \e{-vu}(1 - u^2)^{s-1}\,du.
\]
Choose a smooth partition of unity on $[-1,1]$ isolating the endpoints $u = \pm 1$ and the interior. On the interior, repeated integration by parts gives rapid decay $O_N(v^{-N})$ for all derivatives. Near $u = 1$, set $w = 1 - u$; after factoring out $\e{-v}$, the integral takes the form $\int_0^\infty \e{vw} w^{s-1} a(w)\,dw$ with $a \in C_c^\infty([0,\infty))$ and $a(0) = |\Sp^{d-2}| 2^{s-1} > 0$. Writing $a(w) = a(0) e^{-w} + w a_1(w)$, the leading term evaluates explicitly to $a(0)\Gamma(s)(1 - 2\pi i v)^{-s} = \e{(d-1)/8} v^{-s} + O(v^{-s-1})$, while for the remainder $j$-fold differentiation and integration by parts on dyadic pieces $w \asymp D \ge v^{-1}$ yield $O_j(v^{-s-1-j})$ for $v \ge 1$. The endpoint $u = -1$ is treated identically with the opposite sign, giving smooth functions $b_\pm^{\mathrm{stat}}$ on $(0,\infty)$ satisfying $\e{v} b_+^{\mathrm{stat}}(v) + \e{-v} b_-^{\mathrm{stat}}(v) = v^s B_0(v)$ and \eqref{eq:sigma-rem-deriv} on $[1,\infty)$. Picking $\eta \in C^\infty((0,\infty))$ with $\eta \equiv 0$ on $(0,1/16]$ and $\eta \equiv 1$ on $[1/8,\infty)$, and setting $b_\pm(v) := (1 - \eta(v)) \frac{v^s B_0(v)}{2\cos(2\pi v)} + \eta(v) b_\pm^{\mathrm{stat}}(v)$, preserves \eqref{eq:sigma-hat} for all $v > 0$ while ensuring $|b_\pm^{(j)}(v)| \lesssim_{d,j} v^{s-j} \le v^{-j}$ on $(0,1/8)$ (since $s \ge 1$) and hence $|b_\pm^{(j)}(v)| \le C_{d,j} v^{-j}$ for all $v > 0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:FP-asymp}]
By translation invariance set $y = 0$. In polar coordinates,
\[
F_{(0,r)}^\chi(x) = r^s \int_0^\infty \chi(\rho)\rho^s \e{-\rho r} \widehat{\sigma_1}(-\rho x)\,d\rho.
\]
For $|x| \in [r/2, 2r]$, substituting \eqref{eq:sigma-hat} cancels $\rho^s$ against $\rho^{-s}$. The negative-phase term $\e{-\rho(r + |x|)}$ is $O_N(r^{-N})$ by integration by parts in $\rho$. In the positive-phase term, writing $(r/|x|)^s = 1 + O(\big||x|-r\big|/r)$ and using \eqref{eq:sigma-rem-deriv} to obtain $|\partial_\rho^j (b_+(|x|\rho) - b_{+,0})| \lesssim_j r^{-1}$ on $\supp\chi$ for all $j \ge 0$, integration by parts in $\rho$ yields
\[
\big|F_{(0,r)}^\chi(x) - \phi(|x| - r)\big| \lesssim_N r^{-1}\big(1 + \big||x| - r\big|\big)^{-N}.
\]
For $|x| \notin [r/2, 2r]$, the gradient of $\ip{x}{\xi} - r|\xi|$ has modulus at least $c(r + |x|)$ on $\supp\chi$, and repeated integration by parts in $\xi$ gives $|F_{(0,r)}^\chi(x)| \lesssim_N (1 + r + |x|)^{-N}$, matching the rapid decay of $\phi(|x|-r)$. Integrating in polar coordinates yields both \eqref{eq:FP-pointwise} and \eqref{eq:FP-L1-approx}.
\end{proof}

\subsection{One range of radii}\label{subsec:single-scale-proof}

\begin{proof}[Proof of Lemma~\ref{lem:single-scale}]
By duality, it suffices to bound the $\ell^{q_c}(\cP)$ norm of the scalar products $\ip{g}{F_P^\chi} = \int_{\R^d} g\,\overline{F_P^\chi}\,dx$ for Schwartz $g \in L^{q_c}(\R^d)$. Put $\chi_1(\xi) := |\xi|^{-s}\overline{\chi(|\xi|)}$; then $\chi_1 \in C_c^\infty(\R^d \setminus \{0\})$ and Plancherel gives
\[
\ip{g}{F_P^\chi} = r^s (W_+(r) P_{\chi_1} g)(y), \qquad P = (y,r) \in \cP.
\]
Since $r \in [L, 2L)$, pick a Schwartz function $w_0$ on $\R$ with compact Fourier support such that $|w_0| \ge 1$ on $[1,2]$, and define $v(y,r) := w_0(r/L)(W_+(r) P_{\chi_1} g)(y)$. Then $\widehat{v}(\xi,\tau)$ is supported in a fixed ball $B(0, C_0) \subset \R^{d+1}$ independent of $L$. Choosing a Schwartz function $\Phi$ with $\widehat{\Phi} \equiv 1$ on $B(0, C_0)$ gives $v = v * \Phi$, so H\"older's inequality yields
\[
|v(P)|^{q_c} \lesssim_N \int_{\R^{d+1}} |v(X)|^{q_c} (1 + |P - X|)^{-N}\,dX \qquad (P \in \cP).
\]
Summing over the $1$-separated set $\cP$ with $N > d+1$ gives $\sum_{P \in \cP} |v(P)|^{q_c} \lesssim \norm{v}_{L^{q_c}(\R^{d+1})}^{q_c}$.

To estimate $\norm{v}_{L^{q_c}(\R^{d+1})}$, on $|r| \le 2$ the kernel of $P_{\chi_1} W_+(r)$ is uniformly integrable, contributing $\lesssim \norm{g}_{q_c}$. On each dyadic time interval $V \le |r| < 2V$ with $V \ge 2$, the rapid decay of $w_0(r/L)$ together with \eqref{eq:LS} yields
\[
\norm{v}_{L^{q_c}(\R^d \times \{V \le |r| < 2V\})}
\lesssim_N \Big(1 + \frac{V}{L}\Big)^{-N} V^{1/q_c} l(V)^{2/q_c} \norm{g}_{q_c}.
\]
Summing the $q_c$-th powers over dyadic $V \ge 2$ gives $\norm{v}_{L^{q_c}(\R^{d+1})} \lesssim L^{1/q_c} l(L)^{2/q_c} \norm{g}_{q_c}$. Restoring the prefactor $r^s \asymp L^s$ and using
\[
s + \frac{1}{q_c} = \frac{d-1}{2} + \frac{d-1}{2d} = \frac{(d-1)(d+1)}{2d} = \frac{d-1}{p_c}
\]
completes the proof.
\end{proof}

\subsection{Reduction to level sets}\label{subsec:reduction-proof}

\begin{proof}[Proof of Proposition~\ref{prop:reduction-to-dist}]
Discard zero coefficients. For each $j \in \Z$ and dyadic $L \ge 1$, set
\[
E_L^j := \{P = (y,r) \in \cP : L \le r < 2L,\ 2^j \le |c_P| < 2^{j+1}\},
\qquad M_j := \sum_{L} L^{d-1} \# E_L^j,
\]
so that $\sum_{j \in \Z} 2^{jp} M_j \asymp_p \sum_{P \in \cP} r^{d-1} |c_P|^p$. For each $P \in E_L^j$, define its parameter density
\[
u(P) := \sup_{\substack{B \ni P \\ 1 \le \operatorname{rad}(B) \le L}} \frac{\#(E_L^j \cap B)}{\operatorname{rad}(B)} \ge 1,
\]
where the supremum runs over balls $B \subset \R^{d+1}$ (not necessarily centered at $P$). For dyadic $u \ge 1$, put $S_{L,j,u} := \{P \in E_L^j : u \le u(P) < 2u\}$. Then $S_{L,j,u}$ satisfies \eqref{eq:frostman} with $U = 2u$ (indeed, any ball $B$ of radius $h \in [1,L]$ meeting $S_{L,j,u}$ contains some $P \in S_{L,j,u}$, whence $\#(S_{L,j,u} \cap B) \le \#(E_L^j \cap B) < 2 u h$).

Fix $j \in \Z$ and dyadic $u \ge 1$, and write $G_{j,u} := \sum_L \sum_{P \in S_{L,j,u}} (2^{-j-1} c_P) F_P^\chi$ and $\Lambda := (4u)^{1/p_c}$. We claim that for every $0 < \delta < 1$ and every $\lambda > 0$,
\begin{equation}\label{eq:full-dist}
\big|\{x \in \R^d : |G_{j,u}(x)| \ge \lambda\}\big| \lesssim_{\delta,d,\chi} M_j
\begin{cases}
u^{-1+\delta}(1 + \lambda^{-1}), & 0 < \lambda < \Lambda, \\
\lambda^{-p_c(1-\delta)}, & \lambda \ge \Lambda.
\end{cases}
\end{equation}
The large-level case $\lambda \ge \Lambda$ is precisely Proposition~\ref{prop:dist-est} with $U = 2u$, since $\sum_L L^{d-1} \# S_{L,j,u} \le M_j$. For $0 < \lambda < \Lambda$, cover $S_{L,j,u}$ by choosing for each $P \in S_{L,j,u}$ a ball $B_P \ni P$ of radius $H \in [1,L]$ with $\#(E_L^j \cap B_P) \ge uH/2$. Selecting disjoint balls greedily in decreasing order of radius yields a finite family $\mathcal{D}_L$ of pairwise disjoint balls such that
\[
S_{L,j,u} \subset \bigcup_{B \in \mathcal{D}_L} 3B,
\qquad
\sum_{B \in \mathcal{D}_L} \operatorname{rad}(B) \le \frac{2}{u} \# E_L^j.
\]
Choose $0 < \zeta < \delta/d$. For each $P = (y,r) \in S_{L,j,u}$, split $F_P^\chi$ into the near shell $\{||x-y|-r| \le u^\zeta\}$ and its complement. If $P \in 3B$ with $B \in \mathcal{D}_L$ of radius $H \in [1,L]$, its near shell lies in a spherical annulus of thickness $O(H + u^\zeta)$ and outer radius $O(L + u^\zeta)$, whose volume is at most $C u^{d\zeta} L^{d-1} H$. Summing over $B \in \mathcal{D}_L$ and dyadic $L \ge 1$ shows that the union $\Omega$ of all near shells satisfies
\[
|\Omega| \lesssim u^{d\zeta} \sum_L L^{d-1} \sum_{B \in \mathcal{D}_L} \operatorname{rad}(B)
\lesssim u^{-1+d\zeta} M_j \le u^{-1+\delta} M_j.
\]
On $\R^d \setminus \Omega$, \eqref{eq:FP-pointwise} bounds the $L^1$ norm of the discarded tails by $C_N u^{-N} M_j$ for every $N \ge 1$. Chebyshev's inequality outside $\Omega$ yields the first line of \eqref{eq:full-dist}.

Finally, fix $1 < p < p_c$, choose $0 < \delta < 1 - p/p_c$, and put $p_1 := p_c(1-\delta) > p$. Set $V_j := \Lambda^{-1} G_{j,u}$ and $V_{j,n} := V_j \1_{\{2^n \le |V_j| < 2^{n+1}\}}$ for $n \in \Z$. Applying \eqref{eq:full-dist} at $\lambda = 2^n \Lambda$ gives
\[
|\{V_{j,n} \ne 0\}| \lesssim_{\delta,d,\chi} u^{-1+\delta} M_j c_n,
\qquad
c_n := \begin{cases} 2^{-n}, & n < 0, \\ 2^{-p_1 n}, & n \ge 0, \end{cases}
\]
where for $n \ge 0$ we used $\Lambda^{-p_1} = (4u)^{-(1-\delta)} \asymp u^{-1+\delta}$. For fixed $n$ and $x$, let $j_0$ be the largest $j$ with $V_{j,n}(x) \ne 0$; then $\sum_j 2^j |V_{j,n}(x)| \le 4 \cdot 2^{j_0 + n}$. Raising to the $p$-th power and integrating over the regions where each $j$ is maximal yields
\[
\Big\|\sum_{j \in \Z} 2^j V_{j,n}\Big\|_{L^p(\R^d)}
\lesssim_{p,\delta} 2^n c_n^{1/p} \Big(u^{-1+\delta} \sum_{j \in \Z} 2^{jp} M_j\Big)^{1/p}.
\]
Since $1 < p < p_1$, $\sum_{n \in \Z} 2^n c_n^{1/p} < \infty$. Multiplying by $\Lambda = (4u)^{1/p_c}$ gives
\[
\Big\|\sum_{j \in \Z} 2^j G_{j,u}\Big\|_{L^p(\R^d)}
\lesssim_{p,\delta,d,\chi} u^{1/p_c - (1-\delta)/p} \Big(\sum_{j \in \Z} 2^{jp} M_j\Big)^{1/p}.
\]
The exponent $1/p_c - (1-\delta)/p$ is strictly negative by our choice of $\delta$. Summing over dyadic $u \ge 1$ and using $\sum_{P \in \cP} c_P F_P^\chi = 2 \sum_u \sum_j 2^j G_{j,u}$ proves \eqref{eq:discrete-sph}.
\end{proof}

\section{The decomposition on cubes}\label{sec:local-iteration}

Here we prove the decomposition on cubes that was described in Section~\ref{subsec:local-overview}. We follow Lai: Lemmas~\ref{lem:local-Ephi} and~\ref{lem:iterated-RS} and the case $d\ge4$ of the iteration are based on \cite[\S\S 4--5]{Lai2026Annulus}, and for $d=3$ we adapt the cutoffs of \cite[\S 5]{Lai2026Plane}. Throughout, $d \ge 3$, $p_c = \frac{2d}{d+1}$, and $q_c = \frac{2d}{d-1}$. For a finite $1$-separated set $\cP_0 \subset \R^{d+1}$, an angular amplitude $b(P,\omega)$, a one-dimensional Schwartz profile $\phi$, and a parameter cube $C \subset \R^{d+1}$, we write
\[
H_C(\phi, b)(\omega, t) := \sum_{P \in \cP_0 \cap C} a_P b(P,\omega) \phi(t - \pi_\omega P), \qquad |a_P| \le 1,
\]
and take all $L^r$ norms of $H_C(\phi, b)$ on $\Sp^{d-1} \times \R$ with respect to $d\sigma(\omega)\,dt$.

\subsection{Angular cutoffs}
\label{subsec:local-angular}

For a Schwartz function $\phi$ on $\R$ with $\widehat{\phi}$ supported in a compact subset of $\R \setminus \{0\}$, define the dual extension operator
\[
E_\phi g(P) := \int_{\Sp^{d-1}} (\phi *_t g)(\omega, \pi_\omega P)\,d\sigma(\omega), \qquad P = (y,r) \in \R^d \times \R.
\]

\begin{lemma}\label{lem:local-Ephi}
For every $Z \ge 2$, every $P_0 \in \R^{d+1}$, and every $g \in L^{q_c}(\Sp^{d-1} \times \R)$,
\begin{equation}\label{eq:E-phi}
\norm{E_\phi g}_{L^{q_c}(B(P_0, Z))} \lesssim_{d,\phi} l(Z)^{2/q_c} \norm{g}_{L^{q_c}(\Sp^{d-1} \times \R)}.
\end{equation}
\end{lemma}

\begin{proof}
Translating $P$ by $P_0$ shifts the $t$-variable of $g(\omega, t)$ by $\pi_\omega P_0$, an isometry on $L^{q_c}(\Sp^{d-1} \times \R)$, so we may assume $P_0 = 0$. Splitting $\widehat{\phi}$ into positive and negative frequencies and conjugating, we may assume $\supp\widehat{\phi} \subset (0,\infty)$. Since $|\pi_\omega P| \le 2Z$ on $B(0,Z)$, rapid decay of $\phi$ and H\"older's inequality let us truncate $g$ to $|t| \le 5Z$ at cost $O_N(Z^{-N}\norm{g}_{q_c})$.

Set $R := (100Z)^{4d+10}$ and $f(x) := g(x/|x|, |x| - R)$ (supported in $||x|-R| \le 5Z$), so $\norm{f}_{L^{q_c}(\R^d)} \lesssim R^{(d-1)/q_c}\norm{g}_{q_c}$. Define the smooth radial annular multiplier $\eta(\xi) := \widehat{\phi}(|\xi|)/(b_{-,0} |\xi|^s)$ for $\xi \in \R^d \setminus \{0\}$, where $b_{-,0} \ne 0$ is from Lemma~\ref{lem:sigma-expansion}. For $T, |x| \in [R/2, 2R]$, the convolution kernel of $W_+(T) P_\eta$ is
\[
\int_0^\infty \e{T\rho} \eta(\rho e_1) \widehat{\sigma_1}(|x|\rho e_1) \rho^{d-1}\,d\rho
= |x|^{-s} \phi(T - |x|) + O_\phi(R^{-s-1}),
\]
using \eqref{eq:sigma-hat} and integrating by parts in the non-stationary $T + |x|$ phase. Setting $T = R + r$ and $x = (R + t)\omega$ for $|(y,r)| \le Z$ and $|t| \le 5Z$, we have $|(R+t)\omega - y| = R + t - \ip{y}{\omega} + O(Z^2/R)$ and $R^{-s} |x|^{-s} (R+t)^{d-1} = 1 + O(Z/R)$. Since $\int |g|\,dt\,d\sigma \lesssim Z^{1/p_c}\norm{g}_{q_c}$, the mean value theorem gives
\[
R^{-s} W_+(R + r) P_\eta f(y) = E_\phi g(y,r) + O_\phi(Z^3/R)\norm{g}_{q_c} \qquad (|(y,r)| \le Z).
\]
Applying \eqref{eq:LS} on $[R/2, R]$ and $[R, 2R]$ bounds the $L^{q_c}(B(0,Z))$ norm of the left-hand side by
\[
C R^{-s + 1/q_c + (d-1)/q_c} l(R)^{2/q_c}\norm{g}_{q_c} = C l(Z)^{2/q_c}\norm{g}_{q_c},
\]
since $s = (d-1)/2$ and $d/q_c = (d-1)/2$.
\end{proof}

For each angular scale $D \ge 10$, let $\Theta_D \subset \Sp^{d-1}$ be a maximal $D^{-1}$-separated set and choose a smooth nonnegative partition of unity $\{\lambda_{D,\theta}\}_{\theta \in \Theta_D}$ on $\Sp^{d-1}$ with $\supp\lambda_{D,\theta} \subset \{|\omega - \theta| \le 2/D\}$ and $|\nabla_\omega^j \lambda_{D,\theta}| \le C_j D^j$. Define the invertible linear chart $L_{D,\theta} : \R^d \times \R \to \R \times \theta^\perp \times \R$ (identifying $\theta^\perp \cong \R^{d-1}$ isometrically) by
\begin{equation}\label{eq:L-chart}
L_{D,\theta}(y,r) := \Big(r + \ip{y}{\theta},\ \frac{y - \ip{y}{\theta}\theta}{D},\ \frac{\ip{y}{\theta}}{D^2}\Big).
\end{equation}
For $v \in \theta^\perp$ with $|v| \le 3$, write $\omega_\theta(v) := \theta\sqrt{1 - |v|^2/D^2} + v/D \in \Sp^{d-1}$. If $L_{D,\theta} P = (b, z, a)$, then
\begin{equation}\label{eq:phase-L}
\pi_{\omega_\theta(v)} P = b + \ip{z}{v} - a\,\kappa_D(v),
\qquad
\kappa_D(v) := D^2\Big(1 - \sqrt{1 - \frac{|v|^2}{D^2}}\Big)
= \frac{|v|^2}{1 + \sqrt{1 - |v|^2/D^2}}.
\end{equation}
Notice that $\kappa_D$ has uniformly positive-definite Hessian $\nabla^2 \kappa_D(v) \ge I_{d-1}$ and uniformly bounded derivatives of all orders on $|v| \le 3$.

\begin{lemma}\label{lem:iterated-RS}
Fix $k \ge 1$, an integer $0 \le j \le k$, a compact frequency band $0 < c \le |\rho| \le C$, and a Schwartz profile $\phi \in \cS(\R)$ with $\supp\widehat{\phi} \subset \{c \le |\rho| \le C\}$. Let $10 \le D_1 \le \dots \le D_k$, and define
\begin{equation}\label{eq:mask-def}
m_i(P,\omega) := \sum_{\theta \in \Theta_{D_i}} \lambda_{D_i,\theta}(\omega)\, b_{i,\theta}(L_{D_i,\theta} P), \qquad 1 \le i \le k,
\end{equation}
where each $b_{i,\theta}$ is a bounded smooth function on $\R^{d+1}$ with $|b_{i,\theta}| \le 1$ and $\supp \widehat{b_{i,\theta}} \subset B(0, c_1)$ for a sufficiently small constant $c_1 = c_1(d,c,C,k) > 0$. Let $\cP_0$ be a finite $1$-separated set in a cube of side $Z \ge D_j^2$ (with $Z \ge 2$ when $j = 0$), and let $\{a_P\}_{P \in \cP_0}$ be arbitrary complex coefficients. Then
\begin{equation}\label{eq:iterated-RS}
\Big\|\sum_{P \in \cP_0} a_P \Big(\prod_{i=1}^j m_i(P,\omega)\Big) \phi(t - \pi_\omega P)\Big\|_{L^{p_c}(\Sp^{d-1} \times \R)}
\lesssim_{d,c,C,k,\phi} l(Z)^{(2 + 5j)/q_c} \Big(\sum_{P \in \cP_0} |a_P|^{p_c}\Big)^{1/p_c},
\end{equation}
uniformly in the choice of functions $b_{i,\theta}$ (with the implicit constant depending on $\phi$ only through fixed Schwartz seminorms).
\end{lemma}

\begin{proof}
By duality, we bound the $\ell^{q_c}(\cP_0)$ norm of
\[
V(P) := \int_{\Sp^{d-1}} \Big(\prod_{i=1}^j \overline{m_i(P,\omega)}\Big) (\phi_1 *_t g)(\omega, \pi_\omega P)\,d\sigma(\omega),
\]
where $\phi_1(t) = \overline{\phi(-t)}$; splitting $\widehat{\phi_1}$ into its positive and negative frequency parts and conjugating, we may assume $\supp\widehat{\phi_1} \subset [c, C]$. Multiply $V$ by $w_Z(P) := w((P - P_0)/Z)$, where $P_0$ is the center of the cube and $w \in \cS(\R^{d+1})$ satisfies $|w| \ge 1$ on $[-1,1]^{d+1}$ and $\supp\widehat{w} \subset B(0, c_1)$. Applying Lemma~\ref{lem:local-Ephi} on concentric dyadic balls of radii $2^l C_d Z$ and summing the rapid decay of $w$ gives $\norm{w_Z E_{\phi_1} g}_{q_c} \lesssim_{d,\phi} l(Z)^{2/q_c} \norm{g}_{q_c}$.

Expand the product in $V$ over tuples $\boldsymbol{\theta} = (\theta_1,\dots,\theta_j) \in \Theta_{D_1} \times \dots \times \Theta_{D_j}$. For any nonzero summand, $\lambda_{\boldsymbol{\theta}} := \prod_{i=1}^j \lambda_{D_i,\theta_i}$ is nonzero, forcing $|\theta_l - \theta_i| \le 4/D_i$ for all $l \ge i$. Before multiplying by the $b$-factors, $E_{\phi_1}(g\lambda_{\boldsymbol{\theta}})$ has spacetime Fourier support on the light cone $\{(\rho\omega,\rho) : \rho \in [c,C],\ \omega \in \supp\lambda_{\boldsymbol{\theta}}\}$. Each factor $b_{l,\theta_l}(L_{D_l,\theta_l} P)$ shifts the spacetime frequency by a vector of the form
\[
\Big(s_l \theta_l + \frac{v_l}{D_l} + \frac{a_l}{D_l^2}\theta_l,\ s_l\Big), \qquad v_l \perp \theta_l,\quad |s_l| + |v_l| + |a_l| \le 3c_1.
\]
Using $1 - \ip{\theta_l}{\theta_i} = \frac{1}{2}|\theta_l - \theta_i|^2 \lesssim D_i^{-2}$ and $|\ip{v_l}{\theta_i}| \le |v_l|\,|\theta_l - \theta_i| \lesssim D_i^{-1}$, including only factors with $l \ge i$ (plus the $O(c_1/Z) = O(c_1/D_i^2)$ shift from $w_Z$) keeps the Fourier support inside an admissible cone sector at angular scale $D_i$ with fixed enlargements once $c_1$ is small.

Applying \eqref{eq:RS} successively in $\theta_1$, then in its vector-valued form in $\theta_2$ (with $\theta_1$ as Hilbert-space index), and so on up to $\theta_j$---removing each uniformly bounded factor $|b_{i,\theta_i}| \le 1$ inside the square function before the next step---yields
\begin{align*}
\norm{w_Z V}_{L^{q_c}(\R^{d+1})} &\lesssim l(Z)^{5j/q_c}
\Big\|\Big(\sum_{\boldsymbol{\theta}} |w_Z E_{\phi_1}(g\lambda_{\boldsymbol{\theta}})|^2\Big)^{1/2}\Big\|_{L^{q_c}(\R^{d+1})} \\
&\lesssim_{d,c,C,k,\phi} l(Z)^{(2 + 5j)/q_c} \norm{g}_{L^{q_c}(\Sp^{d-1} \times \R)},
\end{align*}
where the last step uses the vector-valued form of the $w_Z E_{\phi_1}$ bound (valid by Khintchine's inequality) and $\sum_{\boldsymbol{\theta}} \lambda_{\boldsymbol{\theta}}^2 \le 1$. Finally, since $w_Z V$ has Fourier support in a fixed ball in $\R^{d+1}$ and $|w_Z| \ge 1$ on the cube, the same sampling inequality as in Lemma~\ref{lem:single-scale} converts $\norm{w_Z V}_{q_c}$ into $\norm{V}_{\ell^{q_c}(\cP_0)}$.
\end{proof}

\subsection{The iteration}
\label{subsec:density-iter}

We state the iteration for all $d\ge3$ at once. The side lengths $X_i$ and $Z_i$ are chosen differently in two cases:
\begin{itemize}[leftmargin=2em]
\item For $d = 3$ (Appendix~\ref{sec:d3-assembly}): $X_i = D_i^2$, $Z_i = V^2 D_i^2$. With this choice the quadratic term of the phase stays bounded in Step~3 of the proof below, and integration by parts gives rapid decay.
\item For $d \ge 4$ (Appendix~\ref{sec:high-dim}): $X_i = (V D_i)^B$ for any prescribed integer $B \ge 10$. Here stationary phase gives only the decay exponent $s = (d-1)/2$, and this is enough because $s \ge 3/2 > 1$.
\end{itemize}

\begin{proposition}[Iteration on cubes]\label{prop:local-iter}
Let $d \ge 3$, and fix $\phi \in \cS(\R)$ with $\widehat{\phi}$ supported in a compact annulus in $\R \setminus \{0\}$. Let $V \ge 2$ be dyadic, $1 \le E \le V^4$, $0 < \epsilon < 1/4$, $k \ge 1$, and $B \ge 10$ an integer. Define the sequence
\begin{equation}\label{eq:m-recurrence}
m_0^* := 1, \qquad m_i^* := \Big(\frac{(m_{i-1}^*)^2}{E}\Big)^{1/q_c} = E^{-s(1 - (2/q_c)^i)}, \qquad 1 \le i \le k.
\end{equation}
Set $Z_0 := 1$ and, for $1 \le i \le k$, define dyadic scales $D_i, X_i, Z_i$ (and in Regime~\textup{(II)} the auxiliary radius $T_i$):
\begin{itemize}[leftmargin=2em]
\item \textup{\textbf{Regime (I) ($d = 3$):}} $D_i := (V Z_{i-1})^B$, $X_i := D_i^2$, $Z_i := V^2 D_i^2$.
\item \textup{\textbf{Regime (II) ($d \ge 4$):}} $D_i := (V Z_{i-1})^{1000(d+1)}$, $X_i := (V D_i)^B$, $T_i := (100(d+1)X_i)^2$, and $Z_i$ the least dyadic integer $\ge 1000 D_i^2 T_i V$.
\end{itemize}
Then for every finite $1$-separated set $\cP_0 \subset \R^{d+1}$ of cardinality $N$ and coefficients $|a_P| \le 1$, there exist masks $m_1,\dots,m_k$ of the form \eqref{eq:mask-def} taking values in $[0,1]$ such that, with $b_0 := 1$ and $b_i := \prod_{l=1}^i m_l$,
\begin{align}
\sum_{\ell(Q) = Z_k} \norm{H_Q(\phi, b_k)}_{L^1(\Sp^{d-1} \times \R)} &\lesssim V^\epsilon l(V)^{C_k} m_k^* N, \label{eq:iter-L1} \\
\sum_{\ell(Q) = X_i} \norm{H_Q(\phi, b_{i-1} - b_i)}_{L^2(\Sp^{d-1} \times \R)}^2 &\lesssim V^\epsilon l(V)^{C_k} E N, \qquad 1 \le i \le k. \label{eq:iter-L2}
\end{align}
The implicit constants depend only on $d, B, k, \epsilon, \phi$, and $|\nabla_\omega^j b_i(P,\omega)| \le C_{j,k} D_i^j$ uniformly in $P$ for every $j \ge 0$. In Regime~\textup{(I)}, the same holds for any fixed translate of the dyadic grid.
\end{proposition}

\begin{proof}
Note first that $1/(q_c - 2) = (d-1)/2 = s$, which verifies the closed form in \eqref{eq:m-recurrence}. Set $\phi_k := \phi$ and choose $\phi_0,\dots,\phi_{k-1} \in \cS(\R)$ supported in a common compact frequency annulus away from zero so that $\widehat{\phi_{i-1}} \equiv 1$ on the $2c_1$-neighborhood of $\supp\widehat{\phi_i} \cup \supp\widehat{\phi}$ for $1 \le i \le k$, with $c_1 > 0$ small enough for Lemma~\ref{lem:iterated-RS}. We prove inductively for $i = 0,1,\dots,k$ that
\begin{equation}\label{eq:ind-L1}
\sum_{\ell(C) = Z_i} \norm{H_C(\phi_i, b_i)}_1 \lesssim l(V)^{C_i} V^{i\epsilon/(4k)} m_i^* N.
\end{equation}
For $i = 0$, this is the triangle inequality. Fix $1 \le i \le k$, assume \eqref{eq:ind-L1} at step $i-1$, and abbreviate $D = D_i$, $X = X_i$, $Z = Z_{i-1}$, $m = m_{i-1}^*$, $A = E/m \ge 1$, and $\epsilon_0 = \epsilon/(4k)$. Note $V^{-4s} \le m \le 1$ and $Z/D \le V^{-4s}$.

\emph{Step 1: Positive measure in chart coordinates.}
Pick a representative $P_C \in \cP_0 \cap C$ for each nonempty cube $C$ of side $Z$. Fix a cap $\theta \in \Theta_D$, write $L = L_{D,\theta}$, $\lambda_\theta(v) = \lambda_{D,\theta}(\omega_\theta(v))$, and
\[
h_C(v, t) := H_C(\phi_{i-1}, b_{i-1})\big(\omega_\theta(v),\, t + \pi_{\omega_\theta(v)} P_C\big)
= \sum_{P \in \cP_0 \cap C} a_P b_{i-1}(P, \omega_\theta(v)) \phi_{i-1}\big(t - \pi_{\omega_\theta(v)}(P - P_C)\big).
\]
For $n \in \Z$ (restricted to $|n| \le N_0 := \lceil 100(d+1) V^{10} Z \rceil$ in Regime~(II)), put $P_{C,n} := P_C + (0, n) \in \R^d \times \R$, choose $M_0 \ge 12$, and define the nonnegative masses
\begin{equation}\label{eq:masses}
\alpha_{C,n,\theta} := \int_{|v| \le 3} \int_\R (1 + |n - t|)^{-M_0} |h_C(v,t)|\,dt\,dv
+ \frac{Z}{D} \sum_{P \in \cP_0 \cap C} \big(1 + |n - \pi_\theta(P - P_C)|\big)^{-M_0}.
\end{equation}
Since $d\sigma(\omega_\theta(v)) \asymp D^{-(d-1)}\,dv$ and the enlarged caps have bounded overlap, summing over $n$, $C$, and $\theta$ and applying \eqref{eq:ind-L1} at step $i-1$ yields
\begin{equation}\label{eq:mass-sum}
D^{-(d-1)} \sum_{\theta \in \Theta_D} \sum_{C, n} \alpha_{C,n,\theta} \lesssim l(V)^{C_{i-1}} V^{(i-1)\epsilon_0} m N.
\end{equation}
Moreover, on $|v| \le 5/2$ and $|t - n| \le 2$, every fixed derivative $\partial_v^\gamma \partial_t^j h_C(v,t)$ is bounded by $C_{\gamma,j} \alpha_{C,n,\theta}$: for $|\gamma| \ge 1$ because every positive-order $v$-derivative of $\pi_{\omega_\theta(v)}(P - P_C)$ and of $b_{i-1}(P, \omega_\theta(v))$ is $O(Z/D)$ (the earlier scales satisfy $D_l \le Z$), and for $\gamma = 0$ by reproducing $h_C$ in $t$ against a Schwartz kernel with transform $1$ on $\supp\widehat{\phi_{i-1}}$, averaging over $|v'| \le 3$, and using the first-order $v$-derivative bound. Let $\nu_\theta$ be the finite measure on $\R^{d+1}$ placing mass $\alpha_{C,n,\theta}$ at $L P_{C,n}$.

\emph{Step 2: Heavy-region cutoff and $L^1$ induction.}
Let $H_0$ be the least dyadic integer $\ge 100 V^{\epsilon_0}$.
\begin{itemize}[leftmargin=2em]
\item In Regime~(I) ($d = 3$), tile $\R^4$ by cubes $B'$ of side $H_0$ and call $B'$ \emph{heavy} if $\nu_\theta(B') > A H_0$; let $\mathcal{B}_\theta$ be the family of heavy cubes (putting $H_{B'} := H_0$).
\item In Regime~(II) ($d \ge 4$), call an index $(C,n)$ \emph{dense} if $L P_{C,n}$ belongs to a ball $B \subset \R^{d+1}$ of radius $H \in [H_0, T_i]$ with $\nu_\theta(B) > A H$; greedily selecting disjoint witnesses in decreasing order of radius yields a family $\mathcal{B}_\theta = \{B_j\}$ of disjoint balls of radii $H_j \in [H_0, T_i]$ whose triples cover all dense points.
\end{itemize}
In both regimes we have $\sum_{B' \in \mathcal{B}_\theta} H_{B'} \le A^{-1}\norm{\nu_\theta}$. Fix a nonnegative Schwartz function $\beta$ on $\R^{d+1}$ of integral $1$ with $\supp\widehat{\beta} \subset B(0, c_1)$ and define
\[
b_{i,\theta} := \beta * \1_{\bigcup_{B' \in \mathcal{B}_\theta} 5B'}, \qquad
m_i(P,\omega) := \sum_{\theta \in \Theta_D} \lambda_{D,\theta}(\omega)\, b_{i,\theta}(L_{D,\theta} P).
\]
Then $0 \le b_{i,\theta} \le 1$, $\supp\widehat{b_{i,\theta}} \subset B(0, c_1)$, and by tail decay of $\beta$ at distance $\ge H_0$: $1 - b_{i,\theta}$ and all its fixed derivatives are $O_K(V^{-K})$ on the $4$-neighborhood of every $B' \in \mathcal{B}_\theta$ (and of $3B'$ in Regime~(II)), while $b_{i,\theta}$ and its derivatives are $O_K(V^{-K})$ outside $\bigcup_{B' \in \mathcal{B}_\theta} 7B'$.

For each cube $Q$ of side $Z_i$, let $U_Q \subset \Sp^{d-1} \times \R$ be the union, over all $\theta \in \Theta_D$ and $B' \in \mathcal{B}_\theta$ whose inverse image $L^{-1}(7B')$ meets $Q$, of the strips $\{|\omega - \theta| \le 2/D,\ |t - \pi_\omega P_{B'}| \le C_d H_{B'}\}$ (where $L P_{B'}$ is the center of $B'$). By \eqref{eq:L-chart}, $\norm{L^{-1}} \lesssim D^2$, so $L^{-1}(7B')$ has diameter $O(D^2 H_{B'}) \lesssim Z_i$ and meets $O(1)$ cubes $Q$ of side $Z_i$. Hence by \eqref{eq:mass-sum},
\[
\sum_{\ell(Q) = Z_i} |U_Q| \lesssim D^{-(d-1)} \sum_{\theta \in \Theta_D} \sum_{B' \in \mathcal{B}_\theta} H_{B'}
\lesssim l(V)^{C_{i-1}} V^{(i-1)\epsilon_0} \frac{m}{A} N.
\]
Off $U_Q$, either $b_{i,\theta}(LP) = O_K(V^{-K})$ or $|t - \pi_\omega P| \gtrsim H_0$, so that
\[
\sum_{\ell(Q) = Z_i} \norm{\1_{U_Q^c} H_Q(\phi_i, b_i)}_1 \lesssim_K V^{-K} N.
\]
On $U_Q$, H\"older's inequality with exponents $q_c$ and $p_c$ together with Lemma~\ref{lem:iterated-RS} (noting $Z_i \ge D_i^2$) yields
\[
\sum_{\ell(Q) = Z_i} \norm{H_Q(\phi_i, b_i)}_1
\lesssim l(V)^{C_i} V^{(i-1)\epsilon_0/q_c} \Big(\frac{m}{A} N\Big)^{1/q_c} N^{1/p_c}
= l(V)^{C_i} V^{(i-1)\epsilon_0/q_c} m_i^* N,
\]
proving \eqref{eq:ind-L1} and hence \eqref{eq:iter-L1} at $i = k$.

\emph{Step 3: The $L^2$ bound for the removed part.}
Fix a cube $Q$ of side $X$ and a cap $\theta \in \Theta_D$, write $b := 1 - b_{i,\theta}$ and $e := (0,1) \in \R^d \times \R$ (so $Le = (1,0,0)$). For each $C \subset Q$ of side $Z$, set $x := t - \pi_{\omega_\theta(v)} P_C$, $w_P(v) := \pi_{\omega_\theta(v)}(P - P_C)$, and $\Delta_P(v) := L(P - P_C) - w_P(v) Le$. Then $\Delta_P$ and all its $v$-derivatives are $O(Z/D)$ on $|v| \le 3$. Expand $b(LP) = b(L P_C + w_P(v) Le + \Delta_P(v))$ by Taylor's formula to order $J - 1$, choosing $J = J(d, B)$ large enough that $(Z/D)^{2J} X^{d+1} \le 1$ (in Regime~(I), $Z/D \le D^{-9/10}$ and $X = D^2$, so $J = 10$ already suffices; in Regime~(II), $Z/D \le D^{-1/2}$ and $X \le D^{2B}$, so $J = 2B(d+1) + 10$ suffices). Writing
\[
h_{C,\gamma}(v,x) := \sum_{P \in \cP_0 \cap C} a_P b_{i-1}(P,\omega_\theta(v)) \frac{\Delta_P(v)^\gamma}{\gamma!} \phi_{i-1}(x - w_P(v)),
\qquad v_{C,\gamma}(x) := (\partial^\gamma b)(L P_C + x Le),
\]
each Taylor term contributes exactly $\lambda_\theta(v)\big(\phi *_x (v_{C,\gamma} h_{C,\gamma}(v,\cdot))\big)(x)$ because $\supp\widehat{v_{C,\gamma}} \subset [-c_1, c_1]$ and $\widehat{\phi_{i-1}} \equiv 1$ on the $2c_1$-neighborhood of $\supp\widehat{\phi}$. Insert a smooth partition of unity $\sum_{n \in \Z} \zeta(x - n) = 1$ ($\supp\zeta \subset [-2,2]$) inside the convolution. Terms corresponding to dense/heavy indices (where $v_{C,\gamma} = O_K(V^{-K})$) and indices $|n| > N_0$ (in Regime~(II)) have total squared $L^2$ norm at most $C V^{-2K} X^{d+1} N \le C N$ upon taking $K$ sufficiently large, while the Taylor remainder contributes at most $C_J (Z/D)^{2J} \sum_Q N_Q^2 \le C_J (Z/D)^{2J} X^{d+1} N \le C_J N$.

Each remaining index $I = (C,n)$ produces a summand $U_I(\omega_\theta(v), t) := u_I(v, t - \pi_{\omega_\theta(v)} P_I)$ supported in $|v| \le 5/2$ and band-limited in $t$ to $\supp\widehat{\phi}$. For $\gamma = 0$, the Step~1 derivative estimate for $h_C$ gives $|\partial_v^\alpha \partial_x^j h_{C,0}(v,x)| \lesssim_{\alpha,j} \alpha_I$ on $|v| \le 5/2$, $|x - n| \le 2$; for $|\gamma| \ge 1$, every differentiated summand in $\partial_v^\alpha \partial_x^j h_{C,\gamma}$ retains at least one factor of $\Delta_P$ or a $v$-derivative of $\Delta_P$, each of size $O(Z/D)$, yielding
\[
|\partial_v^\alpha \partial_x^j h_{C,\gamma}(v,x)|
\lesssim_{\alpha,j,J} \frac{Z}{D} \sum_{P \in \cP_0 \cap C} \big(1 + |n - \pi_\theta(P - P_C)|\big)^{-M_0}
\lesssim \alpha_I
\]
on $|v| \le 5/2$ and $|x - n| \le 2$. Convolving with $\phi$ therefore gives $|\partial_v^\alpha \partial_t^j u_I(v,t)| \lesssim_{\alpha,j,M} \alpha_I (1 + |t|)^{-M}$ for all $\gamma$ with $|\gamma| < J$. For two remaining indices $I, I'$ in $Q$, write $L(P_I - P_{I'}) = (b', z', a') \in \R \times \R^{d-1} \times \R$. By Plancherel in $t$, their scalar product $\ip{U_I}{U_{I'}}$ in $L^2(\Sp^{d-1} \times \R, d\sigma\,dt)$ has phase $\pm \rho(b' + \ip{z'}{v} - a'\kappa_D(v))$ with $|\rho| \asymp 1$.
\begin{itemize}[leftmargin=2em]
\item \emph{In Regime~(I) ($d = 3$, $X = D^2$):} $|a'| = |\ip{y_C - y_{C'}}{\theta}|/D^2 \le \sqrt{3} X/D^2 = \sqrt{3}$ uniformly in $n,n'$. If $|b'| + |z'|$ is large and $|z'| \ge (|b'| + |z'|)/10$, then $|\nabla_v\Phi| \gtrsim |z'| \asymp |b'| + |z'|$, so $10$ integrations by parts in $v \in \R^2$ yield $(1 + |L(P_I - P_{I'})|)^{-10}$; otherwise $|b'| \ge \frac{9}{10}(|b'|+|z'|)$ and $|\partial_\rho\Phi| \gtrsim |b'|$, so $10$ integrations by parts in $\rho$ yield the same bound:
\begin{equation}\label{eq:osc-I}
\big|\ip{U_I}{U_{I'}}\big| \lesssim D^{-2} \alpha_I \alpha_{I'} \big(1 + |L(P_I - P_{I'})|\big)^{-10}.
\end{equation}
Since each non-heavy cube $B'$ of side $H_0$ in $\R^4$ carries $\nu_\theta$-mass at most $A H_0$ and $\sum_{B'} (1 + \dist(x, B'))^{-10} \lesssim 1$ uniformly in $H_0 \ge 1$ (as the $l$-th shell in $\R^4$ has $O((1+l)^3)$ cubes), summing \eqref{eq:osc-I} over $I'$ gives $\lesssim D^{-2} A H_0 \alpha_I$.
\item \emph{In Regime~(II) ($d \ge 4$):} For $R := |L(P_I - P_{I'})| \ge 1$, if $|a'| \le c_d R$ then integration by parts in $v$ or $\rho$ gives $O_N(R^{-N})$. If $|a'| > c_d R$, the unique solution $v_0 = (z'/a')(1 + |z'/a'|^2/D^2)^{-1/2}$ of the equation $\nabla\kappa_D(v_0) = z'/a'$ satisfies $|\nabla_v \Phi(v)| \gtrsim R|v - v_0|$ because $\nabla^2\kappa_D \ge I_{d-1}$. Integrating directly on $|v - v_0| \le 2 R^{-1/2}$ (volume $O(R^{-(d-1)/2}) = O(R^{-s})$) and integrating by parts on dyadic annuli $|v - v_0| \asymp h \ge R^{-1/2}$ yields
\begin{equation}\label{eq:osc-II}
\big|\ip{U_I}{U_{I'}}\big| \lesssim D^{-(d-1)} \alpha_I \alpha_{I'} \big(1 + |L(P_I - P_{I'})|\big)^{-s}.
\end{equation}
For non-dense $I$, every $I'$ in $Q$ satisfies $|L(P_I - P_{I'})| < T_i/2$, and every ball of radius $H \in [H_0, T_i]$ about $L P_I$ has $\nu_\theta$-mass at most $AH$. Since $s = (d-1)/2 \ge 3/2 > 1$, summing over dyadic annuli $H_0 \le H \le T_i$ gives $\sum_{I'} \alpha_{I'}(1 + |L(P_I - P_{I'})|)^{-s} \lesssim A(H_0 + \sum_{H \ge H_0} H^{1-s}) \lesssim A H_0$.
\end{itemize}
In both regimes, summing over $I$, $Q$, and $\theta$ using \eqref{eq:mass-sum}, $A m = E$, and $H_0 \asymp V^{\epsilon_0}$ proves \eqref{eq:iter-L2}.
\end{proof}

\section{Dimensions four and higher}\label{sec:high-dim}

Here we prove Proposition~\ref{prop:dist-est} for $d\ge4$. The estimates for distant pairs are those of Lai \cite{Lai2026Annulus}, whose argument for $d\ge4$ does not use product coefficients. The reason is that $s=(d-1)/2\ge3/2>1$, so the ball condition \eqref{eq:frostman} alone makes the sum over distant pairs small. Lemma~\ref{lem:sphere-local-transfer} is \cite[(8.2)]{Lai2026Annulus}, Lemma~\ref{lem:angular-inner-prod} is \cite[Lemma~8.1]{Lai2026Annulus}, and Proposition~\ref{prop:high-dim-L2} and the end of the proof correspond to \cite[Lemma~8.2 and \S 9.2]{Lai2026Annulus}. We give all details, since the coefficients are now arbitrary.

Throughout this appendix fix $d \ge 4$, so $s = (d-1)/2 \ge 3/2$. Let $\phi \in \cS(\R)$ be the one-dimensional profile from Lemma~\ref{lem:FP-asymp} with $\widehat{\phi}$ supported in a compact subset of $(0,\infty)$. For $P = (y,r) \in \R^d \times [1,\infty)$ and a smooth angular amplitude $a \in C^\infty(\Sp^{d-1})$, set
\[
K_{P,a}(x) := a\Big(\frac{x - y}{|x - y|}\Big) \phi(|x - y| - r), \qquad x \neq y.
\]

\subsection{Local comparison and angular-amplitude scalar products}
\label{subsec:high-dim-scalar}

We first pass from the functions $H_Q(\phi,b)$ on $\Sp^{d-1} \times \R$ back to functions on $\R^d$.

\begin{lemma}\label{lem:sphere-local-transfer}
Let $Q \subset \R^{d+1}$ be a cube of side $Z \ge 1$ containing a finite $1$-separated set $\cP_Q$ of $N_Q$ parameters $P = (y,r)$ with $r \in [L, 2L)$ and $L \ge C_d Z^3$ (with $C_d \ge 10$ sufficiently large). For any smooth angular amplitudes $a(P,\cdot) \in C^\infty(\Sp^{d-1})$, coefficients $|a_P| \le 1$, and $j \in \{1,2\}$,
\begin{equation}\label{eq:sphere-local-transfer}
\Big\|\sum_{P \in \cP_Q} a_P K_{P, a(P,\cdot)}\Big\|_{L^j(\R^d)}
\lesssim_{d,\phi} L^{(d-1)/j} \Big(\norm{H_Q(\phi, a)}_{L^j(\Sp^{d-1} \times \R)} + \frac{Z^2}{L} N_Q \sup_{P \in \cP_Q} \norm{a(P,\cdot)}_{C^1(\Sp^{d-1})}\Big).
\end{equation}
\end{lemma}

\begin{proof}
If $\cP_Q = \emptyset$ the inequality is trivial; otherwise pick $P_* = (y_*, r_*) \in \cP_Q$ (so $r_* \in [L, 2L)$) and write $x = y_* + (r_* + t)\omega$. On $|t| \le r_*/2$, expanding $|(r_* + t)\omega - (y - y_*)|$ around $r_* + t$ shows that $(|x - y| - r) - (t - \pi_\omega(P - P_*)) = O_d(Z^2/L)$ and $(x - y)/|x - y| - \omega = O_d(Z/L)$. Since $Z^2/L \lesssim 1$, the mean value theorem preserves rapid decay in $t - \pi_\omega(P - P_*)$ and gives
\[
\big\|K_{P, a(P,\cdot)} - a(P,\omega)\phi\big(t - \pi_\omega(P - P_*)\big)\big\|_{L^j(|t| \le r_*/2)}
\lesssim L^{(d-1)/j} \frac{Z^2}{L} \norm{a(P,\cdot)}_{C^1},
\]
while the complement $|t| > r_*/2$ contributes $O_N(L^{-N}\norm{a(P,\cdot)}_\infty)$ by rapid decay of $\phi$. Summing the error over $P \in \cP_Q$ and noting that the common shift $\pi_\omega P_*$ in $t$ preserves the $L^j(\Sp^{d-1} \times \R)$ norm yields \eqref{eq:sphere-local-transfer}.
\end{proof}

The next lemma bounds the scalar product of two such functions. It says that they interact only when the two spheres are nearly tangent.

\begin{lemma}\label{lem:angular-inner-prod}
Let $d \ge 3$ and let $\widehat{\phi} \in C_c^\infty(\R \setminus \{0\})$. For every integer $N \ge 1$ there exists $J = J(d,N)$ such that, for all $P = (y,r)$, $P' = (z,\rho)$ with $r, \rho \ge 1$, $D_0 := |y - z|$, and $a, a' \in C^\infty(\Sp^{d-1})$,
\begin{equation}\label{eq:angular-inner-prod}
\big|\ip{K_{P,a}}{K_{P',a'}}\big|
\lesssim_{d,\phi,N} \norm{a}_{C^J} \norm{a'}_{C^J}
\frac{(r\rho)^s}{(1 + D_0 + |r - \rho|)^s}
\sum_{\pm,\pm} \big(1 + |r \pm \rho \pm D_0|\big)^{-N}.
\end{equation}
\end{lemma}

\begin{proof}
By homogeneity assume $\norm{a}_{C^J}, \norm{a'}_{C^J} \le 1$. If $D_0 \le 1$, then $\big||x-y| - |x-z|\big| \le 1$; integrating in polar coordinates around the center of the smaller sphere and using Schwartz decay of $\phi$ gives $O_N(\min(r,\rho)^{d-1}(1 + |r - \rho|)^{-N})$, which implies \eqref{eq:angular-inner-prod}.

Assume $D := D_0 > 1$. By rigid motion set $y = 0$ and $z = D e_1$, and pass to bipolar coordinates $v = |x|$, $w = |x - D e_1|$ on the triangle region $|v - w| < D < v + w$. Writing $x = x_1 e_1 + h\vartheta$ with $\vartheta \in \Sp^{d-2}$, we have
\[
x_1 = \frac{v^2 - w^2 + D^2}{2D}, \qquad
h = \frac{\big((v+w+D)(v+w-D)(D+v-w)(D+w-v)\big)^{1/2}}{2D},
\]
and $dx = (vw/D) h^{d-3}\,dv\,dw\,d\sigma_{\Sp^{d-2}}(\vartheta)$. Put $\delta := \min(v+w-D, D+v-w, D+w-v) > 0$. In the product for $4 D^2 h^2$, the sum of the three sides is at most three times the longest side and the two non-minimal gaps are bounded by twice the two shorter sides, so $h^2 \lesssim (vw/D)\delta$. Moreover, each linear factor and each of $v, w, D$ is at least $\delta$, while $h/v, h/w \le 1$ and $1 - x_1/v = (w - v + D)(w + v - D)/(2Dv) \le 2$ (and similarly for $1 + (x_1 - D)/w$). Integrating over $\vartheta \in \Sp^{d-2}$, the resulting weight $A(v,w)$ therefore satisfies
\[
|\partial_v^j A(v,w)| \lesssim_{d,j} \Big(\frac{vw}{D}\Big)^s \delta^{(d-3)/2 - j}, \qquad 0 \le j \le J.
\]

We must bound $\iint A(v,w)\phi(v-r)\overline{\phi(w-\rho)}\,dv\,dw$. Let $H := \min(|r+\rho-D|, |D+r-\rho|, |D+\rho-r|)$. In the triangle region $\delta \le H + |v-r| + |w-\rho|$. If $H \le 10$, the bound for $j = 0$ and rapid decay of $\phi$ directly yield $O_N((r\rho/D)^s)$. If $H > 10$, the region $|v-r| + |w-\rho| \ge H/4$ contributes $O_N((r\rho/D)^s H^{-N})$ by Schwartz decay. If $(r,\rho,D)$ fails the strict triangle inequality, no region remains; otherwise $r, \rho, D \ge H$, and on $|v-r|, |w-\rho| \le H/4$ we have $\delta \asymp H$, $v \asymp r$, $w \asymp \rho$. Inserting a smooth cutoff supported in $|v-r|, |w-\rho| \le H/4$ (equal to $1$ on $\le H/8$), expanding the cut-off amplitude in a Taylor polynomial of degree $J - 1$ in $v$ around $r$---whose integral against $\phi(v-r)$ vanishes identically because $0 \notin \supp\widehat{\phi}$---and bounding the remainder gives $O_J((r\rho/D)^s H^{(d-3)/2 - J})$. Choosing $J > N + \lceil s \rceil + (d-3)/2$ and using $|r - \rho| \le D_0 + |r \pm \rho \pm D_0|$ to upgrade the denominator from $(1 + D_0)^s$ to $(1 + D_0 + |r - \rho|)^s$ proves \eqref{eq:angular-inner-prod}.
\end{proof}

\subsection{Global $L^2$ assembly and proof of Proposition~\ref{prop:dist-est} for $d \ge 4$}
\label{subsec:high-dim-assembly}

Because $1 - s = \frac{3 - d}{2} \le -\frac{1}{2} < 0$ whenever $d \ge 4$, Lemma~\ref{lem:angular-inner-prod} allows us to add the local $L^2$ estimates \eqref{eq:iter-L2} over all cubes and all large scales $L \ge L_0$.

\begin{proposition}[Global $L^2$ assembly for $d \ge 4$]\label{prop:high-dim-L2}
Let $d \ge 4$, and let $V \ge 2U \ge 4$ and $D \ge 1$ be dyadic. For each dyadic $L \ge 1$, let $S_L \subset \R^d \times [L, 2L)$ be a finite $1$-separated set satisfying \eqref{eq:frostman}, with $S_L = \emptyset$ for all but finitely many dyadic $L \ge 1$. Fix $N_1 := 100(d+2)$ in Lemma~\ref{lem:angular-inner-prod} and let $J_1 = J(d, N_1)$. Set $X := (V D)^B$ with an integer $B = B(d, J_1) \ge 10$ sufficiently large, and let $L_0 \ge X^{B_1}$ be dyadic with $B_1 = B_1(d, J_1)$ sufficiently large (in particular $L_0 \ge C_d X^3$). Suppose that for each dyadic $L \ge L_0$, the coefficients satisfy $|a_P| \le 1$ and the angular amplitudes $a(P,\cdot)$ ($P \in S_L$) satisfy $\sup_{P \in S_L} \norm{a(P,\cdot)}_{C^{J_1}} \le C_1 D^{J_1}$ for some $C_1 \ge 0$. Writing $H_{Q \cap S_L}(\phi, a)(\omega, t) := \sum_{P \in Q \cap S_L} a_P a(P,\omega)\phi(t - \pi_\omega P)$, if
\begin{equation}\label{eq:high-dim-L2-hyp}
\sum_{\ell(Q) = X} \norm{H_{Q \cap S_L}(\phi, a)}_{L^2(\Sp^{d-1} \times \R)}^2 \le A_* \# S_L \qquad (L \ge L_0)
\end{equation}
for some $A_* \ge 1$, then
\begin{equation}\label{eq:high-dim-L2-conc}
\Big\|\sum_{L \ge L_0} \sum_{P \in S_L} a_P K_{P, a(P,\cdot)}\Big\|_{L^2(\R^d)}^2
\lesssim_{d,\phi} (A_* + C_1^2) \sum_{L \ge L_0} L^{d-1} \# S_L,
\end{equation}
with implicit constant independent of the number of nonempty slices $S_L$ and of the maximum radius.
\end{proposition}

\begin{proof}
Write $M_L := L^{d-1} \# S_L$ and $M := \sum_{L \ge L_0} M_L$. Fix a single scale $L \ge L_0$ and partition $\R^{d+1}$ into dyadic cubes $Q$ of side $X$. By Lemma~\ref{lem:sphere-local-transfer} ($j = 2$) and \eqref{eq:high-dim-L2-hyp}, the diagonal sum of squared norms over cubes $Q$ is bounded by
\[
C A_* M_L + C C_1^2 X^4 D^{2J_1} L^{-2} L^{d-1} \sum_{\ell(Q) = X} (\#(S_L \cap Q))^2
\lesssim (A_* + C_1^2) M_L,
\]
since $\#(S_L \cap Q) \lesssim X^{d+1}$ and $L \ge L_0 \ge X^{B_1}$ absorbs $X^{d+5} D^{2J_1}$. By Cauchy--Schwarz, the same bound holds for all pairs of cubes $(Q, Q')$ with $\sup$-norm index difference at most $2$.

For all remaining pairs $P, P' \in S_L$, we have $|P - P'| \ge X$. By Lemma~\ref{lem:angular-inner-prod}, removing the common factor $C C_1^2 D^{2J_1}$ (which we restore at the end), each pair contributes at most $L^{2s} (1 + |P - P'|)^{-s} \sum_{\pm,\pm} (1 + |r \pm r' \pm D_0|)^{-N_1}$. Fix $P \in S_L$ and sum over dyadic distances $W \le |P - P'| < 2W$:
\begin{itemize}[leftmargin=2em]
\item For $X \le W \le 20L$, the ball condition \eqref{eq:frostman} gives at most $C U W$ partners $P' \in S_L$ (using $O(1)$ balls of radius $L$ if $W > L$), contributing at most $C U W^{1-s} L^{2s}$. Because $s \ge 3/2$, summing over dyadic $W \ge X$ yields $C U X^{1-s} L^{2s} \le C U X^{-1/2} L^{2s}$.
\item For $W > 20L$, covering the product of a spatial ball of radius $2W$ with $[L,2L)$ by $O((W/L)^d)$ parameter balls of radius $L$ yields at most $C U L (W/L)^d$ partners, while $|r \pm r' \pm D_0| \asymp W$ gives additional decay $W^{-N_1}$, summing to $C U L^{-10} L^{2s}$.
\end{itemize}
Restoring $C_1^2 D^{2J_1}$ and summing over $P \in S_L$, choosing $B$ sufficiently large so that $D^{2J_1} V X^{-1/2} \le 1$ bounds all single-scale interactions by $C(A_* + C_1^2) M_L$.

Now consider pairs from different dyadic scales $L, t \ge L_0$. Comparable scales $L/100 < t < 100L$ are handled by Cauchy--Schwarz. By symmetry assume $t \le L/100$, and fix $P = (y,r) \in S_L$ and $P' = (z,\rho) \in S_t$ (so $L^{d-1} = L^{2s}$ and $t^{d-1} = t^{2s}$; we bound the row sum over $P' \in S_t$ against $L^{2s}$).
\begin{itemize}[leftmargin=2em]
\item In the near-tangency shell $\big||y - z| - r\big| \le 8t$, the spatial centers $z$ lie in an annulus of radius $r \asymp L$ and thickness $O(t)$, which is covered by $O((L/t)^{d-1})$ parameter balls of radius $t$. By \eqref{eq:frostman}, each ball contains at most $C U t$ points of $S_t$, giving at most $C U t (L/t)^{d-1}$ partners $P'$. Since $D_0 \asymp L$, each pair contributes at most $(Lt)^s L^{-s} = t^s$ (before $C_1^2 D^{2J_1}$), so the sum over $P' \in S_t$ is at most $C U t (L/t)^{d-1} t^s = C U t^{1 - s} L^{2s}$.
\item For dyadic $W$ with $8t \le W \le 12L$ and $W \le \big||y - z| - r\big| < 2W$, there are at most $C U t (L/t)^{d-1} (W/t)$ partners $P'$, and Lemma~\ref{lem:angular-inner-prod} contributes $t^s W^{-N_1}$ per pair (since $D_0 + |r - \rho| \gtrsim L$), summing over dyadic $W$ to $C U t^{1-s} L^{2s}$.
\item For $|y - z| \asymp W > 10L$, there are at most $C U t (W/t)^d$ partners, and each pair contributes $(Lt/W)^s W^{-N_1}$, again summing to $\ll U t^{1-s} L^{2s}$.
\end{itemize}
Since $1 - s \le -1/2$, summing over dyadic $t$ with $L_0 \le t \le L/100$ gives at most $C C_1^2 D^{2J_1} U L_0^{-1/2} L^{2s}$. Choosing $B_1$ large enough that $D^{2J_1} V L_0^{-1/2} \le 1$ (which holds since $L_0 \ge X^{B_1}$ and $X = (VD)^B$), and summing over $P \in S_L$ and $L \ge L_0$, establishes \eqref{eq:high-dim-L2-conc}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dist-est} for $d \ge 4$]
Fix $0 < \delta < 1$ and $\lambda \ge (2U)^{1/p_c}$. Let $V$ be the least dyadic integer $\ge \lambda^{p_c}$, so $2U \le \lambda^{p_c} \le V < 2\lambda^{p_c}$, and put $E := \lambda^{2 - p_c} = (\lambda^{p_c})^{1/d} \le V^{1/d}$. Choose $0 < \epsilon < \min(1/4, \delta/4)$ and pick $k = k(d,\delta) \ge 1$ large enough that $4s(2/q_c)^k < \delta/4$; then \eqref{eq:m-recurrence} gives
\[
m_k^* = E^{-s(1 - (2/q_c)^k)} \le V^{\delta/4} E^{-s}.
\]
Take $B, B_1$ from Proposition~\ref{prop:high-dim-L2}, form the Regime~(II) scales $D_i, X_i, Z_i$ ($1 \le i \le k$) of Proposition~\ref{prop:local-iter} with this $V, E, B$, and choose a dyadic $L_0$ as a sufficiently large fixed power of $V$ so that
\begin{equation}\label{eq:L0-high-dim}
L_0 \ge X_k^{B_1}, \qquad L_0 \ge C_d Z_k^3, \qquad \frac{Z_k^2 D_k}{L_0} \le V^{-10(d+1)}.
\end{equation}
In particular, $l(L_0) \lesssim_{d,\delta} l(V)$, so there are $O_{d,\delta}(l(V))$ dyadic scales $L < L_0$.

For $L < L_0$, Lemma~\ref{lem:single-scale} and H\"older's inequality over the $O_{d,\delta}(l(V))$ scales give
\[
\Big\|\sum_{L < L_0} \sum_{P \in S_L} a_P F_P^\chi\Big\|_{L^{p_c}(\R^d)}^{p_c}
\lesssim_{\delta,d,\chi} l(V)^{C_d} M,
\]
so Chebyshev's inequality bounds the superlevel set at height $\lambda/4$ by $C_\delta l(V)^{C_d} \lambda^{-p_c} M$.

For $L \ge L_0$, Lemma~\ref{lem:FP-asymp} lets us replace $F_P^\chi$ by $\phi(|\cdot - y| - r)$ with total $L^1$ error at most $C L_0^{-1} M \le C V^{-10} M$, whose superlevel set at height $\lambda/4$ has measure $\lesssim \lambda^{-1} V^{-10} M \le \lambda^{-p_c} M$. On the remaining sum, apply Proposition~\ref{prop:local-iter} (Regime~(II)) separately to $\cP_0 = S_L$ for each $L \ge L_0$, with the same scales $D_i, X_i, Z_i$ and $E$, yielding masks $b_0 = 1, b_1,\dots,b_k$ and the telescoping identity
\[
1 = b_k(P,\omega) + \sum_{i=1}^k \big(b_{i-1}(P,\omega) - b_i(P,\omega)\big).
\]
Evaluating at $\omega = (x - y)/|x - y|$ decomposes $\sum_{L \ge L_0} \sum_{P \in S_L} a_P \phi(|x-y|-r) = G_{\mathrm{hi}} + \sum_{i=1}^k G_i$, where $G_{\mathrm{hi}}$ carries $b_k$ and $G_i$ carries $b_{i-1} - b_i$.

For $G_{\mathrm{hi}}$, summing Lemma~\ref{lem:sphere-local-transfer} ($j = 1$) over cubes of side $Z_k$ and using \eqref{eq:iter-L1}, $|\nabla_\omega b_k| \lesssim D_k$, and \eqref{eq:L0-high-dim} yields
\[
\norm{G_{\mathrm{hi}}}_{L^1(\R^d)}
\lesssim_{\delta,d,\chi} \big(V^\epsilon l(V)^{C_k} V^{\delta/4} E^{-s} + V^{-10(d+1)}\big) M.
\]
For each $G_i$ ($1 \le i \le k$), we have $\norm{b_{i-1}(P,\cdot) - b_i(P,\cdot)}_{C^{J_1}} \lesssim D_i^{J_1}$, and \eqref{eq:iter-L2} supplies hypothesis \eqref{eq:high-dim-L2-hyp} with $A_* = \max(1, C_\delta V^\epsilon l(V)^{C_k} E)$. Applying Proposition~\ref{prop:high-dim-L2} to each $G_i$ and summing over $1 \le i \le k$ by Cauchy--Schwarz gives
\[
\Big\|\sum_{i=1}^k G_i\Big\|_{L^2(\R^d)}^2
\lesssim_{\delta,d,\chi} V^\epsilon l(V)^{C_k} E M.
\]
Moreover,
\[
\lambda^{-1} E^{-s} = \lambda^{-1} \lambda^{-s(2 - p_c)} = \lambda^{-p_c},
\qquad
\lambda^{-2} E = \lambda^{-2} \lambda^{2 - p_c} = \lambda^{-p_c},
\]
since $s(2 - p_c) = \frac{d-1}{2} \cdot \frac{2}{d+1} = \frac{d-1}{d+1} = p_c - 1$. Applying Chebyshev's inequality to $G_{\mathrm{hi}}$ (in $L^1$) and $\sum_{i=1}^k G_i$ (in $L^2$) at height $\lambda/4$, and absorbing $V^{\epsilon + \delta/4} l(V)^{C_k} \lesssim_\delta V^\delta \lesssim \lambda^{p_c \delta}$, we obtain $|\{|G| \ge \lambda\}| \lesssim_{\delta,d,\chi} \lambda^{-p_c(1-\delta)} M$.
\end{proof}

\section{Three dimensions}\label{sec:d3-assembly}

Here $d=3$, $p_c=3/2$ and $q_c=3$. Since $\frac{d-1}2=1$, we do not need the letter $s$ for this number, and we use it for a radial variable. We prove Proposition~\ref{prop:d3-wide-contact} and then complete the proof of Proposition~\ref{prop:dist-est}, following the scheme of \cite[\S\S 9--11]{Lai2026Plane}.

\subsection{Proof of Proposition~\ref{prop:d3-wide-contact}}\label{subsec:d3-wide-proof}

We first bound, on average over the direction $\omega$, how many points of a set have nearly the same projection $\pi_\omega$.

\begin{lemma}[Average projection multiplicity in $d = 3$]\label{lem:d3-mult}
Fix $C \ge 1$ and $C' \ge C$. Let $X \subset B(0, CT) \subset \R^4$ be a finite set of $N$ points satisfying \eqref{eq:X-T-density}, where $T \ge 2$ and $D \ge 1$. For $1 \le h \le T$ put $m_h(Q, \omega) := \#\{Q' \in X : \abs{\pi_\omega(Q' - Q)} \le h\}$. Then
\begin{equation}\label{eq:d3-mult}
\int_{\Sp^2} \sum_{Q \in X} m_h(Q, \omega)^{1/2} \, d\sigma(\omega) \lesssim_{C, C'} N \bigl(Dh\log(2T)\bigr)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $Q \in X$. For $Q' \in X$ write $Q' - Q = (v, t) \in \R^3 \times \R$ and $W = \abs{Q' - Q}$, so that $\pi_\omega(Q' - Q) = t + \ip{v}{\omega}$. Suppose that $W \ge 4h$ and that $\abs{t + \ip{v}{\omega}} \le h$ for some $\omega$. Then $\abs{t} \le \abs{v} + h$, hence $W \le 2\abs{v} + h$ and $\abs{v} \ge \frac38 W$. The directions $\omega$ with $\abs{t + \ip{v}{\omega}} \le h$ lie in a zone of height at most $2h/\abs{v}$. By Archimedes' theorem its area is at most $4\pi h/\abs{v} \lesssim h/W$.

By~\eqref{eq:X-T-density} there are $O_{C, C'}(DW)$ points $Q' \in X$ with $\abs{Q' - Q} \le 2W$, for every $W \ge h$. (If $2W > C'T$, we use $N \le C^2 DT$, which is~\eqref{eq:X-T-density} for the ball $B(0, CT)$.) We sum over the points with $\abs{Q' - Q} < 4h$ and over the dyadic distances $W = 2^l \cdot 4h \le 2CT$, $l \ge 0$:
\[
\int_{\Sp^2} m_h(Q, \omega)\,d\sigma(\omega) \lesssim_{C, C'} Dh + \sum_W DW \cdot \frac hW \lesssim_{C, C'} Dh\log(2T).
\]
The Cauchy--Schwarz inequality on $\Sp^2$ bounds the integral of $m_h(Q, \omega)^{1/2}$ by a constant times $(Dh\log(2T))^{1/2}$. Summing over $Q \in X$ gives~\eqref{eq:d3-mult}.
\end{proof}

\begin{lemma}[Two-dimensional barycentric interpolation on a spherical cap]\label{lem:barycentric-cap}
Let $\omega_J \in \Sp^2$, $0 < \rho \le 1/8$, and identify $T_{\omega_J}\Sp^2 \cong \R^2$. For $u \in B(0, 2\rho) \subset \R^2$, let $\omega(u) := \sqrt{1 - \abs{u}^2}\,\omega_J + u \in \Sp^2$. Suppose $u_1, u_2, u_3 \in B(0, 2\rho)$ form a triangle of area $\mathcal{A} := \frac{1}{2}\abs{\det(u_2 - u_1, u_3 - u_1)} > 0$. Then there exist unique $\lambda_1, \lambda_2, \lambda_3 \in \R$ with $\sum_{a=1}^3 \lambda_a = 1$, $\sum_{a=1}^3 \lambda_a u_a = 0$, and
\begin{equation}\label{eq:bary-bound}
\abs{\lambda_a} \le \frac{2\rho^2}{\mathcal{A}} \qquad (a = 1, 2, 3).
\end{equation}
Moreover, if $Q, Q' \in B(0, CT) \subset \R^4$ ($C, T > 0$) satisfy $\abs{\pi_{\omega(u_a)}(Q - Q')} \le 2m$ ($m \ge 0$) for $a = 1, 2, 3$, then
\begin{equation}\label{eq:bary-transfer}
\abs{\pi_{\omega_J}(Q - Q')} \le \frac{6\rho^2}{\mathcal{A}}\bigl(2m + 8CT\rho^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The linear system $\sum_{a=1}^3 \lambda_a = 1$, $\sum_{a=1}^3 \lambda_a u_a = 0$ has $3 \times 3$ determinant $\det(u_2 - u_1, u_3 - u_1) = \pm 2\mathcal{A} \ne 0$. By Cramer's rule, $\abs{\lambda_1} = \abs{\det(u_2, u_3)}/(2\mathcal{A}) \le \abs{u_2}\abs{u_3}/(2\mathcal{A}) \le 2\rho^2/\mathcal{A}$, and symmetrically for $\lambda_2, \lambda_3$, giving~\eqref{eq:bary-bound}.

Put $g(u) := \pi_{\omega(u)}(Q - Q') = (r - r') + \ip{y - y'}{\omega(u)}$. Since $1 - \sqrt{1 - \abs{u}^2} = \abs{u}^2 / (1 + \sqrt{1 - \abs{u}^2}) \le \abs{u}^2 \le 4\rho^2$ on $B(0, 2\rho)$ and $\abs{y - y'} \le 2CT$, we have
\[
g(u) = g(0) + \ip{y - y'}{u} + R(u), \qquad \abs{R(u)} = \bigl\lvert\ip{y - y'}{\omega_J}\bigl(1 - \sqrt{1 - \abs{u}^2}\bigr)\bigr\rvert \le 2CT \cdot 4\rho^2 = 8CT\rho^2.
\]
Multiplying by $\lambda_a$ and summing over $a = 1, 2, 3$ kills the linear term $\ip{y - y'}{\sum \lambda_a u_a} = 0$, leaving
\[
\abs{g(0)} = \Bigl\lvert \sum_{a=1}^3 \lambda_a \bigl(g(u_a) - R(u_a)\bigr) \Bigr\rvert \le \sum_{a=1}^3 \abs{\lambda_a}(2m + 8CT\rho^2),
\]
which combined with~\eqref{eq:bary-bound} yields~\eqref{eq:bary-transfer}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:d3-wide-contact}]
We may assume $T$ is sufficiently large in terms of the fixed constants. Set
\[
\rho := T^{-1/3}, \qquad \beta := 1/10, \qquad K_0 := 100 \rho A T^{1/100},
\]
and define the two multiplicity scales
\[
h_0 := C_1 T\rho = C_1 T^{2/3}, \qquad h_1 := C_2 (m + T\rho^2)(\rho A)^{3/2} \lesssim T^{7/12},
\]
with sufficiently large constants $C_1, C_2$ chosen below. Note that $1 \le h_0, h_1 \le T$ for large $T$ and $A \le T^{1/2}$.

Choose a maximal $\rho/2$-separated net $\{\omega_J^0\} \subset \Sp^2$ and cover $\Sp^2$ by the $O(\rho^{-2})$ spherical caps $J := B_{\Sp^2}(\omega_J^0, \rho)$, so that both $\{J\}$ and the doubled caps $\{2J\}$ have bounded overlap, and each cap $J$ contains $O((\rho A)^2)$ directions of $\Theta$. For each cap $J$, choose a representative direction $\omega_J$ by averaging over the concentric subcap $\tfrac{1}{4} J := B_{\Sp^2}(\omega_J^0, \rho/4)$ (which costs only an absolute factor in Markov averaging); declare a pair $(Q, J)$ \emph{bad} if $m_h(Q, \omega_J) > T^\beta h$ for either $h = h_0$ or $h = h_1$. Put $\eps := 1/500$, so that $(\log(2T))^{1/2} \le T^\eps$ for large $T$. By Lemma~\ref{lem:d3-mult} and Markov's inequality, there exists a choice of $\{\omega_J\}$ for which the total number of counted pairs $(Q, \theta)$ lying in bad $(Q, J)$ is at most
\[
C (\rho A)^2 \cdot \rho^{-2} \cdot T^{\eps} N (D / T^\beta)^{1/2} = C A^2 N T^{\eps + (1/100 - 1/10)/2} \lesssim A^2 N T^{-1/25}.
\]

Now fix a cap $J$, let $\{I\}$ be a disjoint tiling of $\R$ by half-open intervals of length $h_0$, and sort the good points $Q \in X$ (for $J$) according to the unique interval $I$ containing $\pi_{\omega_J} Q$. Denote by $X_{J, I}$ the set of good points in $(J, I)$ and put $N_{J, I} := \# X_{J, I}$. Since the points of $X_{J, I}$ are good and $C_1$ is large enough,
\[
N_{J, I} \le C T^\beta h_0 \lesssim T^{1 + \beta}\rho, \qquad \sum_I N_{J, I} \le N.
\]
For any $Q \in X_{J, I}$ and any $\omega_j$ witnessing $(Q, \theta)$ with $\theta \in J$, since $\omega_J \in \tfrac{1}{4}J$ we have $\abs{\omega_j - \omega_J} \le \abs{\omega_j - \theta} + \abs{\theta - \omega_J^0} + \abs{\omega_J^0 - \omega_J} \le C_0/A + \rho + \rho/4 \le 3\rho/2 < 2\rho$ (for large $T$) and $\abs{\omega_j - \omega_J^0} \le \rho + C_0/A < 2\rho$, hence $\omega_j \in 2J$ and $\abs{\pi_{\omega_j} Q - \pi_{\omega_J} Q} \le 2CT\rho$. Taking $C_1 \ge 8C$, every witnessing entry $(\omega_j, s_j)$ for $X_{J, I}$ satisfies $\omega_j \in 2J$ and $s_j \in 2I$. Let $b_{J, I}$ be the number of such entries; by bounded overlap of the caps $\{2J\}$ and intervals $\{2I\}$, we have $\sum_{J, I} b_{J, I} \lesssim B$.

For each $Q \in X_{J, I}$, let $k_Q$ denote the number of counted grid directions $\theta \in \Theta \cap J$ for $Q$. The points with $k_Q \le K_0$ contribute at most $N_{J, I} K_0$; summing over all $I$ and all $O(\rho^{-2})$ caps $J$ gives
\[
\sum_{J, I} N_{J, I} K_0 \lesssim \rho^{-2} N \cdot \rho A T^{1/100} = N \rho^{-1} A T^{1/100} \le N T^{1/3 + 1/2 + 1/100} \le N T^{0.844} \ll A^2 T^{-1/25} N,
\]
since $A^2 \ge T^{0.98}$.

It remains to bound the sum over $S_{J, I} := \{Q \in X_{J, I} : k_Q > K_0\}$. Fix $Q \in S_{J, I}$ and select one witnessing entry $j(\theta)$ for each counted $\theta \in \Theta \cap J$. By $c_{\mathrm{sep}}/A$-separation of $\Theta$ and~\eqref{eq:wide-contact-cond}, each entry witnesses at most $O(1)$ grid directions, and after passing to a greedy subset we obtain at least $c_3 k_Q$ witnessing entries in $2J$ whose orthogonal projections $u_a := P_{\omega_J^\perp}\omega_{j_a} \in B(0, 2\rho) \subset \R^2$ are $c_4/A$-separated. We form ordered witness triples $(j_1, j_2, j_3)$ for $Q$:
\begin{itemize}
\item Choose $j_1$ arbitrarily ($\ge c_3 k_Q$ choices).
\item Choose $j_2$ with $\abs{u_2 - u_1} \ge c_5 \sqrt{k_Q}/A$. A disk of radius $r$ in $\R^2$ holds at most $O((rA)^2 + 1)$ points of a $c_4/A$-separated set, so for small $c_5$ at least $\frac{1}{2} c_3 k_Q$ choices remain.
\item Choose $j_3$ with $\dist(u_3, \Aff(u_1, u_2)) \ge w := c_6 k_Q / (\rho A^2)$, where $\Aff(u_1, u_2) \subset \R^2$ is the affine line through $u_1$ and $u_2$. Because $k_Q > K_0 = 100 \rho A T^{1/100}$, we have $w A = c_6 k_Q / (\rho A) \ge 100 c_6 T^{1/100} \gg 1$. Hence the strip of width $w$ around $\Aff(u_1, u_2)$ inside $B(0, 2\rho)$ (which has length at most $4\rho$) contains at most $O(\rho w A^2) = O(c_6 k_Q)$ points of the $c_4/A$-separated set, leaving at least $\frac{1}{2} c_3 k_Q$ choices for small $c_6$.
\end{itemize}
Every resulting triple has triangle area
\[
\mathcal{A}(u_1, u_2, u_3) = \tfrac{1}{2}\abs{u_2 - u_1}\,\dist(u_3, \Aff(u_1, u_2)) \ge \tfrac{1}{2} c_5 c_6 \frac{k_Q^{3/2}}{\rho A^3} \gtrsim \frac{(\rho A T^{1/100})^{3/2}}{\rho A^3} \ge \rho^{1/2} A^{-3/2},
\]
and the number of such triples for $Q$ is $\gtrsim k_Q^3$.

If two points $Q, Q' \in S_{J, I}$ share the same witness triple $(j_1, j_2, j_3)$, then $\abs{\pi_{\omega_{j_a}}(Q - Q')} \le 2m$ for $a = 1, 2, 3$, so Lemma~\ref{lem:barycentric-cap} gives
\[
\abs{\pi_{\omega_J}(Q - Q')} \lesssim \frac{\rho^2}{\rho^{1/2} A^{-3/2}}(2m + 8CT\rho^2) = (\rho A)^{3/2}(2m + 8CT\rho^2) \le h_1
\]
for $C_2$ sufficiently large. Since $Q$ is good, at most $T^\beta h_1$ points $Q' \in S_{J, I}$ can share $(j_1, j_2, j_3)$. Counting witness quadruples $(Q; j_1, j_2, j_3)$ in two ways therefore gives
\[
\sum_{Q \in S_{J, I}} k_Q^3 \lesssim T^\beta h_1 \, b_{J, I}^3.
\]
Applying H\"older's inequality over $S_{J, I}$ yields
\[
\sum_{Q \in S_{J, I}} k_Q \le (\# S_{J, I})^{2/3} \Bigl(\sum_{Q \in S_{J, I}} k_Q^3\Bigr)^{1/3}
\lesssim N_{J, I}^{2/3} (T^\beta h_1)^{1/3} b_{J, I}.
\]
Using $N_{J, I} \lesssim T^{1+\beta}\rho = T^{2/3 + \beta}$ and $h_1 \lesssim T^{7/12}$ (as $m = T^{1/16} < T^{1/3} = T\rho^2$ and $\rho A \le T^{1/6}$), we compute
\[
N_{J, I}^{2/3} (T^\beta h_1)^{1/3} \lesssim T^{\frac{4}{9} + \frac{2\beta}{3} + \frac{\beta}{3} + \frac{7}{36}} = T^{\frac{23}{36} + \beta} = T^{\frac{23}{36} + \frac{1}{10}} \le T^{0.74} \ll A^2 T^{-1/25},
\]
since $A^2 T^{-1/25} \ge T^{0.98 - 0.04} = T^{0.94}$. Summing over all boxes $(J, I)$ yields $\sum_{J, I} \sum_{Q \in S_{J, I}} k_Q \lesssim A^2 T^{-1/25} B$, completing the proof.
\end{proof}

\subsection{Polar coordinates and the $L^1$ norm of one cap}\label{subsec:d3-polar}

For $f \in L^2(\R^3)$ we identify $\widehat{f}$ with its polar $L^2$-normalized density
\[
g(\rho, \omega) := \rho\,\widehat{f}(\rho\omega), \qquad \rho > 0,\quad \omega \in \Sp^2,
\]
and write $f = \cR g$. Thus $\cR : L^2((0, \infty) \times \Sp^2, d\rho\,d\sigma(\omega)) \to L^2(\R^3)$ is unitary. For a parameter $P = (y, r) \in \R^3 \times [1, \infty)$ and a smooth amplitude $h(\rho, \omega)$ supported in a fixed compact interval $[c_0, C_0] \subset (0, \infty)$ in $\rho$ (with room for a small enlargement), set
\begin{equation}\label{eq:d3-gP}
g_P[h](\rho, \omega) := r\,\e{-\rho \pi_\omega P} h(\rho, \omega).
\end{equation}
In particular, $\cR g_P[\chi] = F_P^\chi$ when $h(\rho, \omega) = \chi(\rho)$ is independent of $\omega$. Using a fixed finite smooth coordinate atlas on $\Sp^2$ (equivalently, the covariant derivatives $\nabla_\omega^b$ on $\Sp^2$), define for $A \ge 1$ and $j \in \N$ the scaled $C^j$ and $H^j$ norms
\[
B_j(A, h) := \max_{a + b \le j} A^{-b} \norm{\partial_\rho^a \nabla_\omega^b h}_{L^\infty},
\qquad
S_j(A, h)^2 := \sum_{a + b \le j} A^{-2b} \norm{\partial_\rho^a \nabla_\omega^b h}_{L^2(d\rho\,d\sigma)}^2.
\]
Both norms are nonincreasing in $A \ge 1$.

\begin{lemma}[Single-cap $L^1$ estimate in $\R^3$]\label{lem:d3-L1-cap}
Let $P = (y, r) \in \R^3 \times [1, \infty)$, let $1 \le A \le \sqrt{r}$, and let $h(\rho, \omega)$ be a smooth amplitude supported in a fixed compact interval $[c_0, C_0] \subset (0, \infty)$ in $\rho$ and on a spherical cap of radius at most $C/A$ in $\Sp^2$. Then
\begin{equation}\label{eq:d3-L1-cap}
\norm{\cR g_P[h]}_{L^1(\R^3)} \lesssim_{c_0, C_0, C} \frac{r^2}{A^2}\, B_8(A, h).
\end{equation}
In particular, for every $P = (y, r) \in \R^3 \times [1, \infty)$ and any smooth amplitude $h(\rho, \omega)$ supported in $[c_0, C_0]$ in $\rho$ (on all of $\Sp^2$), $\norm{\cR g_P[h]}_{L^1(\R^3)} \lesssim_{c_0, C_0} r^2 B_8(\sqrt{r}, h)$.
\end{lemma}

\begin{proof}
Partition the cap smoothly into $O_C(r/A^2)$ sub-caps of angular radius comparable to $c_1 r^{-1/2}$ (with a small absolute constant $c_1 > 0$ so every sub-cap has radius at most $1/10$), using cutoffs whose $b$-th angular derivatives are $O_b(r^{b/2})$. Fix one sub-cap centered at $\theta \in \Sp^2$. On its support, remove the spatial translation phase $\e{-(y + r\theta)\cdot \xi}$ from $\widehat{\cR g_P[h]}(\xi) = r\rho^{-1} \e{-\rho\pi_\omega P} h(\rho, \omega)$ and introduce the linear frequency coordinates $u := \ip{\xi}{\theta} \in \R$ and $v := \sqrt{r}\, P_{\theta^\perp}\xi \in \theta^\perp \cong \R^2$. On each sub-cap, $u$ is bounded below by a positive constant (depending on $c_0$) and
\[
r(\abs{\xi} - \ip{\xi}{\theta}) = \frac{\abs{v}^2}{\sqrt{u^2 + \abs{v}^2/r} + u},
\qquad
\frac{\xi}{\abs{\xi}} = \frac{u\theta + r^{-1/2} v}{\sqrt{u^2 + \abs{v}^2/r}}.
\]
Both $\rho = \sqrt{u^2 + \abs{v}^2/r}$ and the phase $r(\abs{\xi} - \ip{\xi}{\theta})$ have uniformly bounded derivatives of every fixed order in $(u, v)$, while every positive-order $(u, v)$-derivative of $\xi/\abs{\xi}$ is $O_j(r^{-1/2})$. After dividing by $r$, the resulting symbol is supported in a fixed compact subset of $\R^3_{(u, v)}$ with $C^8$ norm bounded by $C' B_8(\sqrt{r}, h) \le C' B_8(A, h)$. Four integrations by parts in $(u, v)$ bound its inverse Fourier transform by $C'' B_8(\sqrt{r}, h)(1 + \abs{x})^{-4} \in L^1(\R^3)$. Since invertible linear changes of frequency preserve the $L^1(\R^3)$ norm of the inverse Fourier transform, each sub-cap contributes $O_{c_0, C_0}(r B_8(\sqrt{r}, h)) \le O_{c_0, C_0}(r B_8(A, h))$. Summing over the $O_C(r/A^2)$ sub-caps gives~\eqref{eq:d3-L1-cap}, and taking $A = 1$, $C = 2$ while retaining $B_8(\sqrt{r}, h)$ yields the full-sphere estimate.
\end{proof}

We also record the $d = 3$ stationary-phase comparison around a common spatial origin $y_0$. For $L \le r < 2L$, $\abs{y - y_0} \le Z$ with $1 \le Z \le L/10$, and smooth $b_P$ on $\Sp^2$ with $\norm{\nabla_\omega^j b_P}_\infty \le C_j D^j$ ($D \ge 1$), expanding the polar inverse Fourier transform of $F_P^\chi[b_P] := \cR g_P[\chi b_P]$ via the stationary-phase expansion on $\Sp^2$ at $x = y_0 + s\nu$ ($L/2 \le s \le 4L$, $\nu \in \Sp^2$) yields
\begin{equation}\label{eq:d3-common-origin}
F_P^\chi[b_P](y_0 + s\nu) = c_+ \frac{r}{s}\, b_P(\nu)\, \phi(s + \ip{y_0}{\nu} - \pi_\nu P) + E_P(s, \nu),
\end{equation}
where $\phi = \check\chi$ on $\R$, $c_+ \in \C$ is a fixed unimodular constant, and
\[
\abs{E_P(s, \nu)} \lesssim L^{-1}(D + Z)^{24} (1 + \abs{s - r})^{-4} \quad (L/2 \le s \le 4L),
\]
while $\abs{F_P^\chi[b_P](y_0 + s\nu)} \lesssim (D + Z)^{24}(1 + L + s)^{-6}$ outside $[L/2, 4L]$. Indeed, setting $a(\rho, \omega) := \e{\rho\ip{y_0 - y}{\omega}} b_P(\omega)$ and rotating $\nu$ to the north pole, we parameterize $\Sp^2$ by height $u = \ip{\nu}{\omega} \in [-1, 1]$ and integrate $a(\rho, \omega)$ over each latitude circle $\{u = \text{const}\}$. Since $\abs{y_0 - y} \le Z$ and $\norm{\nabla_\omega^j b_P}_\infty \le C_j D^j$, the resulting latitude average $A_\nu(\rho, u)$ is smooth on $[-1, 1]$ with $\abs{\partial_\rho^j \partial_u^m A_\nu(\rho, u)} \lesssim_{j, m} (D + Z)^{j + 2m}$ uniformly on $\supp\chi$. Ten integrations by parts in $u \in [-1, 1]$ yield
\[
\int_{\Sp^2} \e{s\rho\ip{\nu}{\omega}} a(\rho, \omega)\,d\sigma(\omega)
= (s\rho)^{-1} \sum_{\pm} \e{\pm s\rho}\bigl(c_\pm a(\rho, \pm\nu) + R_\pm(\rho, \nu)\bigr),
\]
where the factored remainders satisfy $\abs{\partial_\rho^j R_\pm(\rho, \nu)} \lesssim s^{-1}(D + Z)^{24}$ for all $0 \le j \le 4$ (and $c_+ = \e{-1/4} = -i$). Multiplying by $r\rho\chi(\rho)\e{-r\rho}$ cancels $\rho^{-1}$ to leave $r/s$: the positive-phase leading term yields $c_+ (r/s) b_P(\nu) \phi(s + \ip{y_0}{\nu} - \pi_\nu P)$, four integrations by parts in $\rho$ treat the factored remainders $R_\pm$ (producing $s^{-1}(1 + \abs{s \mp r})^{-4}$), and five integrations by parts in $\rho$ treat the non-stationary negative-phase leading term $\e{-(s + r)\rho}$ (producing $O((D + Z)^5 L^{-5}) \lesssim L^{-1}(D + Z)^{24}(1 + \abs{s - r})^{-4}$). Outside $s \in [L/2, 4L]$, since $\abs{y - y_0} \le Z \le L/10$, the Cartesian frequency phase $\ip{x - y}{\xi} - r\abs{\xi}$ has gradient of length $\gtrsim L + s$ on $\supp\chi$, so seven integrations by parts in $\xi$ absorb the amplitude prefactor $r \in [L, 2L)$ and give $\abs{F_P^\chi[b_P](y_0 + s\nu)} \lesssim (D + Z)^{24}(1 + L + s)^{-6}$.

\subsection{Deleting caps}\label{subsec:d3-chart}

Let a parent cube of side $H$ in $\R^4$ with center $P_* = (y_*, r_*)$ be partitioned into children $C$. Fix the constants of Proposition~\ref{prop:d3-matching} ($\eta_0 = 10^{-5}$, $c_\star = 1/10$) and choose fixed exponents
\begin{equation}\label{eq:d3-params}
\kappa := 10^{-7}, \qquad \gamma := 10^{-9}, \qquad j_0 := 1000, \qquad J := 10^8(j_0 + 10), \qquad \tau := 10^{-16}.
\end{equation}
In a step at sufficiently large side $H$, take $A \in [H^{(1-\tau)/2}, H^{1/2}]$ (in particular, $A$ is sufficiently large that the one-sided hemisphere chart below is well-defined on $B_{\Sp^2}(\theta, 3/A)$) and $K := H^\kappa$. Choose a maximal $A^{-1}$-separated grid $\Theta_A \subset \Sp^2$ and real smooth functions $\{\lambda_\theta\}_{\theta \in \Theta_A}$ on $\Sp^2$ such that
\[
\sum_{\theta \in \Theta_A} \lambda_\theta^2 = 1, \qquad \supp\lambda_\theta \subset B_{\Sp^2}(\theta, 2/A), \qquad \abs{\nabla_\omega^l \lambda_\theta} \le C_l A^l.
\]
For each $\theta \in \Theta_A$, fix an orthonormal basis of $\theta^\perp \cong \R^2$ and introduce on $B_{\Sp^2}(\theta, 3/A)$ the local coordinates
\begin{equation}\label{eq:d3-w-coord}
w := A\rho\, P_{\theta^\perp}\omega \in \R^2,
\qquad
J_A(\rho, w) := \rho^{-2}\Bigl(1 - \frac{\abs{w}^2}{A^2 \rho^2}\Bigr)^{-1/2},
\end{equation}
so that $d\rho\,d\sigma(\omega) = A^{-2} J_A(\rho, w)\, d\rho\,dw$. Define the common chart operator $\mathcal V : L^2(d\rho\,d\sigma) \to \ell^2(\Theta_A; L^2(\R^3_u))$ by
\[
(\mathcal V g)_\theta := \F_{\rho, w}^{-1}\bigl[A^{-1} J_A^{1/2} \lambda_\theta(\omega)\,\e{\rho\pi_\omega P_*} g(\rho, \omega)\bigr],
\]
extending the bracket by zero outside the chart. By Plancherel and $\sum_\theta \lambda_\theta^2 = 1$, we have $\mathcal V^* \mathcal V = I$ and $\norm{\mathcal V^*} \le 1$.

For $P = (y, r)$ in the parent cube, put
\begin{equation}\label{eq:d3-beta}
\beta_{P, \theta} := \bigl(\pi_\theta(P - P_*),\; P_{\theta^\perp}(y - y_*)/A\bigr) \in \R \times \R^2 = \R^3.
\end{equation}
Then $\rho\pi_\omega(P - P_*) = (\rho, w) \cdot \beta_{P, \theta} + q_{P, \theta}(\rho, w)$, where
\[
q_{P, \theta}(\rho, w) := \ip{y - y_*}{\theta}\,\rho\Bigl(\sqrt{1 - \frac{\abs{w}^2}{A^2 \rho^2}} - 1\Bigr)
\]
has every fixed $(\rho, w)$-derivative bounded by $O_j(H/A^2)$ on the chart support. Writing $v_\theta := J_A^{1/2} \lambda_\theta \e{-q_{P, \theta}} h$ in $(\rho, w)$, we obtain
\[
(\mathcal V g_P[h])_\theta(u) = \frac{r}{A}\,\check v_\theta(u - \beta_{P, \theta}), \qquad u \in \R^3.
\]

For each child $C$ and direction $\theta \in \Theta_A$, let $\Omega_{C, \theta} \subset \R^3$ be a bounded measurable deletion set. Fix a nonnegative Schwartz function $\zeta$ on $\R^3$ with $\int_{\R^3} \zeta = 1$ and $\supp\widehat\zeta \subset B(0, 1)$, set $\zeta_K(u) := K^{-3}\zeta(u/K)$, and put
\[
b_{C, \theta} := 1 - \zeta_K * \1_{\Omega_{C, \theta}},
\qquad
g_{\mathrm{new}} := \mathcal V^*\Bigl(\sum_C b_{C, \theta} (\mathcal V g_C)_\theta\Bigr)_{\theta \in \Theta_A}.
\]
Then $0 \le b_{C, \theta} \le 1$, $\norm{\nabla b_{C, \theta}}_\infty \lesssim K^{-1}$, and $b_{C, \theta}$ (resp.\ $1 - b_{C, \theta}$) is $O_M(K^{-M})$ at distance $\ge K^2$ from $\Omega_{C, \theta}^c$ (resp.\ $\Omega_{C, \theta}$).

\begin{lemma}[Effect of the deletion operator in $\R^3$]\label{lem:d3-op-effect}
Let $H$ be sufficiently large in terms of $[c_0, C_0]$, and let $h(\rho, \omega)$ be a smooth amplitude supported in $[c_0, C_0]$ in $\rho$. For any $P \in C$, the operation $\mathcal V^*(b_{C, \theta} (\mathcal V g_P[h])_\theta)_\theta$ equals $g_P[h']$, where the radial support of $h'$ lies in the $K^{-1}$-neighborhood of that of $h$, and
\begin{equation}\label{eq:d3-SJ}
S_J(A, h') \le C_J(1 + H/A^2)^{2J} S_J(A, h).
\end{equation}
If $S_J(A, h) \le H^{1/10}$, then:
\begin{enumerate}[label=(\roman*)]
\item $h' = m_P(\omega) h + e_P$, where $m_P(\omega) := \sum_{\theta \in \Theta_A} \lambda_\theta(\omega)^2 b_{C, \theta}(\beta_{P, \theta})$ and $B_{j_0}(A, e_P) \lesssim H^{-\kappa/2}(1 + \norm{h}_\infty)$;
\item $\norm{\1_{\{\abs{u} \ge K^2\}} \check v_\theta}_{L^2(\R^3)} \lesssim H^{-40}$ for every $\theta \in \Theta_A$;
\item if $B(\beta_{P, \theta}, 2K^2) \subset \Omega_{C, \theta}$, then the $\theta$-contribution to $h'(\rho, \omega)$ is $O(H^{-40})$ uniformly in $(\rho, \omega)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Putting $M_\theta v := \F_{\rho, w}[b_{C, \theta}(\beta_{P, \theta} + \cdot)\check v]$, we have $h' = \sum_\theta J_A^{-1/2} \lambda_\theta \e{q_{P, \theta}} M_\theta v_\theta$ evaluated at $w = A\rho P_{\theta^\perp}\omega$. Since $M_\theta$ is a contraction on $H^J(\R^3)$, $dw \asymp A^2 d\sigma(\omega)$ on each chart, and the transition maps between $(\rho, w)$ and scaled spherical coordinates have uniformly bounded derivatives, we obtain
\begin{align*}
A^{-2} \sum_{\theta} \norm{v_\theta}_{H^J(\R^3)}^2 &\lesssim_J (1 + H/A^2)^{2J} S_J(A, h)^2, \\
S_J(A, h')^2 &\lesssim_J (1 + H/A^2)^{2J} A^{-2} \sum_{\theta} \norm{M_\theta v_\theta}_{H^J(\R^3)}^2,
\end{align*}
proving~\eqref{eq:d3-SJ}. When $S_J(A, h) \le H^{1/10}$, each single direction satisfies
\begin{equation}\label{eq:d3-vtheta-HJ}
\norm{v_\theta}_{H^J(\R^3)} \lesssim_J A(1 + H/A^2)^J H^{1/10} \lesssim_J H^{1/2 + J\tau + 1/10} \le H^{2/3},
\end{equation}
while $\norm{v_\theta}_{L^2(\R^3)} \lesssim \norm{h}_\infty$. For~(i), replacing $M_\theta v_\theta$ by $b_{C, \theta}(\beta_{P, \theta}) v_\theta$ incurs a $C^{j_0}$ error on the chart bounded by
\[
C K^{-1} \int_{\R^3} (1 + \abs{u})^{j_0 + 1}\abs{\check v_\theta(u)}\,du \lesssim K^{-1} \norm{v_\theta}_{H^{j_0 + 4}(\R^3)}
\]
by Cauchy--Schwarz in $\R^3$ (since $(1 + \abs{u})^{-3} \in L^2(\R^3)$). Interpolating $H^{j_0 + 4}$ between $L^2$ and $H^J$ with $\lambda = (j_0 + 4)/J$ gives $\norm{v_\theta}_{H^{j_0 + 4}} \lesssim (1 + \norm{h}_\infty) H^{2\lambda/3}$. Passing back to scaled spherical coordinates costs at most $C(1 + H/A^2)^{j_0} \lesssim H^{j_0\tau}$, and $2\lambda/3 + j_0\tau < \kappa/2$ by~\eqref{eq:d3-params}, proving~(i). For~(ii), Plancherel in $\R^3$ and~\eqref{eq:d3-vtheta-HJ} give
\[
\norm{\1_{\{\abs{u} \ge K^2\}} \check v_\theta}_{L^2(\R^3)} \le K^{-2J} \norm{(1 + \abs{u})^J \check v_\theta}_{L^2(\R^3)} \lesssim K^{-2J} \norm{v_\theta}_{H^J(\R^3)} \lesssim H^{-2\kappa J + 2/3} \ll H^{-40}.
\]
For~(iii), if $B(\beta_{P, \theta}, 2K^2) \subset \Omega_{C, \theta}$, then $\abs{b_{C, \theta}(\beta_{P, \theta} + u)} \lesssim_M K^{-M}$ for all $\abs{u} \le K^2$. Splitting the three-dimensional $L^1$ integral at $\abs{u} = K^2$ and applying Cauchy--Schwarz on each region (using $\Vol(B(0, K^2))^{1/2} \asymp K^3$ and $(\int_{\abs{u} > K^2} (1 + \abs{u})^{-2J}\,du)^{1/2} \lesssim K^{3 - 2J}$ in $\R^3$) yields
\begin{align*}
\norm{M_\theta v_\theta}_{L^\infty}
&\le \int_{\R^3} \abs{b_{C, \theta}(\beta_{P, \theta} + u)\check v_\theta(u)}\,du
\lesssim_M K^{3 - M}\norm{v_\theta}_{L^2(\R^3)} + K^{3 - 2J}\norm{v_\theta}_{H^J(\R^3)} \\
&\le (K^{3 - M} + K^{3 - 2J})\norm{v_\theta}_{H^J(\R^3)} \ll H^{-40}
\end{align*}
upon choosing $M$ sufficiently large and using~\eqref{eq:d3-vtheta-HJ} (since $3\kappa - 2\kappa J + 2/3 < -40$). Multiplying by the bounded factor $J_A^{-1/2}\lambda_\theta \e{q_{P, \theta}}$ establishes~(iii).
\end{proof}

Now suppose the parent cube contains $N_H \le H^{1 + \eta_0}$ parameters, satisfies the Frostman ball bound~\eqref{eq:Y-frostman} at all scales $1 \le h \le H$, and has separated children:
\begin{equation}\label{eq:d3-child-sep}
\abs{P - Q} \ge H^{1 - 4\gamma} \qquad \text{whenever $P, Q$ belong to different children.}
\end{equation}
For each $\theta \in \Theta_A$, tile $\R^3_u$ by cubes $q$ of side $K^2$. For each $q$, count the centers $\beta_{P, \theta}$ in $100q$ by child; if any are present, select a child of maximal count and add $10q$ to $\Omega_{C, \theta}$ for every other child $C$.

\begin{itemize}
\item \emph{Deleted direction count.} In each $100q$, pairing centers from distinct children gives a matching of size at least $(n - n_*)/2$ whose edges satisfy~\eqref{eq:d3-match-cond}. Because enlarged cubes $100q$ have bounded overlap, passing to a fixed fraction produces a true matching $\cM$ between two copies of the parent set. By Proposition~\ref{prop:d3-matching}, the total number of pairs $(P, \theta)$ with $\dist(\beta_{P, \theta}, \Omega_{C, \theta}) \le K^2$ is at most $C N_H H^{1 - c_\star}$.
\item \emph{$L^2$ orthogonality.} For child sums $g_C = \sum_{P \in C} g_P[h_P]$ with $S_J(A, h_P) \le H^{1/10}$, restricting each cube $q$ containing a center in $100q$ to its chosen child (for every other child with a center in $100q$ we have $10q\subset\Omega_{C,\theta}$, so $b_{C,\theta}=O_M(K^{-M})$ on $q$, and children without a center in $100q$ contribute only tails covered by Lemma~\ref{lem:d3-op-effect}\textup{(ii)}) and using Lemma~\ref{lem:d3-op-effect}(ii) and $\mathcal V^* \mathcal V = I$ gives, for the initial deletion sets or any further additions to them,
\begin{equation}\label{eq:d3-L2-step}
\norm{g_{\mathrm{new}}}_{2}^2 \le (1 + H^{-2}) \sum_C \norm{g_C}_{2}^2 + C H^{-10} \sum_{P} r^2.
\end{equation}
Indeed, for each parameter the errors of this restriction in all $O(A^2)$ directions together have $L^2$ norm at most $C (r/A) \cdot A \cdot H^{-40} = C r H^{-40}$; summing over $N_H \le H^{1+\eta_0}$ parameters and applying $\abs{a + b}^2 \le (1 + H^{-2})\abs{a}^2 + (1 + H^2)\abs{b}^2$ yields~\eqref{eq:d3-L2-step}.
\item \emph{$L^1$ deletion cost.} If $l_P$ counts the directions $\theta \in \Theta_A$ with $\dist(\beta_{P, \theta}, \Omega_{C, \theta}) \le K^2$ (including any further additions) and $A \le \sqrt{r}$, $B_{j_0}(A, h_P) \le C_0$, and $S_J(A, h_P) \le H^{1/10}$, then Lemmas~\ref{lem:d3-L1-cap} and~\ref{lem:d3-op-effect}(i) yield
\begin{equation}\label{eq:d3-L1-step}
\norm{\cR(g_P[h_P] - g_P[h'_P])}_{L^1(\R^3)} \lesssim_{C_0} r^2 \Bigl(H^{-\kappa/2} + \frac{l_P}{A^2}\Bigr).
\end{equation}
\end{itemize}

\subsection{Adding up the cubes}\label{subsec:d3-multiscale}

\begin{proposition}[Global $L^2$ estimate, $d=3$]\label{prop:d3-assembly}
There exist absolute constants $\sigma_0, c_0 > 0$ with the following property. Fix a compact positive interval $[a_0, b_0] \subset (0, \infty)$, an integer $k \ge 1$, and dyadic scales $X_1 \le \cdots \le X_k$ with $X_1$ sufficiently large (in terms of $a_0, b_0$), and let $J = 10^8(j_0 + 10)$ be the fixed smoothness order in~\eqref{eq:d3-params}. Let $U \ge 2$ be dyadic with $2U \le X_1^{\sigma_0}$. For each dyadic $L \ge X_k^{20}$, let $S_L \subset \R^3 \times [L, 2L)$ be a finite set satisfying $\#(S_L \cap B(x, h)) \le 2 U h$ for all $x \in \R^4$ and $1 \le h \le L$, with $S_L = \emptyset$ for all but finitely many $L$, such that the finite union $\cP = \bigcup_{L \ge X_k^{20}} S_L$ is $1$-separated in $\R^4$. Put $M_0 := \sum_{P \in \cP} r^2$. Then there exist a translate of the dyadic grid in $\R^4$ and a common subset $\cP' \subset \cP$ such that
\begin{equation}\label{eq:d3-discard}
\sum_{P \in \cP \setminus \cP'} r^2 \lesssim_k X_1^{-c_0} M_0,
\end{equation}
and such that for any $X \in \{X_1, \dots, X_k\}$ and any smooth amplitudes $h_P$ on $\cP'$ supported in $[a_0, b_0]$ in $\rho$ with $B_J(\sqrt{X}, h_P) \le 1$, there exist functions $\tilde g_P \in L^2((0, \infty) \times \Sp^2, d\rho\,d\sigma)$ satisfying
\begin{equation}\label{eq:d3-L1-diff}
\sum_{P \in \cP'} \norm{\cR(g_P[h_P] - \tilde g_P)}_{L^1(\R^3)} \lesssim_{a_0, b_0} X^{-c_0} M_0,
\end{equation}
\begin{equation}\label{eq:d3-L2-global}
\Bigl\lVert \sum_{P \in \cP'} \cR \tilde g_P \Bigr\rVert_{L^2(\R^3)}^2
= \Bigl\lVert \sum_{P \in \cP'} \tilde g_P \Bigr\rVert_{L^2(d\rho\,d\sigma)}^2
\lesssim_{a_0, b_0} M_0 + \sum_L \sum_{\ell(Q) = X} \Bigl\lVert \sum_{P \in Q \cap \cP' \cap S_L} g_P[h_P] \Bigr\rVert_{L^2(d\rho\,d\sigma)}^2.
\end{equation}
\end{proposition}

\begin{proof}
We follow~\cite[Section~10]{Lai2026Plane} with the counts of Section~\ref{sec:d3-geometry} and the deletion operator of Appendix~\ref{subsec:d3-chart}. Take $\sigma_0 := \eta_0 / 100$.

\emph{Step 1: Radius groups and random grid translation.} We may assume $\cP \ne \emptyset$, as the statement is trivial when $\cP = \emptyset$. Starting from $2^{n_0} = X_k^{20}$, set $n_{l+1} = \lceil(1 + \tau/2) n_l\rceil$ and group radii in $[2^{n_l}, 2^{n_{l+1}})$ with upper endpoint $T = 2^{n_{l+1}}$, so $T^{1-\tau} \le r < T$ inside each group. Split the groups into $b$ color classes modulo $b$, where $(1 + \tau/2)^{b-1} \ge 8$; then every strictly later group in the same class has $R \ge T^8$.

Within each nonempty group (of which there are finitely many, since $\cP$ is finite) and for each $X \in \{X_1, \dots, X_k\}$, choose nested dyadic sides $H_0 = X < H_1 < \cdots < H_m = T$ with $H_j^{1 - 2\gamma} \le H_{j-1} \le H_j^{1 - \gamma/2}$ ($m \lesssim_\gamma 1 + \log\log T$). Let $T_{\max}$ be the largest dyadic upper endpoint $T = 2^{n_{l+1}}$ among all nonempty groups across all $b$ classes, so every dyadic side $H_{j-1}$ occurring in any group and any $X \in \{X_1, \dots, X_k\}$ divides $T_{\max}$. Choose a single common shift $v \in [0, T_{\max})^4$ uniformly at random (with respect to normalized Lebesgue measure on $[0, T_{\max})^4$), inducing a uniform random translate of the dyadic grid of side $H_{j-1}$ modulo $H_{j-1}$ for every such $H_{j-1}$. Discard every parameter $P \in \cP$ lying within $H_{j-1}^{1-\gamma}$ of the boundary of a shifted cube of side $H_{j-1}$ for some $X \in \{X_1, \dots, X_k\}$ and some $1 \le j \le m$ in the group of $P$. For each $P \in \cP$, the discard probability is at most $O(k \sum_{j=1}^m H_{j-1}^{-\gamma}) = O(k X_1^{-\gamma})$, so summing over all $P \in \cP$ removes expected $r^2$-weight $O(k X_1^{-\gamma} M_0)$. Choosing a shift $v \in [0, T_{\max})^4$ achieving at most the expectation yields a single common translate of the dyadic grid in $\R^4$ and a common subset $\cP' \subset \cP$ satisfying~\eqref{eq:d3-discard} (for $c_0 \le \gamma$) and~\eqref{eq:d3-child-sep} at every step across all color classes, all nonempty groups, and all $X \in \{X_1, \dots, X_k\}$. Having fixed this common grid translate and $\cP'$, we now fix one of the $b$ color classes until the end of Step~4.

Let us verify the ball density in $\R^4$ at both the top scale $T$ and every intermediate parent scale $H \in \{H_1, \dots, H_{m-1}\}$. For the full group $\cP_T := \cP' \cap \{2^{n_l} \le r < 2^{n_{l+1}}\}$ (which lies inside $\{T^{1-\tau} \le r < T\}$), take $1 \le h \le CT$ and a single dyadic slice $L \in [\tfrac{1}{2} T^{1-\tau}, T)$ meeting the group: if $h \le L$, then $\#(S_L \cap B(x, h)) \le 2 U h$; if $h > L$, covering $B(x, h) \cap \{L \le r < 2L\}$ by $O((h/L)^3)$ balls of radius $L$ in $\R^4$ gives at most $C U L (h/L)^3 = C U (h/L)^2 h \lesssim U T^{2\tau} h$. Summing over $O(\log(2T))$ dyadic scales in the group yields
\begin{equation}\label{eq:d3-group-density}
\#(\cP_T \cap B(x, h)) \lesssim U T^{2\tau} \log(2T)\, h \le T^{\eta_0} h \qquad (1 \le h \le CT)
\end{equation}
for large $X_1$, since $\tau = 10^{-16}$ and $2U \le X_1^{\sigma_0}$. In particular, the top cube of side $T$ satisfies~\eqref{eq:Y-frostman} and contains at most $T^{1 + \eta_0}$ parameters. For any parent cube $P_{\mathrm{par}}$ below the top, of side $H = H_j$ ($1 \le j \le m - 1$), we have $H \le H_{m-1} \le T^{1 - \gamma/2} \ll T^{1-\tau}$ (as $\tau = 10^{-16} \ll \gamma/2 = 5 \cdot 10^{-10}$), so $P_{\mathrm{par}}$ intersects at most two consecutive dyadic radius slices $S_L$ with $L \ge \tfrac{1}{2} T^{1-\tau} > H$. Consequently, every radius $h \in [1, H]$ is an admissible Frostman radius ($h \le L$) for each intersecting slice, giving
\[
\#(\cP_T \cap P_{\mathrm{par}} \cap B(x, h)) \le 4 U h \le H^{\eta_0} h \qquad (1 \le h \le H)
\]
and total parent cardinality $N_H \lesssim U H \le H^{1 + \eta_0}$ (since $2U \le X_1^{\eta_0/100} \le H^{\eta_0/100}$ and $H \ge X_1$ is large). Thus every parent cube in the chain satisfies the hypotheses of Appendix~\ref{subsec:d3-chart} and Proposition~\ref{prop:d3-matching}.

\emph{Step 2: Chain iteration and uniform amplitude bounds.} Fix $X$ and apply the deletion operator of Appendix~\ref{subsec:d3-chart} sequentially along $H_1, \dots, H_m = T$, setting $A_0 := \sqrt{X}$, $A_j := H_j^{1/2}$ for $1 \le j < m$, and $A_m := T^{(1-\tau)/2}$ at the top (so $A_j \le \sqrt{r}$ always, and $A_{j+1} \ge 2 A_j$ for every $0 \le j < m$, including the top step because $A_m / A_{m-1} \ge T^{(\gamma/2 - \tau)/2} \ge 2$). Along the chain, the radial support expands by at most $\sum_{j=1}^m H_j^{-\kappa} \lesssim X^{-\kappa}$. For each $j < m$ we have $H_j / A_j^2 = 1$, so~\eqref{eq:d3-SJ} yields $S_J(A_j, h_j) \le C_J' S_J(A_{j-1}, h_{j-1})$; hence before entering any step $1 \le j \le m$ (the factor $H_m / A_m^2 = T^\tau$ occurs only after the final step), we have $S_J(A_j, h_{j-1}) \le (C_J')^{j-1} S_J(A_0, h_0) \lesssim_J (1 + \log H_j)^{C_{J, \gamma}} \le H_j^{1/10}$ since $j \lesssim_\gamma 1 + \log\log H_j$.

To verify the uniform low-derivative bound $B_{j_0}(A_j, h_j) \lesssim 1$ without losing a power of $\log T$, apply Lemma~\ref{lem:d3-op-effect}(i) at each step to write $h_j = m_j h_{j-1} + e_j$, where $0 \le m_j \le 1$, $\norm{\nabla_\omega^l m_j}_\infty \le C_l A_j^l$ ($0 \le l \le j_0$, with $C_0 = 1$), and $B_{j_0}(A_j, e_j) \le C H_j^{-\kappa/2}(1 + \norm{h_{j-1}}_\infty)$. Taking $L^\infty$ norms gives $1 + \norm{h_j}_\infty \le (1 + C H_j^{-\kappa/2})(1 + \norm{h_{j-1}}_\infty)$, so $\sum_{j=1}^m H_j^{-\kappa/2} \lesssim X^{-\kappa/2} \ll 1$ implies $\norm{h_j}_\infty \lesssim 1$ uniformly in $j$. Expanding the recurrence gives
\[
h_j = \Bigl(\prod_{i=1}^j m_i\Bigr) h_0 + \sum_{a=1}^j e_a \prod_{i=a+1}^j m_i.
\]
For every $1 \le a \le j$ and $0 \le l \le j_0$, the product rule with $0 \le m_i \le 1$ and the geometric growth $A_{i+1} \ge 2 A_i$ yield $\norm{\nabla_\omega^l \prod_{i=a}^j m_i}_\infty \lesssim_l (\sum_{i=a}^j A_i)^l \lesssim_l A_j^l$. Combining this with $B_{j_0}(A_0, h_0) \le 1$ and $B_{j_0}(A_a, e_a) \lesssim H_a^{-\kappa/2}$ ($A_0, A_a \le A_j$) yields uniformly
\[
B_{j_0}(A_j, h_j) \lesssim 1 + \sum_{a=1}^j H_a^{-\kappa/2} \lesssim 1 \qquad (1 \le j \le m),
\]
so the final summands $\tilde g_P = g_P[\tilde h_P]$ satisfy $B_{j_0}(\sqrt{r}, \tilde h_P) \le B_{j_0}(A_m, h_m) \lesssim 1$. By~\eqref{eq:d3-L1-step} and Proposition~\ref{prop:d3-matching}, the initial deletion cost in $L^1(\R^3)$ at side $H$ is at most $C(H^{-\kappa/2} + H^{-c_\star + 3\tau})\sum_{P \text{ in parent}} r^2$ (at the top, $r^2/A_m^2 \le T^{1+\tau}$ compared with $r^2 \ge T^{2-2\tau}$ costs at most $T^{3\tau}$). Summing along the chain gives $O(X^{-c_0} M_0)$.

\emph{Step 3: Further top-scale deletions for widely separated radii.} In a top cube of side $T$ with spatial center $x_0$, write small parameters as $P = (z, t)$ and put $Q = (z - x_0, t) \in B(0, CT)$. For every parameter $(Y, R)$ in all strictly later groups of the same class with $\abs{\abs{x_0 - Y} - R} \le 20T$, add the pair
\[
\omega_j := \frac{x_0 - Y}{\abs{x_0 - Y}} \in \Sp^2, \qquad s_j := R - \abs{x_0 - Y} \in \R
\]
to the list for this cube (say of length $B$). At the top step $H = T$, mark a center $\beta_{P, \theta}$ if some list entry satisfies
\begin{equation}\label{eq:d3-mark}
\abs{\theta - \omega_j} \le 10/A_m, \qquad \abs{\pi_{\omega_j} Q - s_j} \le T^{1/18}.
\end{equation}
For each cube $q$ containing a marked center, add $10q$ to $\Omega_{C, \theta}$ for all children $C$ at direction $\theta$. This preserves~\eqref{eq:d3-L2-step}. Any center within $K^2$ of an added $10q$ differs from the marked center by $O(K^2)$ in $\pi_\theta$ and $O(A_m K^2)$ in $P_{\theta^\perp}$, so Taylor's formula gives $\abs{\pi_{\omega_j}(Q - Q')} \lesssim K^2 + T/A_m^2 \lesssim T^{2\kappa} + T^\tau \ll T^{1/16}$. Hence every newly deleted pair $(P, \theta)$ satisfies~\eqref{eq:wide-contact-cond}, and Proposition~\ref{prop:d3-wide-contact} (with~\eqref{eq:d3-group-density}) bounds their count in the top cube by $C A_m^2 T^{-1/25}(N_{\mathrm{cube}} + B)$.

A fixed later sphere $(Y, R)$ intersects the $20T$-neighborhood of at most $O(R^2/T^2)$ spatial cubes of side $T$ in $\R^3$ (volume $O(R^2 T)$ divided by $T^3$). Since each deleted direction costs $O(T^2/A_m^2)$ in~\eqref{eq:d3-L1-step}, summing the extra $L^1$ cost over all top cubes of group $T$ gives at most
\[
C T^{-1/25}\Bigl(T^2 N_T + \sum_{\text{later}} R^2\Bigr) \lesssim T^{-1/25 + 2\tau} M_0.
\]
Summing over dyadic $T \ge X$ proves~\eqref{eq:d3-L1-diff}. Moreover, if every $\theta \in \Theta_{A_m}$ with $\lambda_\theta(\omega) \ne 0$ is marked for $P$, then Lemma~\ref{lem:d3-op-effect}(iii) gives
\begin{equation}\label{eq:d3-killed}
\abs{\tilde h_P(\rho, \omega)} \lesssim T^{-40} \qquad \text{for all } \rho.
\end{equation}

\emph{Step 4: Within-group and cross-group $L^2$ orthogonality.} Summing~\eqref{eq:d3-L2-step} along the chain bounds the sum of squared $L^2$ norms of top cubes by $C \sum_{\ell(Q) = X} \norm{\sum_{P \in Q \cap \cP_T} g_P[h_P]}_2^2 + C \sum_{P \in \cP_T} r^2$. At the bottom scale $X \ll T^{1-\tau}$, every cube $Q$ of side $X$ intersects at most two consecutive dyadic slices $S_L$, so Cauchy--Schwarz gives
\[
\Bigl\lVert \sum_{P \in Q \cap \cP_T} g_P[h_P] \Bigr\rVert_2^2 \le 2 \sum_L \Bigl\lVert \sum_{P \in Q \cap \cP_T \cap S_L} g_P[h_P] \Bigr\rVert_2^2.
\]
Next, because all radii in group $T$ lie in $[T^{1-\tau}, T)$ (an interval of length $< T$), each top cube of side $T$ has only $O(1)$ other top cubes in the same group whose spatial centers lie at distance $\le 20T$; their cross-terms are bounded by Cauchy--Schwarz against the diagonal sum of squared $L^2$ norms of top cubes. For two top cubes in the same group whose spatial centers are separated by $> 20T$, any pair $P = (y, r)$, $P' = (y', r')$ satisfies $D := \abs{y - y'} \gtrsim T$ and $D \ge 2\abs{r - r'}$, so the Cartesian phase gradient of $\ip{y - y'}{\xi} + (r - r')\abs{\xi}$ has length $\ge D/2$. Since $B_{j_0}(\sqrt{T}, \tilde h_P) \lesssim 1$, for every $1 \le l \le j_0$, $l$ integrations by parts give
\begin{equation}\label{eq:d3-same-group-ip}
\abs{\ip{\tilde g_P}{\tilde g_{P'}}} \lesssim_l r r' (\sqrt{T}/D)^l.
\end{equation}
For fixed $P$, there are $O(T^{1+\eta_0}(D_0/T)^3)$ candidates at dyadic distance $D \asymp D_0 \ge 10T$; taking $l = 16$ makes the row sum bounded by $C r^2$, summing all top cubes within the group.

Finally, let $P = (z, t)$ lie in group $T$ and $P' = (Y, R)$ in a strictly later group of the same class, so $R \ge T^8$. Put $D := \abs{z - Y}$ and $\Delta := \abs{R - t - D}$. We claim that when $R/2 \le D \le 2R$,
\begin{equation}\label{eq:d3-cross-ip}
\abs{\ip{\tilde g_P}{\tilde g_{P'}}} \lesssim t(1 + \Delta)^{-240}
\qquad \text{and} \qquad
\abs{\ip{\tilde g_P}{\tilde g_{P'}}} \lesssim t T^{-12}.
\end{equation}
Indeed, write $\omega_* := (z - Y)/D \in \Sp^2$ and introduce rescaled geodesic coordinates $\alpha \in \R^2$ around $\omega_*$ with $\abs{\alpha} = \sqrt{D}\angle(\omega, \omega_*)$. After removing the factor $Rt$, the phase is $\rho[R - t - D + q(\alpha)]$ with $q(\alpha) = D(1 - \cos(\abs{\alpha}/\sqrt{D}))$, and the surface measure Jacobian on $\Sp^2$ is $D^{-1}$ times a smooth bounded factor. Because $B_{j_0}(\sqrt{R}, \tilde h_{P'}) \lesssim 1$, $B_{j_0}(\sqrt{t}, \tilde h_P) \lesssim 1$, and $t \le R \asymp D$, all $\alpha$-derivatives up to order $j_0$ of both amplitudes $\tilde h_P$ and $\tilde h_{P'}$ are uniformly bounded. Using a smooth radial partition of unity in $\abs{\alpha}$ (so no boundary terms arise in integration by parts): off a fixed small cap around $\omega_*$, the Cartesian phase gradient is $\gtrsim R$, so $500$ integrations by parts give $O(Rt R^{-250})$. On the cap, $\abs{\nabla_\alpha q(\alpha)} \asymp \abs{\alpha}$ and $0 \le q(\alpha) \le \abs{\alpha}^2/2$; integrating by parts $l$ times in the radial $\alpha$-direction on the smooth exterior piece supported in $\abs{\alpha} \ge a \ge 1$ (with radial transition at scale $a$) yields $O_l(a^{2 - l})$ (the extra factor of $a$ from the 2D polar measure $\abs{\alpha}\,d\abs{\alpha}$). For bounded $0 \le \Delta \le 16$, splitting smoothly at $\abs{\alpha} \asymp 1$ (integrating directly on $\abs{\alpha} \le 2$ and applying the exterior estimate at $a = 1$ with $l = 4$) gives $O(t)$. For $\Delta > 16$, splitting smoothly at $\abs{\alpha} \asymp \sqrt{\Delta}$ (integrating $243$ times in $\rho$ on the inner cutoff supported in $\abs{\alpha} \le \sqrt{\Delta}/2$, and $486$ times in $\alpha$ on the outer cutoff supported in $\abs{\alpha} \ge \sqrt{\Delta}/4$) and restoring $Rt/D \asymp t$ proves the first bound of~\eqref{eq:d3-cross-ip}.

For the second bound of~\eqref{eq:d3-cross-ip}, we may assume $\Delta \le T^{1/20}$, which forces $\abs{D - R} \le 2T$ so that $(Y, R)$ appears in the list of the top cube of $P$ with $\abs{\omega_* - \omega_j} \lesssim T/R$ and $\abs{\pi_{\omega_j} Q - s_j} \le T^{1/20} + C T^2/R \le T^{1/18}$. Splitting smoothly at $\abs{\alpha} \asymp T$: on the inner cutoff supported in $\abs{\alpha} \le 2T$, we have $\abs{\omega - \omega_j} \le 2T/\sqrt{D} + C T/R < 1/A_m$ (as $D \ge R/2 \ge T^8/2$), so every $\theta$ with $\lambda_\theta(\omega) \ne 0$ is marked for $P$ and~\eqref{eq:d3-killed} applies, contributing $O(t T^2 \cdot T^{-40})$; on the outer cutoff supported in $\abs{\alpha} \ge T$, $16$ integrations by parts in $\alpha$ contribute $O(t T^{2 - 16}) = O(t T^{-14})$, proving~\eqref{eq:d3-cross-ip}.

Fix $(Y, R)$ and sum $\abs{\ip{\tilde g_P}{\tilde g_{P'}}}$ over all $P$ in group $T$, using~\eqref{eq:d3-group-density} ($\le C T^{1 + 1/100}$ points per spatial cube of side $T$):
\begin{itemize}
\item On $\abs{D - R} \le 4T$, there are $O(R^2/T^2)$ cubes, contributing $O((R^2/T^2) T^{1 + 1/100} \cdot T \cdot T^{-12}) = O(R^2 T^{-11.99})$.
\item On $R/2 \le D \le 2R$ and $W \le \abs{D - R} < 2W$ ($W \ge 4T$ dyadic), there are $O(R^2 W/T^3)$ cubes, contributing $O((R^2 W/T^3) T^{1 + 1/100} \cdot T \cdot W^{-240}) = O(R^2 T^{-0.99} W^{-239})$.
\item On $D < R/2$ or $D > 2R$ with $R + D \asymp W \gtrsim R$, there are $O((W/T)^3)$ cubes, and since $t \ll R$ the Cartesian frequency phase satisfies $\abs{\nabla_\xi(\ip{z - Y}{\xi} - (R - t)\abs{\xi})} \ge \abs{D - (R - t)} \gtrsim R + D \asymp W$; integrating by parts $20$ times in $\xi$ (using $B_{j_0}(\sqrt{R}, \tilde h_{P'}), B_{j_0}(\sqrt{t}, \tilde h_P) \lesssim 1$) gives $\abs{\ip{\tilde g_P}{\tilde g_{P'}}} \lesssim R t (\sqrt{R}/W)^{20}$, contributing $O((W/T)^3 T^{1 + 1/100} R T (\sqrt{R}/W)^{20}) = O(R^2 T^{-0.99} R^9 W^{-17})$.
\end{itemize}
Summing over dyadic $W$ and using $R \ge T^8$ gives $\sum_{P \in \text{group } T} \abs{\ip{\tilde g_P}{\tilde g_{P'}}} \lesssim R^2 T^{-2}$. Summing over $T$ and over $(Y, R)$ bounds all cross-group interactions in the class by $C M_0$. Summing over the $b$ classes by Cauchy--Schwarz completes the proof of~\eqref{eq:d3-L2-global}.
\end{proof}

\subsection{End of the proof for $d=3$}\label{subsec:d3-finish}

\begin{proof}[Proof of Proposition~\ref{prop:dist-est} for $d = 3$]
Let $0 < \delta < 1$, $\lambda \ge (2U)^{2/3}$, $E := \lambda^{1/2}$, and let $V$ be the least dyadic integer $\ge \lambda^{3/2}$ (so $2U \le \lambda^{3/2} \le V < 2\lambda^{3/2}$ and $E \le V^{1/3} \le V^4$). Put $\epsilon := \delta/4$ in Proposition~\ref{prop:local-iter}. In $d = 3$ ($p_c = 3/2$, $q_c = 3$), the iteration of Proposition~\ref{prop:local-iter} has $m_k^* = E^{-(1 - (2/3)^k)}$; fix $k$ large enough that $(2/3)^k < \delta/4$, so $m_k^* \le V^{\delta/4} E^{-1}$. Choose $B$ in Proposition~\ref{prop:local-iter} so large (also in terms of $a_0, b_0$) that $2U \le V \le X_1^{\sigma_0}$, $X_1^{-c_0} \le V^{-10}$, and $X_1 \ge 2^{2B}$ exceeds the threshold of Proposition~\ref{prop:d3-assembly} (with $\sigma_0, c_0$ from Proposition~\ref{prop:d3-assembly}), and set $L_0 = V^{B_0}$ with $B_0$ large enough that $L_0 \ge X_k^{20}$, $L_0 \ge 100 Z_k$, and $(D_k + Z_k)^{24}/L_0 \le V^{-10}$.

For $L < L_0$, Lemma~\ref{lem:single-scale} and H\"older's inequality over the $O_{B_0}(\log(2V))$ scales bound
\[
\Bigl\lVert \sum_{L < L_0} \sum_{P \in S_L} a_P F_P^\chi \Bigr\rVert_{3/2}^{3/2} \lesssim_\delta V^\delta M
\]
($M = \sum_L L^2 \# S_L$). For $L \ge L_0$, partition the dyadic scales into the two parity classes $\mathcal{L}_{\mathrm{even}} := \{2^{2m} \ge L_0\}$ and $\mathcal{L}_{\mathrm{odd}} := \{2^{2m+1} \ge L_0\}$. Within each parity class $\iota \in \{\mathrm{even}, \mathrm{odd}\}$, any two distinct scales $L < L'$ satisfy $L' \ge 4L$, so distinct slices are separated in the radius coordinate by at least $4L - 2L = 2L \ge 2 > 1$; since each slice $S_L$ is $1$-separated, the union $\cP^{(\iota)} := \bigcup_{L \in \mathcal{L}_\iota} S_L$ is globally $1$-separated in $\R^4$. We treat each parity class $\iota \in \{\mathrm{even}, \mathrm{odd}\}$ separately and combine the resulting $L^1$ and $L^2$ bounds by the triangle inequality and Cauchy--Schwarz.

Fix $\iota \in \{\mathrm{even}, \mathrm{odd}\}$ and apply Proposition~\ref{prop:d3-assembly} to $\cP^{(\iota)}$ to obtain a translated grid and a subset $\cP' \subset \cP^{(\iota)}$; by~\eqref{eq:d3-discard} and $\norm{F_P^\chi}_1 \lesssim r^2$, the discarded parameters have $L^1$ norm at most $C V^{-10} M$.

On each retained slice $S_L \cap \cP'$ ($L \in \mathcal{L}_\iota$), apply Proposition~\ref{prop:local-iter} (with $\epsilon = \delta/4$ and the same translated grid) using $X_i = D_i^2$, $\phi = \check\chi$, and normalized coefficients
\[
\alpha_P := a_P \frac{r}{2L} \qquad (\abs{\alpha_P} \le 1),
\]
producing $1 = b_k + \sum_{i=1}^k (b_{i-1} - b_i)$ with $B_J(D_i, h_{P, i}) \lesssim_{J, k, \chi} 1$ for $h_{P, i} := a_P \chi(\rho)(b_{i-1} - b_i)(P, \omega)$ (rescaling by a fixed constant $C_{J, k, \chi}^{-1}$ by homogeneity when invoking Proposition~\ref{prop:d3-assembly}). Because $2L \alpha_P = r a_P$, Plancherel in the radial variable gives for every cube $Q$ of side $X_i = D_i^2$:
\[
\Bigl\lVert \sum_{P \in Q \cap \cP' \cap S_L} g_P[h_{P, i}] \Bigr\rVert_2^2 = 4 L^2 \norm{H_Q(\phi, b_{i-1} - b_i)}_2^2.
\]
Summing over $Q$ and $L \in \mathcal{L}_\iota$ via Proposition~\ref{prop:local-iter} and applying Proposition~\ref{prop:d3-assembly} splits
\[
\sum_{i=1}^k \sum_{P \in \cP'} \cR g_P[h_{P, i}]
\]
into an $L^2$ part $G_2^{(\iota)}$ with $\norm{G_2^{(\iota)}}_2^2 \lesssim_\delta V^{\delta/2} l(V)^{C_k} E M$ and an $L^1$ error of norm at most $C_\delta X_1^{-c_0} M \le C_\delta V^{-10} M$.

Finally, for the retained part $G_1^{(\iota)} := \sum_{L \in \mathcal{L}_\iota} \sum_{P \in \cP' \cap S_L} a_P F_P^\chi[b_k(P, \cdot)]$, fix a cube $Q$ of side $Z_k$ at scale $L$ with spatial center $y_0$. By~\eqref{eq:d3-common-origin}, on $x = y_0 + s\nu$ ($L/2 \le s \le 4L$) the main term is $c_+ (2L/s) H_Q(\phi, b_k)(\nu, s + \ip{y_0}{\nu} )$, whose $L^1(s^2 ds\,d\sigma(\nu))$ norm is bounded by $C L^2 \norm{H_Q(\phi, b_k)}_1$, while the error integrates to at most $C L(D_k + Z_k)^{24} \le C V^{-10} L^2$ per parameter. Summing over $Q$ and $L \in \mathcal{L}_\iota$ via Proposition~\ref{prop:local-iter} yields $\norm{G_1^{(\iota)}}_1 \lesssim_\delta V^{\delta/2} l(V)^{C_k} E^{-1} M$.

Summing over $\iota \in \{\mathrm{even}, \mathrm{odd}\}$ and applying Chebyshev's inequality to the $L < L_0$ piece (in $L^{3/2}$), to $G_1^{(\mathrm{even})} + G_1^{(\mathrm{odd})}$ and the $L^1$ errors (in $L^1$, where $\lambda^{-1} E^{-1} = \lambda^{-3/2}$), and to $G_2^{(\mathrm{even})} + G_2^{(\mathrm{odd})}$ (in $L^2$, where $\lambda^{-2} E = \lambda^{-3/2}$), and absorbing $V^{\delta/2} l(V)^{C_k} \lesssim_\delta V^\delta \lesssim \lambda^{p_c \delta}$, gives
\[
\bigl\lvert \{x \in \R^3 : \abs{G(x)} \ge \lambda\} \bigr\rvert \lesssim_{\delta, \chi} \lambda^{-p_c(1 - \delta)} M,
\]
which proves Proposition~\ref{prop:dist-est} for $d = 3$.
\end{proof}

\section{Continuous families of spheres and waves}\label{sec:continuous}

In this appendix we complete the proofs of Theorems~\ref{thm:sph} and~\ref{thm:ls}, starting from the inequality for $F_P^\chi$ in Theorem~\ref{thm:sph}(i).

\subsection{From half-waves to spheres}\label{subsec:atoms-to-spheres}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sph}\textup{(i)}]
Following the Fourier-series reduction of \cite[\S 12.1]{Lai2026Plane}, fix $d \ge 3$, $1 < p < p_c$, and a radial cutoff $\chi \in C_c^\infty((0, \infty))$. Let $0 < a < b < \infty$ be such that $\supp\chi \subset (a, b)$, and pick a real-valued smooth cutoff $\chi_0 \in C_c^\infty((a/2, 2b))$ equal to $1$ on $\supp\chi$, together with a real-valued smooth cutoff $\chi_1 \in C_c^\infty((a/4, 4b))$ equal to $1$ on $\supp\chi_0$. Put $M := 4b$.

By the stationary-phase expansion of $\widehat{\sigma_r}$ (Lemma~\ref{lem:sigma-expansion}), for every $r \ge 1$ and $\rho\omega \in \R^d$ with $\rho \in (a/2, 2b)$ we have
\[
\chi(\rho)\,\widehat{\sigma_r}(\rho\omega) = \sum_{\pm} (r/\rho)^{(d-1)/2} \chi(\rho) b_\pm(r\rho)\, e(\pm r\rho),
\]
where $|\partial_v^j b_\pm(v)| \lesssim_j (1 + v)^{-j}$ for all $v \ge a/2$ and $j \ge 0$. By the Leibniz rule, for each $j \ge 0$,
\[
\sup_{r \ge 1} \sup_{\rho \in (a/2, 2b)} \big|\partial_\rho^j \big(\chi(\rho) b_\pm(r\rho)\big)\big| \lesssim_j \sum_{m=0}^j r^m (1 + r\rho)^{-m} \lesssim_j 1.
\]
Expanding $\rho \mapsto \chi(\rho) b_\pm(r\rho)$ as a Fourier series on the interval $[0, M]$ containing $\supp\chi$ in its interior yields
\[
\chi(\rho) b_\pm(r\rho) = \sum_{l \in \Z} d_{\pm, l}(r)\, e(l\rho / M) \qquad (\rho \in (a/2, 2b)),
\]
where repeated integration by parts gives
\begin{equation}\label{eq:fourier-coeff-decay}
\sup_{r \ge 1} |d_{\pm, l}(r)| \lesssim_N (1 + |l|)^{-N} \qquad \text{for every } N \ge 1.
\end{equation}

For any finite $1$-separated set $\cP \subset \R^d \times [1, \infty)$ and coefficients $\{c_P\}_{P \in \cP}$, we have
\[
\widehat{K_P^\chi}(\rho\omega) = \chi(\rho) \widehat{\sigma_r}(\rho\omega)\, e(-\rho \ip{y}{\omega}),
\]
and therefore
\[
\sum_{P \in \cP} c_P K_P^\chi = \sum_{l \in \Z} \Big( T_{m_l} G_l^- + T_{m_l} G_l^+ \Big),
\]
where $T_{m_l}$ is the radial Fourier multiplier with symbol $m_l(\xi) := \chi_1(|\xi|) e(l|\xi|/M)$,
\[
G_l^- := \sum_{P \in \cP} c_P d_{-, l}(r) F_P^{\chi_0},
\qquad
\widehat{G_l^+}(\rho\omega) := \sum_{P \in \cP} c_P d_{+, l}(r) (r/\rho)^{(d-1)/2} \chi_0(\rho)\, e(\rho r - \rho \ip{y}{\omega}).
\]
Because $\chi_1$ is smooth and compactly supported away from the origin, $|\partial_\xi^\alpha m_l(\xi)| \lesssim_{|\alpha|} (1 + |l|)^{|\alpha|}$ for all multi-indices $\alpha$; integrating by parts $d + 1$ times in $\xi$ shows that the convolution kernel of $T_{m_l}$ satisfies
\[
\|\F^{-1}[m_l]\|_{L^1(\R^d)} \lesssim (1 + |l|)^{d+1},
\]
so $\|T_{m_l}\|_{L^p \to L^p} \lesssim (1 + |l|)^{d+1}$ by Young's inequality.

For $G_l^-$, the discrete half-wave estimate \eqref{eq:discrete-sph} applied with cutoff $\chi_0$ and coefficients $c_P d_{-, l}(r)$ immediately gives
\[
\|G_l^-\|_{L^p(\R^d)} \lesssim \sup_{r \ge 1} |d_{-, l}(r)| \Big(\sum_{P \in \cP} r^{d-1} |c_P|^p\Big)^{1/p}.
\]
For $G_l^+$, taking complex conjugates and changing variables $\xi \mapsto -\xi$ (i.e., $\omega \mapsto -\omega$) in the inverse Fourier transform shows that, because $\chi_0$ is real-valued,
\[
\widehat{\overline{G_l^+}}(\rho\omega) = \overline{\widehat{G_l^+}(-\rho\omega)} = \sum_{P \in \cP} \overline{c_P d_{+, l}(r)}\, (r/\rho)^{(d-1)/2} \chi_0(\rho)\, e(-\rho(r + \ip{y}{\omega})) = \sum_{P \in \cP} \overline{c_P d_{+, l}(r)}\, \widehat{F_P^{\chi_0}}(\rho\omega).
\]
Hence $\|G_l^+\|_{L^p(\R^d)} = \|\overline{G_l^+}\|_{L^p(\R^d)} \lesssim \sup_{r \ge 1} |d_{+, l}(r)| (\sum_{P \in \cP} r^{d-1} |c_P|^p)^{1/p}$ by \eqref{eq:discrete-sph} as well. Choosing $N = d + 3$ in \eqref{eq:fourier-coeff-decay} and summing over $l \in \Z$ by Minkowski's inequality gives
\[
\Big\|\sum_{P \in \cP} c_P K_P^\chi\Big\|_{L^p(\R^d)} \lesssim \sum_{l \in \Z} (1 + |l|)^{d+1} (1 + |l|)^{-(d+3)} \Big(\sum_{P \in \cP} r^{d-1} |c_P|^p\Big)^{1/p} \lesssim \Big(\sum_{P \in \cP} r^{d-1} |c_P|^p\Big)^{1/p}.
\]
This completes the proof of Theorem~\ref{thm:sph}\textup{(i)}.
\end{proof}

\subsection{Integrals over all centers and radii}\label{subsec:hns-problem10}

We prove the continuous form for one frequency annulus, and then Theorem~\ref{thm:sph}(ii).

\begin{proof}[Proof of Corollary~\ref{cor:cont-annular}]
By density it suffices to take $h$ bounded and compactly supported on $\R^d \times (0, \infty)$. Split the radial integral into $r \ge 1$ and $0 < r < 1$.

For $r \ge 1$, write $y = m + u$ and $r = n + v$ with $m \in \Z^d$, $n \in \Z_{\ge 1}$, $u \in [0, 1)^d$, and $v \in [0, 1)$. For each fixed $(u, v) \in [0, 1)^d \times [0, 1)$, the parameter set $\{(m + u, n + v) : m \in \Z^d,\ n \ge 1\}$ is $1$-separated in $\R^d \times [1, \infty)$. Applying Minkowski's integral inequality in $(u, v)$, H\"older's inequality on the unit cube $[0, 1)^{d+1}$, and Theorem~\ref{thm:sph}\textup{(i)} (for either $K_{(m+u,n+v)}^\chi$ or $F_{(m+u,n+v)}^\chi$) yields both \eqref{eq:cont-annular-FP} and the $r \ge 1$ part of \eqref{eq:cont-annular}:
\begin{align*}
\Big\|\int_1^\infty (\check\chi * \sigma_r * h(\cdot, r))\,dr\Big\|_p^p
&\le \int_{[0, 1)^{d+1}} \Big\|\sum_{m \in \Z^d} \sum_{n \ge 1} h(m + u, n + v) K_{(m+u, n+v)}^\chi\Big\|_p^p\,du\,dv \\
&\lesssim \int_{[0, 1)^{d+1}} \sum_{m \in \Z^d} \sum_{n \ge 1} (n + v)^{d-1} |h(m + u, n + v)|^p\,du\,dv \\
&= \int_1^\infty \int_{\R^d} |h(y, r)|^p\,dy\,r^{d-1}\,dr.
\end{align*}

For $0 < r < 1$, Minkowski's inequality and Young's inequality with $\|\check\chi * \sigma_r\|_1 \le \|\check\chi\|_1 \sigma_r(\R^d) \lesssim r^{d-1}$ give
\begin{align*}
\Big\|\int_0^1 (\check\chi * \sigma_r * h(\cdot, r))\,dr\Big\|_p
&\lesssim \int_0^1 \|h(\cdot, r)\|_{L^p(\R^d)}\, r^{d-1}\,dr \\
&\le \Big(\int_0^1 r^{d-1}\,dr\Big)^{1/p'} \Big(\int_0^1 \int_{\R^d} |h(y, r)|^p\,dy\,r^{d-1}\,dr\Big)^{1/p}
\end{align*}
by H\"older's inequality in $r \in (0, 1)$. Combining both ranges proves \eqref{eq:cont-annular}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sph}\textup{(ii)}]
Let $\psi \in \cS(\R^d)$ satisfy $\partial^\alpha \widehat\psi(0) = 0$ for all $|\alpha| < d + 2$. Choose a smooth radial partition $\eta \in C_c^\infty(\{1/2 < |\xi| < 2\})$ with $\sum_{k \in \Z} \eta(2^{-k}\xi) = 1$ ($\xi \neq 0$), and pick a fixed smooth radial cutoff $\chi \in C_c^\infty((1/4, 4))$ equal to $1$ on $[1/2, 2]$. For $\lambda = 2^k$ ($k \in \Z$), set $\chi_\lambda(\xi) := \chi(|\xi|/\lambda)$ and let $M_\lambda$ be the Fourier multiplier with symbol $m_\lambda(\xi) := \eta(\xi/\lambda)\widehat\psi(\xi)$.

For smooth compactly supported $h$, Fourier inversion gives $\psi * \sigma_r * h(\cdot, r) = \sum_{k \in \Z} M_{2^k} (\check\chi_{2^k} * \sigma_r * h(\cdot, r))$. Notice that in every dimension $d \ge 3$,
\[
(\check\chi_\lambda * \sigma_r)(x) = \int_{\Sp^{d-1}} \lambda^d \check\chi(\lambda(x - r\omega)) r^{d-1}\,d\sigma(\omega) = \lambda\, (\check\chi * \sigma_{\lambda r})(\lambda x).
\]
Changing variables $u = \lambda y$ and $\rho = \lambda r$ ($dy\,dr = \lambda^{-(d+1)} du\,d\rho$) gives
\[
\int_0^\infty (\check\chi_\lambda * \sigma_r * h(\cdot, r))(x)\,dr = \lambda^{-d} \int_0^\infty (\check\chi * \sigma_\rho * \tilde h_\lambda(\cdot, \rho))(\lambda x)\,d\rho,
\]
where $\tilde h_\lambda(u, \rho) := h(\lambda^{-1} u, \lambda^{-1} \rho)$. Dilation in $x$ contributes $\lambda^{-d/p}$ to the $L^p(\R^d)$ norm, while rescaling the $L^p(du\,\rho^{d-1}\,d\rho)$ norm gives $\|\tilde h_\lambda\|_{L^p(du\,\rho^{d-1}\,d\rho)} = \lambda^{2d/p} \|h\|_{L^p(dy\,r^{d-1}\,dr)}$. Applying Corollary~\ref{cor:cont-annular} with the fixed profile $\chi$, we obtain
\[
\Big\|\int_0^\infty (\check\chi_\lambda * \sigma_r * h(\cdot, r))\,dr\Big\|_{L^p(\R^d)} \lesssim \lambda^{-d + d/p} \|h\|_{L^p(dy\,r^{d-1}\,dr)}.
\]

On the other hand, the dilated symbol $\zeta \mapsto m_\lambda(\lambda\zeta) = \eta(\zeta)\widehat\psi(\lambda\zeta)$ is supported in $\{1/2 \le |\zeta| \le 2\}$. For $\lambda \le 1$, Taylor's theorem at the origin using $\partial^\alpha \widehat\psi(0) = 0$ for all $|\alpha| \le d+1$ gives $\|\eta(\cdot)\widehat\psi(\lambda\cdot)\|_{C^{d+1}} \lesssim \lambda^{d+2}$; for $\lambda > 1$, rapid decay of $\widehat\psi \in \cS(\R^d)$ gives $\|\eta(\cdot)\widehat\psi(\lambda\cdot)\|_{C^{d+1}} \lesssim \lambda^{-(d+2)}$. Integrating by parts $d+1$ times in $\zeta$ shows that the scale-invariant $L^1$ norm of the multiplier kernel satisfies
\[
\|M_\lambda\|_{L^p \to L^p} \le \|\F^{-1}[m_\lambda]\|_{L^1(\R^d)} \lesssim \min(\lambda^{d+2}, \lambda^{-(d+2)}).
\]
Combining both bounds and summing over $\lambda = 2^k$ ($k \in \Z$), we obtain
\begin{align*}
\Big\|\int_0^\infty (\psi * \sigma_r * h(\cdot, r))\,dr\Big\|_{L^p(\R^d)}
&\lesssim \sum_{k \in \Z} \min(2^{k(d+2)}, 2^{-k(d+2)})\, 2^{k(-d + d/p)} \|h\|_{L^p(dy\,r^{d-1}\,dr)} \\
&\lesssim \|h\|_{L^p(dy\,r^{d-1}\,dr)},
\end{align*}
since for $k \le 0$ the exponent is $2 + d/p > 0$ and for $k > 0$ it is $-2d - 2 + d/p < 0$. Density extends \eqref{eq:thm-sph-cont} to all $h \in L^p(dy\,r^{d-1}\,dr)$.
\end{proof}

\subsection{Singular measures of centers}\label{subsec:graphs}

For a locally finite complex Borel measure $\mu$ on $\R^d$ let
\[
\|\mu\|_{\cM_p} := \Big(\sum_{\nu \in \Z^d} |\mu|(\nu + [0,1)^d)^p\Big)^{1/p}.
\]

\begin{proposition}[Lai]\label{prop:graphs}
Let $d \ge 3$ and $1 < p < \frac{2d}{d+1}$. For every radial $K \in L^p(\R^d)$ with $\supp \widehat{K} \subset \{a \le |\xi| \le b\}$ $(0 < a < b < \infty)$ and every locally finite complex Borel measure $\mu$ with $\|\mu\|_{\cM_p} < \infty$ \textup{(}understood via bounded extension from compactly supported data, or equivalently by pointwise absolute convergence\textup{)},
\[
\|K * \mu\|_{L^p(\R^d)} \lesssim_{d,p,a,b} \|K\|_{L^p(\R^d)} \|\mu\|_{\cM_p}.
\]
In particular, for every measurable function $\Gamma : \R^{d-1} \to \R$ and every $g \in L^p(\R^{d-1})$,
\[
\Big\|\int_{\R^{d-1}} K(\cdot - (u, \Gamma(u))) g(u)\,du\Big\|_{L^p(\R^d)} \lesssim_{d,p,a,b} \|K\|_{L^p(\R^d)} \|g\|_{L^p(\R^{d-1})}.
\]
\end{proposition}

This is \cite[Theorem~3.1]{Lai2026Annulus}. We give another proof, from Theorem~\ref{thm:sph}\textup{(i)}. As in \cite[\S 3.2]{Lai2026Annulus} and \cite[Corollary~12.2]{Lai2026Plane}, we choose a random point in each unit cell.

\begin{proof}
Choose a radial $\chi \in C_c^\infty((0, \infty))$ equal to $1$ on $[a, b]$. By density and completion from compactly supported radial $H(x) = H_0(|x|)$ and compactly supported measures $\mu$ (using $P_\chi K = K$), it suffices to show
\begin{equation}\label{eq:measure-conv-goal}
\|P_\chi(H * \mu)\|_{L^p(\R^d)} \lesssim_{d,p,\chi} \|H\|_{L^p(\R^d)} \|\mu\|_{\cM_p}.
\end{equation}
For $\nu \in \Z^d$, write $Q_\nu := \nu + [0, 1)^d$ and $d_\nu := |\mu|(Q_\nu)$. Split $H = H \1_{|x| < 1} + H \1_{|x| \ge 1}$.

For the inner part $|x| < 1$, H\"older's inequality gives $\|H \1_{|x| < 1}\|_1 \lesssim \|H\|_p$. Moreover, for $x \in Q_\lambda$, the Schwartz bound $|\check\chi(x - y)| \lesssim (1 + |\lambda - \nu|)^{-(d+1)}$ ($y \in Q_\nu$) gives
\[
|(\check\chi * \mu)(x)| \lesssim \sum_{\nu \in \Z^d} (1 + |\lambda - \nu|)^{-(d+1)} d_\nu,
\]
so discrete Young's inequality yields $\|\check\chi * \mu\|_p \lesssim \|\mu\|_{\cM_p}$, and Young's inequality gives $\|P_\chi((H\1_{|x|<1}) * \mu)\|_p \le \|H\1_{|x|<1}\|_1 \|\check\chi * \mu\|_p \lesssim \|H\|_p \|\mu\|_{\cM_p}$.

For the outer part $|x| \ge 1$, polar coordinates write
\[
P_\chi((H \1_{|x| \ge 1}) * \mu)(x) = \int_1^\infty \int_{\R^d} H_0(r) K_{(y, r)}^\chi(x)\,d\mu(y)\,dr.
\]
Write $d\mu = \alpha\,d|\mu|$ with $|\alpha| = 1$ $|\mu|$-a.e. For each $\nu \in \Z^d$ with $d_\nu > 0$, let $Y_\nu$ be an independent random point in $Q_\nu$ distributed according to the probability measure $d_\nu^{-1} |\mu||_{Q_\nu}$. Writing $r = n + v$ with $n \in \Z_{\ge 1}$ and $v \in [0, 1)$, we express the outer part as the expectation
\[
P_\chi((H \1_{|x| \ge 1}) * \mu)(x) = \int_0^1 \mathbb{E}\!\left[\sum_{\nu : d_\nu > 0} \sum_{n \ge 1} d_\nu \alpha(Y_\nu) H_0(n + v) K_{(Y_\nu, n+v)}^\chi(x)\right] dv.
\]
Partition $\Z^d$ into $2^d$ residue classes modulo $2$ in each coordinate. Within each residue class, distinct cubes $Q_\nu, Q_{\nu'}$ are at distance at least $1$, so for every realization of $\{Y_\nu\}$ and every $v \in [0, 1)$, the parameter set $\{(Y_\nu, n+v)\}$ is $1$-separated in $\R^d \times [1, \infty)$. Applying Minkowski's inequality, Jensen's inequality in $(v, \mathbb{E})$, and the smoothed-sphere case of Theorem~\ref{thm:sph}\textup{(i)} to each of the $2^d$ classes yields
\begin{align*}
\|P_\chi((H\1_{|x| \ge 1}) * \mu)\|_p^p
&\lesssim \int_0^1 \sum_{\nu : d_\nu > 0} \sum_{n \ge 1} (n + v)^{d-1} d_\nu^p |H_0(n + v)|^p\,dv \\
&= \Big(\sum_{\nu \in \Z^d} d_\nu^p\Big) \int_1^\infty |H_0(r)|^p r^{d-1}\,dr \lesssim \|\mu\|_{\cM_p}^p \|H\|_p^p,
\end{align*}
proving \eqref{eq:measure-conv-goal}.

Finally, given any measurable hypersurface graph $\Gamma : \R^{d-1} \to \R$ and $g \in L^p(\R^{d-1})$, let $\mu$ be the pushforward of $g(u)\,du$ under $u \mapsto (u, \Gamma(u))$. For each $\nu = (\nu', \nu_d) \in \Z^{d-1} \times \Z$, the preimages $E_\nu := \{u \in \nu' + [0, 1)^{d-1} : \Gamma(u) \in [\nu_d, \nu_d + 1)\}$ are measurable, pairwise disjoint, and satisfy $|E_\nu| \le 1$. By H\"older's inequality on each $E_\nu$,
\[
\|\mu\|_{\cM_p}^p = \sum_{\nu \in \Z^d} \Big(\int_{E_\nu} |g(u)|\,du\Big)^p \le \sum_{\nu \in \Z^d} |E_\nu|^{p-1} \int_{E_\nu} |g(u)|^p\,du \le \int_{\R^{d-1}} |g(u)|^p\,du = \|g\|_{L^p(\R^{d-1})}^p.
\]
Substituting this into \eqref{eq:measure-conv-goal} yields the hypersurface-graph estimate (with the integral defined by density from compactly supported $g \in L^p(\R^{d-1})$).
\end{proof}

\subsection{The weighted estimate for all times}\label{subsec:global-weighted-ls}

For $d=2$ this argument is due to Lai \cite[p.~3]{Lai2026Plane}.

\begin{proof}[Proof of Theorem~\ref{thm:ls}\textup{(ii)}]
Let $d \ge 3$, $\frac{2d}{d-1} < q < \infty$, and $p := q' \in (1, \frac{2d}{d+1})$. Fix $\chi \in C_c^\infty(\R^d \setminus \{0\})$. Pick a radial cutoff $\chi_0 \in C_c^\infty((0, \infty))$ equal to $1$ on $\{|\xi| : \xi \in \supp\chi\}$, and set $\tilde\chi_0(\rho) := \rho^{(d-1)/2} \chi_0(\rho) \in C_c^\infty((0, \infty))$. For any $P = (y, r) \in \R^d \times [1, \infty)$ and $f \in \cS(\R^d)$, Parseval's identity gives
\begin{align*}
\ip{F_P^{\tilde\chi_0}}{P_\chi f}
&= \int_{\R^d} r^{(d-1)/2} \chi_0(|\xi|) e(-r|\xi| - \ip{y}{\xi})\, \overline{\chi(\xi)\widehat{f}(\xi)}\,d\xi \\
&= r^{(d-1)/2}\, \overline{\big(e^{ir|D|} P_\chi f\big)(y)},
\end{align*}
since $\chi_0(|\xi|)\chi(\xi) = \chi(\xi)$ and $\chi_0$ is real-valued.

Fix any shift $(u, v) \in [0, 1)^d \times [0, 1)$ and let $\cP_{u, v} := \{(m + u, n + v) : m \in \Z^d,\ n \in \Z_{\ge 1}\}$, which is $1$-separated in $\R^d \times [1, \infty)$. Dualizing the discrete inequality \eqref{eq:discrete-sph} for $\cP_{u, v}$ with profile $\tilde\chi_0$ (by monotone convergence from finite truncations, using $r^{-(d-1)(q-1)} = (r^{(d-1)/p})^{-q}$ as the dual weight of $r^{d-1} |c_P|^p$ on $\ell^p$, where $(q-1)/q = 1/p$) gives
\[
\sum_{P = (y, r) \in \cP_{u, v}} r^{-(d-1)(q-1)} |\ip{F_P^{\tilde\chi_0}}{P_\chi f}|^q \lesssim_{d,q,\chi} \|P_\chi f\|_{L^q(\R^d)}^q \lesssim \|f\|_{L^q(\R^d)}^q,
\]
uniformly in $(u, v) \in [0, 1)^{d+1}$. Substituting $|\ip{F_P^{\tilde\chi_0}}{P_\chi f}|^q = r^{q(d-1)/2} |e^{ir|D|} P_\chi f(y)|^q$ and using
\[
-(d-1)(q-1) + \frac{q(d-1)}{2} = (d-1)\Big(1 - \frac{q}{2}\Big),
\]
we integrate over $(u, v) \in [0, 1)^d \times [0, 1)$ to obtain
\[
\int_1^\infty \int_{\R^d} |e^{ir|D|} P_\chi f(y)|^q \, dy \, r^{(d-1)(1 - q/2)} \, dr \lesssim_{d,q,\chi} \|f\|_{L^q(\R^d)}^q,
\]
establishing \eqref{eq:global-weighted-ls}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:ls-single}}\label{subsec:ls-appendix}

\begin{proof}[Proof of Lemma~\ref{lem:ls-single}]
Put $\chi(\rho) := \rho^{(d-1)/2} \eta^\circ(\rho) \in C_c^\infty((0, \infty))$. By \eqref{eq:FP-def}, for any $(y, r) \in \R^d \times [1, \infty)$ and $\zeta = \rho\omega \in \R^d$ ($\rho > 0$, $\omega \in \Sp^{d-1}$) we have
\[
\eta^\circ(\rho)\, \e{-\rho(r + \ip{y}{\omega})} = r^{-(d-1)/2}\, \widehat{F_{(y, r)}^\chi}(\rho\omega).
\]
For any Schwartz function $h$ supported in $\R^d \times [0.99, 2.01]$, write $\xi = 2^k \zeta$ ($\zeta = \rho\omega$) and change variables $y = 2^k x'$, $r = 2^k t \in [0.99\cdot 2^k, 2.01\cdot 2^k]$ (note $0.99 \cdot 2^k \ge 1$ for all $k \ge 1$), setting $H_k(y, r) := h(2^{-k} y, 2^{-k} r)$. Then
\begin{align*}
\F\!\Bigl[\int_{\R} e^{-it\abs{D}} \widetilde{P}_k^\circ h(\cdot, t)\,dt\Bigr](2^k \zeta)
&= \eta^\circ(\rho) \int_{0.99}^{2.01} \int_{\R^d} \e{-2^k t\rho - 2^k \rho \ip{x'}{\omega}} h(x', t)\,dx'\,dt \\
&= 2^{-k(d+1)} \int_{0.99\cdot 2^k}^{2.01\cdot 2^k} \int_{\R^d} r^{-(d-1)/2} H_k(y, r)\, \widehat{F_{(y, r)}^\chi}(\zeta)\,dy\,dr.
\end{align*}
Inverting the Fourier transform ($\xi = 2^k \zeta$, $d\xi = 2^{kd}\,d\zeta$) gives the exact identity
\[
\int_{\R} e^{-it\abs{D}} \widetilde{P}_k^\circ h(x, t)\,dt
= 2^{-k} \int_{0.99\cdot 2^k}^{2.01\cdot 2^k} \int_{\R^d} r^{-(d-1)/2} H_k(y, r)\, F_{(y, r)}^\chi(2^k x)\,dy\,dr.
\]
Taking the $L^{p_1}(dx)$ norm brings a dilation factor $2^{-kd/p_1}$, and applying the continuous half-wave estimate~\eqref{eq:cont-annular-FP} (Corollary~\ref{cor:cont-annular}) at exponent $p_1$ yields
\begin{align*}
\Bigl\lVert \int_{\R} e^{-it\abs{D}} \widetilde{P}_k^\circ h(\cdot, t)\,dt \Bigr\rVert_{L^{p_1}(\R^d)}
&\lesssim_{p_1, d} 2^{-k - \frac{kd}{p_1}} \Bigl(\int_{0.99\cdot 2^k}^{2.01\cdot 2^k} \int_{\R^d} \big|r^{-(d-1)/2} H_k(y, r)\big|^{p_1}\,dy\,r^{d-1}\,dr\Bigr)^{1/p_1}.
\end{align*}
Since $r \asymp 2^k$ on $[0.99\cdot 2^k, 2.01\cdot 2^k]$, we have $r^{-(d-1)/2} \asymp 2^{-k(d-1)/2}$, and changing variables back to $(x', t) = (2^{-k} y, 2^{-k} r)$ gives $dy\,r^{d-1}\,dr = 2^{2kd}\,dx'\,t^{d-1}\,dt \asymp 2^{2kd}\,dx'\,dt$. Thus the total power of $2^k$ is
\[
-1 - \frac{d}{p_1} - \frac{d-1}{2} + \frac{2d}{p_1}
= \frac{d-1}{2} - d\Bigl(1 - \frac{1}{p_1}\Bigr)
= \frac{d-1}{2} - \frac{d}{q_1} = s_+(q_1),
\]
proving~\eqref{eq:ls-single}.
\end{proof}

\subsection{Duality, and an average in time}\label{subsec:ls-duality}

We show that \eqref{eq:ls-dual-goal} implies \eqref{eq:zero-loss-ls}. Fix $K$ and let $w\ge0$ be a bounded function with compact support in $\R^d\times[1,2]$ and $\norm{w}_p\le1$. Choose $\abs{u_k}\le1$ with $\overline{u_k}\,P_ke^{it|D|}f=\abs{P_ke^{it|D|}f}$, and put $g_k=wu_k$ for $k\le K$. Let $Q_k$ be the multiplier operator with symbol $\eta_1(2^{-k}\cdot)$, where $\eta_1 \in C_c^\infty(\{\frac{1}{4} < \abs{\xi} < 4\})$ is real and radial and equals $1$ on $\supp \eta$. Then $P_k=P_kQ_k$, and by H\"older's inequality
\begin{align*}
\int\sum_{k=1}^K\abs{P_ke^{it|D|}f}\,w\,dx\,dt
&=\sum_{k=1}^K\ip{P_ke^{it|D|}f}{g_k}=\sum_{k=1}^K\ip{Q_kf}{T_kg_k}\\
&\le\Bigl(\sum_{k=1}^K 2^{k q s_+(q)} \norm{Q_k f}_{q}^q\Bigr)^{1/q}
\Bigl(\sum_{k=1}^K 2^{-k p s_+(q)} \norm{T_k g_k}_{p}^p\Bigr)^{1/p}.
\end{align*}
The first factor is $\lesssim\norm{f}_{B^{s_+(q)}_{q,q}}$, since $Q_k$ meets only $O(1)$ of the pieces $P_l$, $l\ge0$. The second is $\lesssim1$ by \eqref{eq:ls-dual-goal}, because $\sup_k\abs{g_k}\le w$. Now take the supremum over $w$ and let $K\to\infty$.

The operator $P_k$ makes $g_k$ smooth in $x$ at scale $2^{-k}$, but not in $t$. We also average in $t$ over a shorter length, which a wave of frequency $2^k$ does not notice. Fix an even function $0\le\varphi \in C_c^\infty((-1/100, 1/100))$ with $\int\varphi = 1$. For $\abs{\tau} \le 10$ we have
\[
\widehat{\varphi}(\tau) = \int_{\R} \cos(2\pi \tau t)\, \varphi(t)\,dt \ge \cos(\pi/5) > \tfrac{1}{2}.
\]
Let $\varphi_k(t) := 2^k \varphi(2^k t)$ and $\widetilde{\eta}(\xi) := \eta(\xi)/\widehat{\varphi}(\abs{\xi})$, let $\widetilde P_k$ have the symbol $\widetilde\eta(2^{-k}\cdot)$, and let
\begin{equation}\label{eq:ls-gk}
\widetilde g_k := \widetilde{P}_k(\varphi_k *_t g_k) \qquad (k \ge 1).
\end{equation}
By Fubini's theorem, $\int\e{-t\abs{\xi}}(\varphi_k*_t\widehat{g_k})(\xi,t)\,dt=\widehat\varphi(2^{-k}\abs{\xi})\int\e{-t\abs{\xi}}\widehat{g_k}(\xi,t)\,dt$. With the operators $\widetilde{P}_k^\circ$ of Section~\ref{subsec:ls-single-scale} we have
\begin{equation}\label{eq:ls-exact-id}
T_k g_k = \widetilde T_k\widetilde g_k, \qquad \widetilde T_kh:=\int_{\R} e^{-it\abs{D}} \widetilde{P}_k^\circ h(\cdot, t)\,dt, \qquad \supp\widetilde g_k\subset\R^d\times[0.99,2.01].
\end{equation}

The gain is a pointwise bound. Let $G:=\sup_k\abs{g_k}$, and let $MG$ be its Hardy--Littlewood maximal function on $\R^{d+1}$. The map $g_k\mapsto\widetilde g_k$ is a convolution whose kernel is $O_N(2^{k(d+1)}(1+2^k\abs{X})^{-N})$ for every $N$. For every cube $Q\subset\R^{d+1}$ of side $2^{-k}$ this gives
\begin{equation}\label{eq:ls-max}
\sup_Q\abs{\widetilde g_k}\le C_d\,\inf_Q MG .
\end{equation}

\subsection{Proof of Proposition~\ref{prop:ls-lorentz}}\label{subsec:ls-whitney-proof}

\begin{proof}[Proof of Proposition~\ref{prop:ls-lorentz}]
We may assume that $G=\sup_k\abs{g_k}$ is not zero. Fix $p < p_1 < p_c$, let $q_1 = p_1'$, and define $\theta \in (0, 1)$ by $\frac{1}{p} = \theta + \frac{1-\theta}{p_1}$. For $j\in\Z$ let $O_j := \{MG > 2^j\}$. This set is open, and it has finite measure because $G$ is integrable.

\emph{Decomposition.} Let $Q \subset \R^{d+1}$ be a dyadic cube of side $2^{-k}$, $k \ge 1$. Assign it to the number $j$ with $2^j<\inf_QMG\le2^{j+1}$. Then $Q\subset O_j$, and $\abs{\widetilde g_k}\lesssim2^j$ on $Q$ by \eqref{eq:ls-max}. Let $O_j^*$ be the union of the cubes $200 W^0$ over the maximal dyadic cubes $W^0$ with $\abs{W^0 \cap O_j} > \abs{W^0}/2$, so that $\abs{O_j^*} \lesssim \abs{O_j}$. Let $\cW_j$ be the family of maximal dyadic cubes $W$ with $100 W \subset O_j^*$. They are disjoint, and hence
\begin{equation}\label{eq:ls-whitney-sum}
\sum_{W \in \cW_j} \abs{W} \lesssim \abs{O_j}.
\end{equation}
A cube $Q$ that is assigned to $j$ lies in one of the cubes $W^0$. Thus $100Q\subset200W^0\subset O_j^*$, and $Q$ lies in a unique $W \in \cW_j$. For $W \in \cW_j$ and $k \ge 1$ let $a_{k, W, j}$ be the sum of $\widetilde g_k \1_Q$ over all $Q \subset W$ of side $2^{-k}$ that are assigned to $j$. Then
\begin{equation}\label{eq:ls-size}
\abs{a_{k, W, j}}\lesssim2^j\1_W,\qquad \supp a_{k, W, j} \subset \R^d\times[0.99, 2.01],\qquad \widetilde g_k=\sum_{j\in\Z}\sum_{W\in\cW_j}a_{k,W,j}.
\end{equation}
Fix $j$.

\emph{Case 1: $\ell(W) = 2^{-m} < 1$.} If $a_{k,W,j}\ne0$, then $2^{-k}\le\ell(W)$, so $n := k - m \ge 0$. Let $W = W_x \times I_W$ have center $(x_W, t_W)$, and put $E_W := \{x \in \R^d : \dist(x - x_W, t_W\Sp^{d-1}) \le (2\sqrt{d} + 4) 2^{-m}\}$. Since $W$ meets $\R^d\times[0.99,2.01]$, we have $t_W\le3$ and $\abs{E_W} \lesssim 2^{-m}$. By Cauchy--Schwarz in $x \in E_W$, Plancherel, and Cauchy--Schwarz in $t \in I_W$,
\[
\norm{\widetilde{T}_k a_{k, W, j}}_{L^1(E_W)}
\le \abs{E_W}^{1/2} \abs{I_W}^{1/2} \norm{a_{k, W, j}}_{L^2}
\lesssim 2^{-m}\, 2^j\abs{W}^{1/2}
= 2^{(k-n)\frac{d-1}{2}}\, 2^j \abs{W},
\]
since $\abs{W}^{1/2} = 2^{-m\frac{d+1}{2}}$ and $m=k-n$. If $x\notin E_W$ and $(y, t) \in W$, then $\abs{\abs{x - y} - t} \ge 2 \cdot 2^{-m}$. By stationary phase on $\Sp^{d-1}$ for $\abs{z} \in [t/2, 2t]$ and integration by parts outside $[t/2, 2t]$, the convolution kernel $K_k^\circ(z, t)$ of $e^{-it\abs{D}}\widetilde{P}_k^\circ$ obeys
\[
\abs{K_k^\circ(z, t)} \lesssim_N 2^{k\frac{d+1}{2}} (1 + 2^k\abs{\abs{z} - t})^{-N} \1_{\{\abs{z} \in [t/2, 2t]\}} + 2^{kd}(2^k(1 + \abs{z}))^{-N}.
\]
With $N = d + 1$,
\[
\int_{\{\abs{\abs{z} - t} \ge 2 \cdot 2^{-m}\}} \abs{K_k^\circ(z, t)}\,dz
\lesssim 2^{k\frac{d+1}{2}} \cdot 2^{-k}\, 2^{-nd} + 2^{-k}
\lesssim 2^{(k - n)\frac{d-1}{2}}.
\]
Since $\norm{a_{k, W, j}}_{L^1} \lesssim 2^j\abs{W}$, both parts together give
\begin{equation}\label{eq:ls-L1-cube}
\norm{\widetilde{T}_k a_{k, W, j}}_{L^1(\R^d)} \lesssim 2^{(k - n)\frac{d-1}{2}}\, 2^j \abs{W}.
\end{equation}

Now fix $n \ge 0$. For $k > n$ let $a_{k, j}^{(n)}$ be the sum of the functions $a_{k,W,j}$, and $\mu_{k, j}^{(n)}$ the sum of the measures $\abs{W}$, over all $W \in \cW_j$ with $\ell(W) = 2^{n - k}$. We sum \eqref{eq:ls-L1-cube} over these cubes. We also apply Lemma~\ref{lem:ls-single} to $a_{k,j}^{(n)}$, which is $O(2^j)$ on a set of measure $\mu_{k,j}^{(n)}$. Because $\frac{d-1}{2}-s_+(q) = \frac{d}{q}$, we get
\begin{align*}
2^{-k s_+(q)} \norm{\widetilde{T}_k a_{k, j}^{(n)}}_{L^1(\R^d)}
&\lesssim 2^{k\frac{d}{q}}\, 2^{-n\frac{d-1}{2}}\, 2^j\mu_{k, j}^{(n)},\\
2^{-k s_+(q)} \norm{\widetilde{T}_k a_{k, j}^{(n)}}_{L^{p_1}(\R^d)}
&\lesssim 2^{k(s_+(q_1) - s_+(q))}\, 2^j(\mu_{k, j}^{(n)})^{1/p_1}.
\end{align*}
We interpolate with $\norm{F}_p \le \norm{F}_1^\theta \norm{F}_{p_1}^{1-\theta}$. The exponent of $2^k$ is
\[
\theta \frac{d}{q} + (1 - \theta)\bigl(s_+(q_1) - s_+(q)\bigr)
= \theta d\Bigl(1 - \frac{1}{p}\Bigr) - (1 - \theta) d\Bigl(\frac{1}{p} - \frac{1}{p_1}\Bigr)
= 0,
\]
by the definition of $\theta$. Hence
\[
2^{-k p s_+(q)} \norm{\widetilde{T}_k a_{k, j}^{(n)}}_{L^p(\R^d)}^p
\lesssim 2^{-n p \theta \frac{d-1}{2}}\, 2^{jp}\mu_{k, j}^{(n)}.
\]
For fixed $n$, each $W\in\cW_j$ has side $2^{n-k}$ for only one $k$. By \eqref{eq:ls-whitney-sum} the sum of $\mu_{k,j}^{(n)}$ over $k>n$ is therefore $\lesssim\abs{O_j}$, and
\[
\Bigl(\sum_{k > n} 2^{-k p s_+(q)} \norm{\widetilde{T}_k a_{k, j}^{(n)}}_{L^p(\R^d)}^p\Bigr)^{1/p}
\lesssim 2^{-n \theta \frac{d-1}{2}}\, 2^{j} \abs{O_j}^{1/p}.
\]
We sum over $n \ge 0$. The small cubes at height $j$ contribute at most a constant times $2^j \abs{O_j}^{1/p}$.

\emph{Case 2: $\ell(W) = 2^{-m} \ge 1$.} Fix $k \ge 1$ and let $a_{k, j}^{\mathrm{lg}}$ be the sum of $a_{k, W, j}$ over all these $W\in\cW_j$. Put $E_W := (4\sqrt{d} + 10) W_x$, so that $\abs{E_W} \lesssim 2^{-md}$. Since $m\le0$ and $a_{k,W,j}$ lives in a time interval of bounded length, Cauchy--Schwarz gives
\[
\norm{\widetilde{T}_k a_{k, W, j}}_{L^1(E_W)}
\lesssim 2^{-md/2} \norm{a_{k, W, j}}_{L^2}
\lesssim 2^{m/2}\, 2^j\abs{W}\le 2^j \abs{W}.
\]
If $x\notin E_W$, $y \in W_x$ and $t \in [0.99, 2.01]$, then $\abs{x - y} \ge 5\cdot2^{-m} > 2t$, and with $N=d+1$ the integral of $\abs{K_k^\circ(x-y,t)}$ over $x\notin E_W$ is $\lesssim2^{-k}$. So $\norm{\widetilde{T}_k a_{k, j}^{\mathrm{lg}}}_{1} \lesssim 2^j \abs{O_j}$. Lemma~\ref{lem:ls-single} gives $\norm{\widetilde{T}_k a_{k, j}^{\mathrm{lg}}}_{p_1} \lesssim 2^{k s_+(q_1)} 2^j \abs{O_j}^{1/p_1}$. By interpolation
\[
2^{-k s_+(q)} \norm{\widetilde{T}_k a_{k, j}^{\mathrm{lg}}}_{L^p(\R^d)}
\lesssim 2^{k\bigl(-s_+(q) + (1-\theta)s_+(q_1)\bigr)}\, 2^j \abs{O_j}^{1/p}
= 2^{-k \theta \frac{d-1}{2}}\, 2^j \abs{O_j}^{1/p},
\]
and the sum over $k \ge 1$ of the $p$-th powers is $\lesssim (2^j \abs{O_j}^{1/p})^p$.

\emph{Sum over $j$.} For fixed $k$ the functions $\sum_{W\in\cW_j}a_{k,W,j}$, $j\in\Z$, have disjoint supports, so their sum converges to $\widetilde g_k$ in $L^p$, and $\widetilde T_k$ is bounded on $L^p$. By \eqref{eq:ls-exact-id}, the two cases, and Minkowski's inequality in $\ell^p_k(L^p(\R^d))$, the left side of \eqref{eq:ls-lorentz} is at most a constant times
\[
\sum_{j \in \Z} 2^j \abs{O_j}^{1/p}
\asymp \norm{MG}_{L^{p, 1}(\R^{d+1})}
\lesssim \norm{G}_{L^{p, 1}(\R^{d+1})},
\]
since $M$ is bounded on $L^{p,1}$ for $p>1$.
\end{proof}

\subsection{From $L^{p,1}$ to $L^p$}\label{subsec:ls-interpolation}

It remains to replace $L^{p,1}$ by $L^p$. Since $p\,s_+(q)=d-\frac{p(d+1)}2$, the $p$-th power of the left side of \eqref{eq:ls-lorentz} is
\[
\sum_{k=1}^\infty2^{-kd}\int_{\R^d}\bigl|2^{k\frac{d+1}2}\,T_kg_k(x)\bigr|^p\,dx .
\]
Neither the measure $\sum_k2^{-kd}dx$ nor the linear operator $(g_k)\mapsto(2^{k(d+1)/2}T_kg_k)$ depends on $p$. So we can use real interpolation between two exponents $p_a<p<p_b$ in $(1,p_c)$. Let $G=\sup_k\abs{g_k}$. In the $K$-functional of $G$ it is enough to consider splittings $G=G^0+G^1$ with $G^0,G^1\ge0$, since we can replace $G^0$ by $\min(G,\abs{G^0})$. For such a splitting, $g_k=g_kG^0/G+g_kG^1/G$ (with $0/0=0$) splits the sequence into two sequences of the same kind, which are bounded by $G^0$ and $G^1$. We apply \eqref{eq:ls-lorentz} to the first sequence at $p_a$ and to the second at $p_b$. So the $K$-functional of the image $(2^{k(d+1)/2}T_kg_k)_k$ for the pair $L^{p_a}$, $L^{p_b}$ is at most a constant times that of $G$ for the pair $L^{p_a,1}$, $L^{p_b,1}$. Both pairs give $L^p$ by interpolation \cite[Theorem~5.3.1]{BerghLofstrom1976}. This proves \eqref{eq:ls-dual-goal}, and with it Theorem~\ref{thm:ls}(i).

\section{Proofs for radial multipliers}\label{app:multipliers}

We prove Theorems~\ref{thm:seeger} and~\ref{thm:lorentz} for all $d \ge 3$ and $1 < p < p_c$. As explained in Section~\ref{sec:multipliers}, that Hypothesis~$\Sph(p,d)$ implies the characterizations is due to Heo, Nazarov and Seeger, and the proofs below follow \cite[\S\S 13--15, Theorem~15.1, Corollary~15.3]{Lai2026Plane}. Throughout, we fix a radial function $\psi \in C_c^\infty(\R^d)$ supported in the unit ball $B(0,1)$ such that $\partial^\alpha \widehat{\psi}(0) = 0$ for all $|\alpha| < d + 2$ and $\widehat{\psi}(\xi) \ne 0$ for $1/4 \le |\xi| \le 4$. For example, we can take $(-\Delta)^M \varphi_0$ with $2M \ge d + 2$ and a smooth radial bump $\varphi_0$ of integral $1$ supported close to the origin.

\subsection{Kernels away from the center}\label{subsec:off-cube}

For a dyadic scale $L \ge 1$, let $\mathcal{D}_L$ denote the tiling of $\R^d$ by dyadic cubes $W$ of side length $L$ (volume $|W| = L^d$). For $1 \le p \le 2$ and locally square-integrable $g$ on $\R^d$, define the cube-average $L^p$ norm
\[
A_{p,L}(g) := \Bigg(\sum_{W \in \mathcal{D}_L} |W| \Big(\frac{1}{|W|} \int_W |g|^2\Big)^{p/2}\Bigg)^{1/p}.
\]
We also use the Lorentz quasi-norm on a measure space $(X, \mu)$ normalized by
\[
D_F(t) := t^p \mu\{x \in X : |F(x)| > t\},
\qquad
\norm{F}_{L^{p,q}(\mu)}^p := \norm{D_F}_{L^{q/p}((0,\infty), dt/t)},
\]
for $0 < p < \infty$ and $p \le q \le \infty$ (with $q = \infty$ giving the weak-$L^p$ quasi-norm $\sup_{t > 0} D_F(t)^{1/p}$, and $q = p$ giving $p^{-1/p}\norm{F}_{L^p}$). The same distribution formula defines the Lorentz quasi-norm $\norm{F}_{L^{p,q}(\mu)}$ for $0 < q < p$, which we use in Appendix~\ref{subsec:sharpness} without invoking properties~(i)--(iii) below. We record three standard properties of this quasi-norm for $q \ge p$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item On a disjoint union of measure spaces with restrictions $F_i$, Minkowski's inequality in $L^{q/p}$ gives $\norm{F}_{p,q}^p \le \sum_i \norm{F_i}_{p,q}^p$.
\item For functions $F_i$ on the same space and weights $c_i > 0$ with $\sum_i c_i \le 1$, union bounding $\{|\sum_i F_i| > t\} \subset \bigcup_i \{|F_i| > c_i t\}$ gives $\norm{\sum_i F_i}_{p,q}^p \le \sum_i c_i^{-p} \norm{F_i}_{p,q}^p$.
\item \textbf{Marcinkiewicz--Lorentz interpolation:} If a linear operator $\mathcal{A}$ (possibly vector-valued) satisfies $\norm{\mathcal{A} F}_1 \le A \norm{F}_1$ and $\norm{\mathcal{A} F}_u \le B \norm{F}_u$ for $1 < p < u < \infty$, then splitting $F$ at $|F| = \tau t$ into dyadic layers $2^j \tau t < |F| \le 2^{j+1} \tau t$ ($j \ge 0$ in $L^1$, $j < 0$ in $L^u$), taking $L^{q/p}(dt/t)$ norms, and optimizing $\tau = (A/B^u)^{1/(u-1)}$ yields
\begin{equation}\label{eq:lorentz-interp}
\norm{\mathcal{A} F}_{p,q} \lesssim_{p,u} A^\theta B^{1-\theta} \norm{F}_{p,q},
\qquad \theta := \frac{1/p - 1/u}{1 - 1/u} \in (0,1).
\end{equation}
\end{enumerate}

\begin{lemma}[Off-cube $L^{-\delta_p}$ decay]\label{lem:off-cube}
Let $d \ge 3$ and $1 < p < p_c$. There exists $\delta_p = \delta_{p,d} > 0$ such that for every dyadic $L \ge 1$, every $p \le q \le \infty$, every radial function $H \in L^{p,q}(\R^d)$ supported in $\{|x| > L\}$, and every locally square-integrable function $g$ on $\R^d$ with $A_{p,L}(g) < \infty$,
\begin{equation}\label{eq:off-cube}
\norm{\psi * H * g}_{L^{p,q}(\R^d)} \lesssim_{p,d,\psi} L^{-\delta_p} \norm{H}_{L^{p,q}(\R^d)} A_{p,L}(g).
\end{equation}
\end{lemma}

\begin{proof}
Pick $p_1 \in (p, p_c)$ and consider the spherical-measure operator $T h := \int_L^\infty \psi * \sigma_r * h(\cdot, r)\,dr$. Regard $h$ as a function of $(W, r) \in \mathcal{D}_L \times (L, \infty)$ taking values in the Hilbert space $L^2(W, dy/|W|)$, endowed with the measure $|W| r^{d-1}\,dr$ and counting measure in $W$, and set $b(W,r) := (|W|^{-1}\int_W |h(y,r)|^2\,dy)^{1/2}$.

Since $p_1 < p_c < 2$, H\"older's inequality on each cube $W$ gives $\norm{h}_{L^{p_1}(dy\,r^{d-1}dr)} \le \norm{b}_{L^{p_1}(|W|r^{d-1}dr)}$, so Hypothesis~$\Sph(p_1, d)$ (Theorem~\ref{thm:sph}) yields $\norm{T h}_{L^{p_1}(\R^d)} \lesssim_{p_1,d,\psi} \norm{b}_{L^{p_1}}$.

For the $L^1$ bound, fix $W \in \mathcal{D}_L$ and $r > L$. Because $\supp\psi \subset B(0,1)$ and $L \ge 1$, the function $\psi * \sigma_r * (\1_W h(\cdot, r))$ is supported in a spherical shell around the center of $W$ of radius $O(r)$ and thickness $O(L)$, hence of volume $O(r^{d-1} L)$. By Lemma~\ref{lem:sigma-expansion} and the vanishing of $\widehat{\psi}$ to order $d + 2 > s$ at the origin,
\[
\norm{\widehat{\psi}\,\widehat{\sigma_r}}_\infty \lesssim r^s \sup_{\xi \ne 0} |\xi|^{-s} |\widehat{\psi}(\xi)| \lesssim r^s.
\]
Cauchy--Schwarz on the shell and Plancherel therefore give
\begin{align*}
\norm{\psi * \sigma_r * (\1_W h(\cdot, r))}_{L^1(\R^d)}
&\lesssim (r^{d-1} L)^{1/2} r^s \norm{\1_W h(\cdot, r)}_{L^2(\R^d)} \\
&= r^{d-1} L^{1/2} |W|^{1/2} b(W, r)
= L^{-s} r^{d-1} |W| b(W, r),
\end{align*}
using $|W| = L^d$ and $L^{1/2 - d/2} = L^{-s}$. Summing over $W \in \mathcal{D}_L$ and integrating in $r > L$ yields $\norm{T h}_{L^1(\R^d)} \lesssim L^{-s} \norm{b}_{L^1(|W|r^{d-1}dr)}$.

Applying \eqref{eq:lorentz-interp} with $u = p_1$, $A = C L^{-s}$, and $B = C_{p_1}$ gives
\[
\norm{T h}_{L^{p,q}(\R^d)} \lesssim_{p,d,\psi} L^{-\delta_p} \norm{b}_{L^{p,q}(|W|r^{d-1}dr)},
\qquad \delta_p := s\,\frac{1/p - 1/p_1}{1 - 1/p_1} > 0.
\]
For $H(x) = H_0(|x|)$ supported in $|x| > L$ (initially bounded and compactly supported), take $h(y,r) := H_0(r) g(y)$. Then $b(W,r) = |H_0(r)|(|W|^{-1}\int_W |g|^2)^{1/2}$. By property~(i) across the disjoint fibers $\{W\} \times (L,\infty)$ and the dilation scaling of the Lorentz quasi-norm,
\[
\begin{aligned}
\norm{b}_{L^{p,q}(|W|r^{d-1}dr)}^p
&\le \sum_{W \in \mathcal{D}_L} |W| \Big(\frac{1}{|W|}\int_W |g|^2\Big)^{p/2} \norm{H_0}_{L^{p,q}((L,\infty), r^{d-1}dr)}^p \\
&= |\Sp^{d-1}|^{-1} \norm{H}_{L^{p,q}(\R^d)}^p A_{p,L}(g)^p.
\end{aligned}
\]
Taking $p$-th roots proves \eqref{eq:off-cube} for bounded compactly supported $H$ and $g$. To extend to general $H \in L^{p,q}(\R^d)$ (including $q = \infty$) and $g$ with $A_{p,L}(g) < \infty$, note that since $1 < p < 2$, compact support and boundedness of $\psi$ together with the local $L^1$ bound for $L^{p,\infty}$ imply $|\psi| * |H| \in L^\infty(\R^d) \cap L^{p,\infty}(\R^d) \subset L^{p'}(\R^d)$, while $\norm{g}_{L^p(\R^d)} \le A_{p,L}(g)$ by H\"older on each cube $W$. Hence $(|\psi| * |H|) * |g| < \infty$ everywhere by H\"older's inequality. Truncating $H$ and $g$, passing to the limit pointwise by dominated convergence, and applying the Fatou property of $L^{p,q}(\R^d)$ establishes \eqref{eq:off-cube} in full generality.
\end{proof}

We also record the standard Littlewood--Paley synthesis and cube-averaged square-function bounds in $\R^d$. For a kernel $F$ on $\R^d$, write $F^{[k]}(x) := 2^{dk} F(2^k x)$ and $\psi_k := \psi^{[k]}$.

\begin{lemma}\label{lem:sq-fn-Rd}
Let $d \ge 3$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For every $1 < p < 2$ and $p \le q \le \infty$, as well as at the Plancherel endpoint $(p, q) = (2, 2)$, every sequence $\{G_k\}_{k \in \Z} \subset L^{p,q}(\R^d)$ with only finitely many nonzero terms satisfies
\begin{equation}\label{eq:psi-synth}
\Big\|\sum_{k \in \Z} \psi_k * G_k\Big\|_{L^{p,q}(\R^d)}^p
\lesssim_{p,d,\psi} \sum_{k \in \Z} \norm{G_k}_{L^{p,q}(\R^d)}^p,
\end{equation}
with implicit constant independent of the number of nonzero terms.
\item For every $1 < p \le 2$, fix $\beta \in C_c^\infty(\R^d \setminus \{0\})$, and for $f \in L^p(\R^d)$ put $f_k := \F^{-1}[\beta(2^{-k}\cdot)\widehat{f}]$ and $s_Q := (|Q|^{-1}\int_Q |f_k|^2)^{1/2}$ for each dyadic cube $Q \subset \R^d$ of side $2^{-k}$. Then the dyadic square function $S(x) := (\sum_Q s_Q^2 \1_Q(x))^{1/2}$ satisfies
\begin{equation}\label{eq:dyadic-S}
\norm{S}_{L^p(\R^d)} \lesssim_{p,d,\beta} \norm{f}_{L^p(\R^d)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), the synthesis operator $\{G_k\} \mapsto \sum_k \psi_k * G_k$ is bounded from $L^1(\Z \times \R^d)$ to $L^1(\R^d)$ by the triangle inequality, and from $L^2(\Z \times \R^d)$ to $L^2(\R^d)$ by Plancherel, Cauchy--Schwarz, and $\sup_\xi \sum_k |\widehat{\psi}(2^{-k}\xi)|^2 < \infty$. At the endpoint $(p, q) = (2, 2)$, this $L^2$ bound directly yields \eqref{eq:psi-synth} (since $\norm{\cdot}_{L^{2,2}} = 2^{-1/2}\norm{\cdot}_{L^2}$). For $1 < p < 2$ and $p \le q \le \infty$, applying Marcinkiewicz--Lorentz interpolation \eqref{eq:lorentz-interp} with $u = 2$ and property~(i) over $k \in \Z$ gives \eqref{eq:psi-synth}.

For (b), $S(x)$ is bounded pointwise by the norm of
\[
\mathcal{L}f(x) := \{f_k(x + 2^{-k} z)\}_{k \in \Z,\, z \in [-1,1]^d}
\]
in the Hilbert space $\mathcal H := \ell^2(\Z; L^2([-1,1]^d))$. By Plancherel and bounded overlap of the frequency annuli, $\mathcal{L}$ is bounded on $L^2(\R^d)$. Its convolution kernel $K(x) = \{2^{dk}\check\beta(2^k x + z)\}$ obeys $\norm{K(x)}_{\mathcal{H}} \lesssim |x|^{-d}$ and $\norm{\nabla K(x)}_{\mathcal{H}} \lesssim |x|^{-(d+1)}$ (summing $2^{(d+a)k}(1 + 2^k|x|)^{-(d+3)}$ around $2^k |x| = 1$). Standard Calder\'on--Zygmund decomposition yields weak type $(1,1)$, and Marcinkiewicz interpolation with $L^2$ proves \eqref{eq:dyadic-S}.
\end{proof}

\begin{remark}\label{rem:products}
For $q=p$, Lemma~\ref{lem:off-cube} needs the inequality for spheres only when the coefficients are products, since the coefficient here is $H_0(r)g(y)$. We can interpolate the bilinear map $(H,g)\mapsto\psi*H*g$ between $L^1$, where the proof above gives the factor $L^{-s}$, and $L^{p_1}$, where we apply the theorem of Lai for one annulus \cite[Theorem~A]{Lai2026Annulus} and sum over dyadic frequencies as in the proof of Theorem~\ref{thm:sph}\textup{(ii)}. The rest of the proof of Theorem~\ref{thm:seeger} does not change. So Theorem~\ref{thm:seeger} can also be deduced from Lai's theorem, as Seeger expected \cite[p.~3]{Seeger2018Notes}. For $q>p$ our proof uses general coefficients, and so does Section~\ref{sec:local-smoothing}.
\end{remark}

\subsection{The test on dyadic pieces of the kernel}\label{subsec:dyadic-test}

Let $\eta \in C_c^\infty(\{1/2 < |\xi| < 2\})$ be a radial partition of unity satisfying $\sum_{k \in \Z} \eta(2^{-k}\xi) = 1$ for $\xi \ne 0$. Fix $1 < p < p_c$, $p \le q \le \infty$, and a bounded measurable radial multiplier $m$ on $\R^d$. Set $H_k := \F^{-1}[\eta\, m(2^k \cdot)]$.

\begin{proof}[Proof of the dyadic equivalences in Theorems~\ref{thm:seeger} and~\ref{thm:lorentz}]
\emph{Necessity.} Since dilation by $2^k$ is conjugate to scaling $m$ by $2^k$ and preserves the $L^p \to L^{p,q}$ operator norm, testing $T_{m(2^k\cdot)}$ on the fixed Schwartz function $\check\eta$ yields $\sup_{k \in \Z} \norm{H_k}_{L^{p,q}(\R^d)} \lesssim \norm{T_m}_{L^p \to L^{p,q}}$ (and identically for all positive dilations $t > 0$).

\emph{Sufficiency.} Assume $\sup_{k \in \Z} \norm{H_k}_{L^{p,q}(\R^d)} \le 1$ (if the supremum is $0$, $m = 0$ a.e.). Pick radial $\chi_0 \in C_c^\infty(\{1/4 < |\xi| < 4\})$ equal to $1$ on $\supp\eta$, define $\beta := \chi_0 / \widehat{\psi}^2 \in C_c^\infty(\R^d \setminus \{0\})$, and set $f_k := \F^{-1}[\beta(2^{-k}\cdot)\widehat{f}]$. For Schwartz $f$,
\begin{equation}\label{eq:Tm-decomp}
T_m f = \sum_{k \in \Z} \psi_k * \psi_k * H_k^{[k]} * f_k.
\end{equation}
We bound finite sums over $k$ and finite collections of dyadic cubes $Q$ uniformly in $\norm{f}_p$.

Form the dyadic square function $S$ of Lemma~\ref{lem:sq-fn-Rd}(b) and set $O_j := \{S > 2^j\}$ for $j \in \Z$, so $\sum_{j \in \Z} 2^{jp} |O_j| \lesssim_p \norm{f}_p^p$. Assign each dyadic cube $Q$ of side $2^{-k}$ with $s_Q > 0$ to the unique $j \in \Z$ such that $|Q \cap O_j| > |Q|/2$ and $|Q \cap O_{j+1}| \le |Q|/2$. Taking the maximal dyadic cubes $W^0$ with $|W^0 \cap O_j| > |W^0|/2$ and setting $O_j^* := \bigcup 200 W^0$ gives $|O_j^*| \lesssim |O_j|$ and $100 Q \subset O_j^*$ for every cube assigned to $j$. Let $\cW_j$ be the Whitney family of maximal dyadic cubes $W$ with $100 W \subset O_j^*$. Then each assigned $Q$ lies in a unique $W \in \cW_j$, with $\sum_{W \in \cW_j} |W| \lesssim |O_j|$ and bounded overlap $\sum_{W \in \cW_j} \1_{10W} \lesssim 1$.

For each $W \in \cW_j$ and $k \in \Z$ with $2^{-k} \le \ell(W)$, define $a_{k,W,j} := \sum_Q f_k \1_Q$, summed over cubes $Q \subset W$ of side $2^{-k}$ assigned to $j$. Because $s_Q^2 |Q| \le 2 s_Q^2 |Q \setminus O_{j+1}|$, integrating $2 S^2$ on $\bigcup_{W \in \cW_j} W \setminus O_{j+1}$ yields
\begin{equation}\label{eq:whitney-L2}
\sum_{W \in \cW_j} \sum_k \norm{a_{k,W,j}}_{L^2(\R^d)}^2 \lesssim 2^{2j} |O_j|.
\end{equation}
For each nonzero $a_{k,W,j}$, put $L := 2^k \ell(W) \ge 1$ and split $H_k = H_{k,L}^{\mathrm{s}} + H_{k,L}^{\mathrm{l}}$ into its restrictions to $|x| \le L$ and $|x| > L$.

\emph{Inner part.} We first verify the uniform $L^\infty$ Fourier bound on $\widehat{\psi}\,\widehat{H_{k,L}^{\mathrm{s}}}$. For any measurable $E \subset \R^d$, integrating $\min(|E|, t^{-p}\norm{H}_{p,\infty}^p)$ over $t > 0$ gives $\int_E |H| \lesssim_p |E|^{1/p'} \norm{H}_{p,\infty}$. Applying this on $|x| \le a^{-1}$ and dyadic shells $2^l < a|x| \le 2^{l+1}$ ($l \ge 0$) yields
\begin{equation}\label{eq:weak-radial-pair}
\int_{\R^d} |H(x)| (1 + a|x|)^{-s}\,dx \lesssim_{p,d} a^{-d/p'} \norm{H}_{L^{p,\infty}(\R^d)} \qquad (a > 0),
\end{equation}
because the shell sum $\sum_{l \ge 0} 2^{l(d/p' - s)}$ converges precisely when $d/p' < s = (d-1)/2$, i.e., $p' > \frac{2d}{d-1} = q_c$ (equivalently $p < p_c$). By Lemma~\ref{lem:sigma-expansion} and \eqref{eq:weak-radial-pair} with $a = |\xi|$,
\[
\big|\widehat{\psi}(\xi) \widehat{H_{k,L}^{\mathrm{s}}}(\xi)\big|
\lesssim |\widehat{\psi}(\xi)| \int_{\R^d} |H_k(x)| (1 + |\xi|\,|x|)^{-s}\,dx
\lesssim_{p,d} |\widehat{\psi}(\xi)|\,|\xi|^{-d/p'} \norm{H_k}_{p,\infty} \lesssim_{p,d} 1,
\]
uniformly in $k, L, \xi$. Consequently, each piece $\psi_k * \psi_k * (H_{k,L}^{\mathrm{s}})^{[k]} * a_{k,W,j}$ is supported in $9W$ (as the three kernels have support radii $\le \ell(W)$, giving total expansion $\le 3\ell(W)$ from $W$) and has $L^2$ norm at most $C \norm{a_{k,W,j}}_2$. Setting $U_j := \sum_k \sum_{W \in \cW_j} \psi_k * \psi_k * (H_{k,L}^{\mathrm{s}})^{[k]} * a_{k,W,j}$, bounded overlap of $10W$, Lemma~\ref{lem:sq-fn-Rd}(a) at the Plancherel endpoint $(p, q) = (2, 2)$, and \eqref{eq:whitney-L2} yield
\[
|\supp U_j| \lesssim |O_j|, \qquad \norm{U_j}_{L^2(\R^d)}^2 \lesssim 2^{2j} |O_j|.
\]
For any $n \in \Z$, bounding $|\{\sum_j |U_j| > 2^n\}|$ by $\sum_{j > n} |O_j|$ plus Chebyshev's inequality on $\sum_{j \le n} |U_j|$ (applying Cauchy--Schwarz with a small slack $0 < \epsilon < 2 - p$) gives
\[
\Big|\Big\{\sum_{j \in \Z} |U_j| > 2^n\Big\}\Big|
\lesssim_\epsilon \sum_{j > n} |O_j| + \sum_{j \le n} 2^{-(2-\epsilon)(n-j)} |O_j|.
\]
Multiplying by $2^{np}$ and summing in $n \in \Z$ bounds the entire inner part in strong $L^p(\R^d)$---and hence in $L^{p,q}(\R^d)$---by $C_{p,d} (\sum_j 2^{jp} |O_j|)^{1/p} \lesssim \norm{f}_p$.

\emph{Outer part.} Fix an integer $n \ge 0$, set $L := 2^n$, and let
\[
a_{k,n} := \sum_{j \in \Z} \sum_{\substack{W \in \cW_j \\ \ell(W) = 2^{n-k}}} a_{k,W,j},
\qquad
G_{k,n} := \psi_k * (H_{k,L}^{\mathrm{l}})^{[k]} * a_{k,n}.
\]
For fixed $k$, the summands of $a_{k,n}$ have disjoint supports. Rescaling Lemma~\ref{lem:off-cube} by $x \mapsto 2^k x$ (the factor $2^{dk}$ in the rescaled cube volumes cancels the Jacobian $2^{-dk}$ in the $L^{p,q}$ norm of $G_{k,n}$) gives
\[
\begin{aligned}
\norm{G_{k,n}}_{L^{p,q}(\R^d)}^p
&\lesssim_{p,d} 2^{-np\delta_p} \sum_{\ell(W) = 2^{n-k}} |W|^{1 - p/2} \norm{\1_W a_{k,n}}_{L^2}^p \\
&\le 2^{-np\delta_p} \sum_{j \in \Z} \sum_{\substack{W \in \cW_j \\ \ell(W) = 2^{n-k}}} |W|^{1 - p/2} \norm{a_{k,W,j}}_{L^2}^p,
\end{aligned}
\]
using $(\sum b_j)^{p/2} \le \sum b_j^{p/2}$ since $p/2 < 1$. Applying Lemma~\ref{lem:sq-fn-Rd}(a) in $k$ (valid since $1 < p < p_c < 2$) and noting that each $W \in \cW_j$ occurs for the single index $k(W) = n - \log_2 \ell(W)$, H\"older's inequality and \eqref{eq:whitney-L2} yield
\[
\Big\|\sum_{k \in \Z} \psi_k * G_{k,n}\Big\|_{L^{p,q}(\R^d)}^p
\lesssim_{p,d} 2^{-np\delta_p} \sum_{j \in \Z} \Big(\sum_{W \in \cW_j} |W|\Big)^{1 - p/2} \Big(\sum_{W \in \cW_j,\, k} \norm{a_{k,W,j}}_{L^2}^2\Big)^{p/2}
\lesssim 2^{-np\delta_p} \norm{f}_p^p.
\]
Applying property~(ii) with $c_n \propto 2^{-n\delta_p/2}$ sums the outer part over $n \ge 0$ in $L^{p,q}(\R^d)$ with bound $C_{p,d}\norm{f}_p$. For any fixed finite set of indices $k$, the spatial truncations converge to $f_k$ in $L^2(\R^d)$ and the recombined multiplier $\psi_k * \psi_k * H_k^{[k]} * (\cdot)$ is $L^2$-bounded because $m \in L^\infty$; subsequently removing the frequency truncation in $L^2(\R^d)$ via Plancherel and bounded overlap of the dyadic partition, applying Fatou's lemma in $L^{p,q}$, and extending from $\cS(\R^d)$ to $L^p(\R^d)$ by convergence in measure establishes the dyadic kernel equivalences in Theorems~\ref{thm:seeger} and~\ref{thm:lorentz}.
\end{proof}

\subsection{The test on one function and the one-dimensional test}\label{subsec:equiv-tests}

We next prove the equivalence of the dyadic kernel norm with both the single-Schwartz-function dilation test and the one-dimensional Fourier test in Theorems~\ref{thm:seeger} and~\ref{thm:lorentz}.

\begin{proposition}\label{prop:equiv-tests}
Let $d \ge 3$, $1 < p < p_c$, and $p \le q \le \infty$. Let $\eta \in C_c^\infty(\{1/2 < |\xi| < 2\})$ be a radial partition of unity satisfying $\sum_{k \in \Z} \eta(2^{-k}\xi) = 1$ for $\xi \ne 0$, let $g \in \cS(\R^d)$ be nonzero, let $\varphi \in C_c^\infty((0,\infty))$ be nonzero, and for bounded measurable radial $m(\xi) = m_0(|\xi|)$ define $\kappa_t(u) := \int_0^\infty \varphi(\rho) m_0(t\rho)\e{u\rho}\,d\rho$ for $t > 0$. Then
\begin{align}
\sup_{k \in \Z} \norm{\F^{-1}[\eta\, m(2^k\cdot)]}_{L^{p,q}(\R^d)}
&\asymp_{p,q,d,\eta,g} \sup_{t > 0} t^{d/p} \norm{T_m[g(t\cdot)]}_{L^{p,q}(\R^d)} \label{eq:single-g-equiv} \\
&\asymp_{p,q,d,\eta,\varphi,g} \sup_{t > 0} \Big\|\frac{\kappa_t(u)}{(1 + |u|)^s}\Big\|_{L^{p,q}(\R,\, (1+|u|)^{d-1}\,du)}. \label{eq:1d-hankel-equiv}
\end{align}
At $q = p$, since $\norm{F}_{L^{p,p}} = p^{-1/p}\norm{F}_{L^p}$, the last expression equals $p^{-1/p}\sup_{t > 0} \big(\int_\R |\kappa_t(u)|^p (1 + |u|)^{d-1 - ps}\,du\big)^{1/p}$, recovering Theorem~\ref{thm:seeger}.
\end{proposition}

\begin{proof}
For \eqref{eq:single-g-equiv}, a change of variables gives
\[
t^{d/p}\norm{T_m[g(t\cdot)]}_{p,q} = \norm{\F^{-1}[m(t\cdot)\widehat{g}]}_{p,q} \le \norm{T_m}_{L^p \to L^{p,q}} \norm{g}_p.
\]
Conversely, since $\widehat{g}$ is nonzero on some open ball away from the origin, compactness of $\supp\eta$ produces finitely many $a_j \in C_c^\infty(\R^d \setminus \{0\})$, $u_j > 0$, and rotations $O_j \in O(d)$ such that $\eta(\xi) = \sum_{j=1}^M a_j(\xi)\widehat{g}(u_j O_j \xi)$. Since convolution with an integrable kernel $\check{a}_j$ is bounded on $L^{p,q}(\R^d)$ (by \eqref{eq:lorentz-interp} with $u = 2$ and Young's inequality) and $m$ is radial, property~(ii) gives $\norm{\F^{-1}[\eta\, m(2^k\cdot)]}_{p,q} \lesssim \sup_{t > 0} t^{d/p}\norm{T_m[g(t\cdot)]}_{p,q}$.

For \eqref{eq:1d-hankel-equiv}, fix $0 < a < b < \infty$, let $v$ be a bounded measurable function supported in $[a,b]$, and put $\kappa := \F_\R^{-1} v$ and $K := \F_{\R^d}^{-1}[v(|\cdot|)]$. We claim that
\begin{equation}\label{eq:radial-1d-iso}
\norm{K}_{L^{p,q}(\R^d)} \asymp_{p,q,d,a,b} \Big\|\frac{\kappa(u)}{(1 + |u|)^s}\Big\|_{L^{p,q}(\R,\, (1+|u|)^{d-1}\,du)}.
\end{equation}
Set $W_N(u) := (1 + |u|)^{-N}$ with $N := d + 4$. By Lemma~\ref{lem:sigma-expansion}, for $r \ge 0$ and $\rho$ in a slightly larger compact positive interval, $\widehat{\sigma_1}(r\rho e_1) = (1 + r)^{-s} \sum_\pm \e{\pm r\rho} b_\pm(r,\rho)$ with $|\partial_\rho^j b_\pm(r,\rho)| \le C_j$ uniformly in $r$. By polar Fourier inversion, writing $K(r)$ for the radial value of $K$ and $\tilde\kappa(u) := (1 + |u|)^{-s} \kappa(u)$,
\[
|K(r)| \lesssim_N (1 + r)^{-s} \sum_\pm (W_N * |\kappa|)(\pm r)
= \int_\R P(r,u) |\tilde\kappa(u)|\,d\mu(u),
\]
where $d\mu(u) := (1 + |u|)^{d-1}\,du$, $d\nu(r) := r^{d-1}\,dr$ on $(0,\infty)$, and
\[
P(r,u) := \frac{W_N(r - u) + W_N(r + u)}{(1 + r)^s (1 + |u|)^s}.
\]
Conversely, if $K \in L^{p,\infty}(\R^d)$, then \eqref{eq:weak-radial-pair} guarantees that the integral $v(\rho) = \int_0^\infty K(r)\widehat{\sigma_1}(r\rho e_1) r^{d-1}\,dr$ converges absolutely and uniformly on compact intervals in $(0,\infty)$ (matching $v$ almost everywhere by truncating $K$ on balls). Multiplying by a smooth cutoff equal to $1$ on $[a,b]$ and taking the one-dimensional inverse Fourier transform gives
\[
|\tilde\kappa(u)| = (1 + |u|)^{-s} |\kappa(u)|
\lesssim_N \int_0^\infty P(r,u) |K(r)|\,d\nu(r).
\]
Using $(1 + |u|)^{d-1}/((1+r)^s(1+|u|)^s) = ((1+|u|)/(1+r))^s \le (1 + |u \pm r|)^s$ and symmetrically $(1+r)^s/(1+|u|)^s \le (1 + |r \pm u|)^s$, we obtain
\[
\sup_{r > 0} \int_\R P(r,u)\,d\mu(u) + \sup_{u \in \R} \int_0^\infty P(r,u)\,d\nu(r)
\lesssim \int_\R (1 + |w|)^s W_N(w)\,dw < \infty.
\]
Hence the integral operators with kernel $P(r,u)$ in both directions are bounded on $L^1$ and (by Schur's test) on $L^2$ between $((0,\infty), d\nu)$ and $(\R, d\mu)$. Applying \eqref{eq:lorentz-interp} with $u = 2$ yields \eqref{eq:radial-1d-iso}. Taking the radial Schwartz function $g$ with $\widehat{g}(\xi) = \varphi(|\xi|)$ and $v(\rho) = \varphi(\rho) m_0(t\rho)$ (extended by $0$ to $\rho \le 0$) proves \eqref{eq:1d-hankel-equiv}.
\end{proof}

\subsection{Critical Bochner--Riesz means with a logarithm}\label{subsec:log-br}

\begin{proof}[Proof of Theorem~\ref{thm:lorentz}\textup{(ii)}]
Fix $d \ge 3$ and $1 < p < p_c = \frac{2d}{d+1}$, and write $\alpha := \alpha(p) = \frac{d}{p} - \frac{d+1}{2} > 0$. In this proof the letter $s$ denotes a real variable, and not $\frac{d-1}2$. By Theorem~\ref{thm:lorentz}\textup{(i)}, for any $p \le q \le \infty$ we have
\begin{equation}\label{eq:log-br-criterion}
\|T_{m_b}\|_{L^p \to L^{p,q}} \asymp \sup_{t > 0} \big\| (1 + |s|)^{-(d-1)/2} \kappa_t(s) \big\|_{L^{p,q}(\R,\, d\mu)},
\qquad d\mu(s) := (1 + |s|)^{d-1}\,ds,
\end{equation}
where $\kappa_t(s) := \int_0^\infty \varphi(\rho) m_b(t\rho) e(s\rho)\,d\rho$ for a fixed smooth nonnegative bump $\varphi \in C_c^\infty((1/2, 2))$ satisfying $\varphi \equiv 1$ on $[3/4, 5/4]$.

We first establish the uniform upper bound
\begin{equation}\label{eq:kappa-t-upper}
|\kappa_t(s)| \lesssim (1 + |s|)^{-1-\alpha} (\log(e + |s|))^{-b} \qquad \text{uniformly in } t > 0,\ s \in \R.
\end{equation}
If $t \ge 2$, then $t\rho > 1$ on $\supp\varphi \subset (1/2, 2)$, so $m_b(t\rho) \equiv 0$ and $\kappa_t \equiv 0$. If $0 < t \le 1/4$, then $t\rho \le 1/2$ on $\supp\varphi$, so $1 - (t\rho)^2 \in [3/4, 1]$ and $\rho \mapsto \varphi(\rho) m_b(t\rho)$ lies in a bounded subset of $C_c^\infty((1/2, 2))$; repeated integration by parts yields $|\kappa_t(s)| \lesssim_N (1 + |s|)^{-N}$ uniformly in $t \in (0, 1/4]$, which is stronger than \eqref{eq:kappa-t-upper}.

Now assume $1/4 < t < 2$, and set $\rho_t := 1/t \in (1/2, 4)$. For $|s| \le 10$, we have $|\kappa_t(s)| \le \int_{1/2}^2 \varphi(\rho) |m_b(t\rho)|\,d\rho \lesssim 1$. For $|s| > 10$, substitute $u = \rho_t - \rho$ to write
\[
\kappa_t(s) = e(s\rho_t) \int_0^{\rho_t} f_t(u)\, e(-su)\,du,
\qquad f_t(u) := \varphi(\rho_t - u) \big(t u (2 - tu)\big)^\alpha \Big(\log \frac{e}{t u (2 - tu)}\Big)^{-b}.
\]
Notice that on $\supp f_t \subset [0, 7/2]$ we have $2 - tu = 1 + t\rho \in [1, 2]$, so $t u (2 - tu) \asymp u$. Choose a smooth cutoff $\zeta_0 \in C_c^\infty([0, 2))$ equal to $1$ on $[0, 1]$, and split $f_t(u) = \zeta_0(|s| u) f_t(u) + (1 - \zeta_0(|s| u)) f_t(u)$.
For the near piece, substituting $u = w/|s|$ gives
\[
\Big|\int_0^{2/|s|} \zeta_0(|s| u) f_t(u) e(-su)\,du\Big|
\lesssim |s|^{-1-\alpha} \int_0^2 w^\alpha \Big(\log\frac{e|s|}{w}\Big)^{-b}\,dw
\lesssim |s|^{-1-\alpha} (\log(e|s|))^{-b},
\]
since $\alpha > 0$ makes $w^\alpha (1 + \log(2/w))^{|b|}$ integrable on $(0, 2)$.
For the far piece, set $M := \lceil \alpha \rceil + 2$. Since $t u (2 - tu) \in (0, 1]$ on $\supp f_t \subset [0, 7/2]$, we have $\log\frac{e}{tu(2-tu)} \asymp \log(4e/u) \ge 1$. By the Leibniz rule, for all $0 \le j \le M$ and $u \in [1/|s|, 7/2]$ we have $|\partial_u^j \big((1 - \zeta_0(|s| u)) f_t(u)\big)| \lesssim_j u^{\alpha - j} (\log(4e/u))^{-b}$ (using $|s| \asymp u^{-1}$ on $\supp \zeta_0'(|s|\cdot)$). Integrating by parts $M$ times yields
\[
\Big|\int_{1/|s|}^{\rho_t} (1 - \zeta_0(|s| u)) f_t(u) e(-su)\,du\Big|
\lesssim |s|^{-M} \int_{1/|s|}^{7/2} u^{\alpha - M} (\log(4e/u))^{-b}\,du
\lesssim |s|^{-1-\alpha} (\log(e|s|))^{-b},
\]
because $\alpha - M \le -2$ concentrates the integral at $u \asymp |s|^{-1}$. This proves \eqref{eq:kappa-t-upper}.

Next, we establish the matching lower asymptotic at $t = 1$ ($\rho_1 = 1$, where $\varphi \equiv 1$ on $[3/4, 5/4]$). Pick $\zeta \in C_c^\infty((-1/4, 1/4))$ equal to $1$ on $[-1/8, 1/8]$. Since $f_1$ is smooth on $[1/8, 1]$, the contribution of $(1 - \zeta(u)) f_1(u)$ is $O_N(|s|^{-N})$. On $[0, 1/4]$, write $(2 - u)^\alpha = 2^\alpha + u\,a(u)$ with $a \in C^\infty([0, 1/4])$. Applying the preceding near/far splitting with exponent $\alpha + 1$ in place of $\alpha$ and $M' := \lceil \alpha + 1 \rceil + 2$ integrations by parts directly shows that the weighted remainder $\zeta(u) u^{\alpha+1} a(u) (\log\frac{e}{u(2-u)})^{-b}$ contributes $O(|s|^{-2-\alpha} (\log(e|s|))^{-b})$. For the main term, write
\[
\int_0^\infty \zeta(u) u^\alpha \Big(\log\frac{e}{u(2-u)}\Big)^{-b} e(-su)\,du
= (\log(e|s|))^{-b} \int_0^\infty \zeta(u) u^\alpha e(-su)\,du + D(s),
\]
where $D(s) := \int_0^\infty \zeta(u) u^\alpha \Delta_s(u) e(-su)\,du$ with $\Delta_s(u) := (\log\frac{e}{u(2-u)})^{-b} - (\log(e|s|))^{-b}$. By the standard asymptotic of the homogeneous distribution $u_+^\alpha$,
\[
\int_0^\infty \zeta(u) u^\alpha e(-su)\,du = \Gamma(\alpha + 1) (2\pi i s)^{-1-\alpha} + O_N(|s|^{-N}) \qquad (|s| \to \infty).
\]
To bound $D(s)$, split again via $\zeta_0(|s| u)$:
\begin{itemize}
\item On $u \in (0, 2/|s|]$, the mean value theorem gives $|\Delta_s(u)| \lesssim (\log(e|s|))^{-b-1} (1 + \log\frac{2}{|s| u})^{|b|+1}$, so the near integral is $O(|s|^{-1-\alpha} (\log(e|s|))^{-b-1})$.
\item On $u \in [1/|s|, 1/4]$, every derivative $j \ge 1$ annihilates the constant $(\log(e|s|))^{-b}$ and satisfies $|\partial_u^j \Delta_s(u)| \lesssim_j u^{-j} (\log(4e/u))^{-b-1}$, while the $j = 0$ factor obeys $|\Delta_s(u)| \lesssim (\log(e|s|))^{-b-1}(1 + \log(|s| u))$ on $[1/|s|, |s|^{-1/2}]$ (including $\supp\zeta_0'(|s|\cdot) \subset [1/|s|, 2/|s|]$) and $|\Delta_s(u)| \lesssim (\log(e|s|))^{|b|}$ on $[|s|^{-1/2}, 1/4]$ (where $u^{\alpha - M}$ gains a full power of $|s|^{-1/2}$). Integrating by parts $M = \lceil \alpha \rceil + 2$ times gives $|D(s)| \lesssim |s|^{-1-\alpha} (\log(e|s|))^{-b-1}$.
\end{itemize}
Combining these bounds yields, for all sufficiently large $|s| \ge S_0$,
\begin{equation}\label{eq:kappa-1-lower}
|\kappa_1(s)| \asymp |s|^{-1-\alpha} (\log(e|s|))^{-b}.
\end{equation}

Finally, set $F_t(s) := (1 + |s|)^{-(d-1)/2} |\kappa_t(s)|$. Since $\frac{d-1}{2} + 1 + \alpha(p) = \frac{d}{p}$, \eqref{eq:kappa-t-upper} and \eqref{eq:kappa-1-lower} give
\[
F_t(s) \lesssim (1 + |s|)^{-d/p} (\log(e + |s|))^{-b} \quad (\forall t > 0),
\qquad
F_1(s) \asymp |s|^{-d/p} (\log |s|)^{-b} \quad (|s| \ge S_0).
\]
Put $G(s) := (1 + |s|)^{-d/p} (\log(e + |s|))^{-b}$. Since $\mu(\{|s| \le R\}) \asymp R^d$ for $R \ge 1$ and $G(s)$ is strictly decreasing for large $|s|$, at dyadic levels $\lambda_m := 2^{-md/p} m^{-b}$ ($m \ge m_0$) we have $\mu(\{G > \lambda_m\}) \asymp 2^{md}$ and $\lambda_m / \lambda_{m+1} \asymp 2^{d/p} > 1$. Therefore:
\begin{itemize}
\item For $q = \infty$, $\|G\|_{L^{p,\infty}(\mu)} \asymp \sup_{m \ge m_0} \lambda_m 2^{md/p} = \sup_{m \ge m_0} m^{-b}$, which is finite if and only if $b \ge 0$.
\item For $p \le q < \infty$,
\[
\|G\|_{L^{p,q}(\mu)}^q \asymp 1 + \int_0^{\lambda_{m_0}} \big(\lambda\, \mu(\{G > \lambda\})^{1/p}\big)^q \frac{d\lambda}{\lambda}
\asymp 1 + \sum_{m \ge m_0} (\lambda_m 2^{md/p})^q
= 1 + \sum_{m \ge m_0} m^{-bq},
\]
which is finite if and only if $bq > 1$, i.e., $b > 1/q$.
\end{itemize}
By \eqref{eq:log-br-criterion}, this completes the proof of Theorem~\ref{thm:lorentz}\textup{(ii)}.
\end{proof}

\subsection{Failure at $p = p_c$ and the case $0 < q < p$}\label{subsec:sharpness}

\begin{proof}[Proof of failure at $p = p_c$ in Theorem~\ref{thm:seeger}]
That the range of $p$ cannot be larger was shown by Garrig\'os and Seeger \cite{GarrigosSeeger2008}. At $p=p_c$ we generalize the planar example in \cite[p.~36]{Lai2026Plane}. We show that the fixed-annulus bound $\|K * f\|_{L^{p_c}} \lesssim \|K\|_{L^{p_c}} \|f\|_{L^{p_c}}$ fails for radial Schwartz kernels $K$ with $\supp \widehat{K} \subset \{1/2 < |\xi| < 2\}$. Fix a radial cutoff $\chi \in C_c^\infty((1/2, 2))$ with $\chi(1) = 1$. For any large $R \ge 10$, choose a smooth bump $\psi_R \in C_c^\infty((1/2, 2R))$ equal to $1$ on $[1, R]$ with $|\psi_R'(r)| \lesssim 1$ on $[1/2, 1]$ and $|\psi_R'(r)| \lesssim R^{-1}$ on $[R, 2R]$. Define the radial Schwartz function
\[
H_R(x) := \psi_R(|x|)\, |x|^{-(d+1)/2}\, e(-|x|), \qquad K_R := P_\chi H_R = \check\chi * H_R.
\]
Since $d/p_c = (d+1)/2$, integrating in polar coordinates gives
\[
\|H_R\|_{L^{p_c}(\R^d)}^{p_c} = \omega_{d-1} \int_{1/2}^{2R} |\psi_R(r)|^{p_c} r^{-d}\, r^{d-1}\,dr \asymp \log R,
\]
and Young's inequality with $\check\chi \in L^1(\R^d)$ gives $\|K_R\|_{L^{p_c}(\R^d)} \lesssim (\log R)^{1/p_c}$.

On the other hand, by the stationary-phase expansion of $\widehat{\sigma_r}(e_1)$ (Lemma~\ref{lem:sigma-expansion}),
\[
\widehat{\sigma_r}(e_1) = c_d r^{(d-1)/2} e(r) + \overline{c_d} r^{(d-1)/2} e(-r) + O(r^{(d-3)/2}) \qquad (r \ge 1/2),
\]
with $c_d \neq 0$. Evaluating $\widehat{K_R}(e_1) = \chi(1) \widehat{H_R}(e_1) = \int_{1/2}^{2R} \psi_R(r) r^{-(d+1)/2} e(-r) \widehat{\sigma_r}(e_1)\,dr$:
\begin{itemize}
\item the non-oscillatory term gives $c_d \int_{1/2}^{2R} \psi_R(r) r^{-1}\,dr = c_d \log R + O(1)$;
\item integrating by parts once bounds the oscillatory term $\int \psi_R(r) r^{-1} e(-2r)\,dr$ by $O(1)$;
\item the error term is bounded by $O(\int_{1/2}^{2R} r^{-2}\,dr) = O(1)$.
\end{itemize}
Hence $|\widehat{K_R}(e_1)| \gtrsim \log R$. Since $K_R$ is radial and $\|T_{\widehat{K_R}}\|_{L^{q_c} \to L^{q_c}} = \|T_{\widehat{K_R}}\|_{L^{p_c} \to L^{p_c}}$ by duality (the adjoint of convolution with $K_R$ is convolution with $\overline{K_R(-\cdot)} = \overline{K_R}$), Riesz--Thorin interpolation yields
\[
\|T_{\widehat{K_R}}\|_{L^{p_c} \to L^{p_c}} \ge \|T_{\widehat{K_R}}\|_{L^2 \to L^2} = \|\widehat{K_R}\|_{L^\infty} \ge |\widehat{K_R}(e_1)| \gtrsim \log R.
\]
Consequently $\|T_{\widehat{K_R}}\|_{L^{p_c} \to L^{p_c}} / \|K_R\|_{L^{p_c}} \gtrsim (\log R)^{1 - 1/p_c} = (\log R)^{(d-1)/(2d)} \to \infty$ as $R \to \infty$. Moreover, since $\supp \widehat{K_R} \subset \{1/2 < |\xi| < 2\}$, all three kernel norms in \eqref{eq:seeger-dyadic}--\eqref{eq:seeger-1d} for $m = \widehat{K_R}$ are bounded by $O_{g,\varphi,\eta}(\|K_R\|_{L^{p_c}(\R^d)})$:
\begin{itemize}
\item For \eqref{eq:seeger-dyadic}, only $O(1)$ dyadic pieces $\eta\,\widehat{K_R}(2^k\cdot)$ are nonzero, and each obeys
\[
\|\F^{-1}[\eta\,\widehat{K_R}(2^k\cdot)]\|_{L^{p_c}(\R^d)} \lesssim_\eta \|K_R\|_{L^{p_c}(\R^d)}
\]
by dilation and Young's inequality with $\check\eta \in L^1(\R^d)$.
\item For \eqref{eq:seeger-single}, pick a smooth cutoff $\zeta \in C_c^\infty(\{1/4 < |\xi| < 4\})$ equal to $1$ on $\{1/2 \le |\xi| \le 2\}$. By dilation and Young's inequality,
\[
t^{d/p_c}\|T_{\widehat{K_R}}[g(t\cdot)]\|_{L^{p_c}} = \|\F^{-1}[\widehat{K_R}(t\cdot)\zeta(t\cdot)\widehat{g}]\|_{L^{p_c}} \le t^{-d/q_c}\|K_R\|_{L^{p_c}}\|\F^{-1}[\zeta(t\cdot)\widehat{g}]\|_{L^1}.
\]
For $t \ge 1$, Young's inequality gives $\|\F^{-1}[\zeta(t\cdot)\widehat{g}]\|_{L^1} \le \|\check\zeta\|_{L^1}\|g\|_{L^1} \lesssim_g 1$ and $t^{-d/q_c} \le 1$; for $0 < t < 1$, rescaling $\xi = t^{-1}\xi'$ gives $\|\F^{-1}[\zeta(t\cdot)\widehat{g}]\|_{L^1} = \|\F^{-1}[\zeta(\cdot)\widehat{g}(t^{-1}\cdot)]\|_{L^1} \lesssim_{g,N} t^N$ for every $N \ge 1$ by rapid decay of $\widehat{g} \in \cS(\R^d)$, absorbing $t^{-d/q_c}$. Thus $\sup_{t > 0} t^{d/p_c}\|T_{\widehat{K_R}}[g(t\cdot)]\|_{L^{p_c}} \lesssim_g \|K_R\|_{L^{p_c}}$.
\item For \eqref{eq:seeger-1d}, $\varphi(\rho)\widehat{K_R}(t\rho)$ vanishes unless $t$ lies in a fixed compact subinterval of $(0,\infty)$, where $K_t := \F_{\R^d}^{-1}[\varphi(|\cdot|)\widehat{K_R}(t|\cdot|)] \in \cS(\R^d)$ satisfies $\|K_t\|_{L^{p_c}} \lesssim_\varphi \|K_R\|_{L^{p_c}}$ by dilation and Young's inequality. Since $K_t \in \cS(\R^d)$, its polar Fourier integral converges absolutely without invoking \eqref{eq:weak-radial-pair}, and the Schur integral bound with kernel $P(r, u)$ in Proposition~\ref{prop:equiv-tests} holds on $L^p$ for every $1 \le p \le 2$ (including $p = p_c$), yielding $(\int_\R |\kappa_t(u)|^{p_c}(1+|u|)^{d-1-p_c(d-1)/2}\,du)^{1/p_c} \lesssim_\varphi \|K_t\|_{L^{p_c}} \lesssim_\varphi \|K_R\|_{L^{p_c}}$ uniformly in $t > 0$.
\end{itemize}
Hence the ratio of $\|T_{\widehat{K_R}}\|_{L^{p_c} \to L^{p_c}}$ to each of the three kernel norms \eqref{eq:seeger-dyadic}--\eqref{eq:seeger-1d} is $\gtrsim (\log R)^{(d-1)/(2d)} \to \infty$, disproving uniform norm equivalence at $p = p_c$.
\end{proof}

\begin{proof}[Proof of triviality for $0 < q < p$ in Theorem~\ref{thm:lorentz}\textup{(i)}]
Suppose $0 < q < p$ and $T_m : L^p(\R^d) \to L^{p,q}(\R^d)$ is bounded with $m \in L^\infty(\R^d)$ not identically zero almost everywhere. Pick $f \in \cS(\R^d)$ such that $h := T_m f \in L^2(\R^d)$ is nonzero. Scaling $f$, we may assume that $E := \{x \in \R^d : |h(x)| > 2\}$ has positive finite measure $\delta := |E| > 0$. Fix an arbitrary integer $N \ge 1$, and for each $j \in \{1, \dots, N\}$ set $M_j := \lfloor 2^{jp} \rfloor \ge 1$. Let $M := \sum_{j=1}^N M_j$.

Choose $R > 0$ so large that $|E \cap B(0, R)| \ge \delta/2$ and
\[
\Big(\int_{|x| > R} |h(x)|^2\,dx\Big)^{1/2} \le \frac{2^{-N-2} \delta^{1/2}}{M}.
\]
Select $M$ centers $\{x_{j, k} : 1 \le j \le N,\ 1 \le k \le M_j\} \subset \R^d$ with mutual distances $|x_{j,k} - x_{j',k'}| > 4R$ for $(j, k) \neq (j', k')$, and define
\[
f_N(x) := \sum_{j=1}^N \sum_{k=1}^{M_j} 2^{-j} f(x - x_{j, k}).
\]
Choosing the mutual distances even larger if needed so that the tails of $f$ are negligible, we have
\[
\|f_N\|_{L^p(\R^d)}^p \le 2 \sum_{j=1}^N M_j 2^{-jp} \|f\|_{L^p(\R^d)}^p \le 2N \|f\|_{L^p(\R^d)}^p,
\]
so $\|f_N\|_{L^p(\R^d)} \lesssim N^{1/p}$.

On the other hand, $T_m f_N(x) = \sum_{j, k} 2^{-j} h(x - x_{j, k})$. For each pair $(j, k)$, let $E_{j, k} := x_{j, k} + (E \cap B(0, R))$ (pairwise disjoint sets of measure $\ge \delta/2$), and let $g_{j, k}(x) := \sum_{(j', k') \neq (j, k)} 2^{-j'} h(x - x_{j', k'})$. On $E_{j, k}$, every $(j', k') \neq (j, k)$ satisfies $|x - x_{j', k'}| > 3R > R$, so Minkowski's inequality gives
\[
\|g_{j, k}\|_{L^2(E_{j, k})} \le \sum_{(j', k') \neq (j, k)} \Big(\int_{|z| > R} |h(z)|^2\,dz\Big)^{1/2} \le M \cdot \frac{2^{-N-2} \delta^{1/2}}{M} = 2^{-N-2} \delta^{1/2}.
\]
By Chebyshev's inequality, the bad subset $B_{j, k} := \{x \in E_{j, k} : |g_{j, k}(x)| > 2^{-j}\}$ satisfies
\[
|B_{j, k}| \le 2^{2j} \|g_{j, k}\|_{L^2(E_{j, k})}^2 \le 2^{2N} \cdot 2^{-2N - 4} \delta = \frac{\delta}{16} \le \frac{1}{8}|E_{j, k}|.
\]
Hence on $E_{j, k} \setminus B_{j, k}$ (measure $\ge \frac{7}{16}\delta$), we have $|T_m f_N(x)| \ge 2^{-j} \cdot 2 - 2^{-j} = 2^{-j}$. Consequently, for every $j \in \{1, \dots, N\}$ and every $t \in [2^{-j-1}, 2^{-j})$, the disjointness of $\{E_{j, k}\}_{k=1}^{M_j}$ gives
\[
|\{x \in \R^d : |T_m f_N(x)| > t\}| \ge \frac{7}{16} \delta M_j \gtrsim \delta 2^{jp}.
\]
Integrating over $t \in [2^{-N-1}, 1/2)$ yields
\[
\|T_m f_N\|_{L^{p,q}(\R^d)}^q \gtrsim \sum_{j=1}^N \int_{2^{-j-1}}^{2^{-j}} \big(t \cdot (\delta 2^{jp})^{1/p}\big)^q \frac{dt}{t} \asymp \delta^{q/p} N,
\]
so $\|T_m f_N\|_{L^{p,q}} \gtrsim N^{1/q}$. Since $\|T_m f_N\|_{L^{p,q}} \le \|T_m\|_{L^p \to L^{p,q}} \|f_N\|_{L^p} \lesssim N^{1/p}$ and $1/q > 1/p$, letting $N \to \infty$ yields a contradiction.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}